\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=1.1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{microtype}
\usepackage{etoolbox}
\usepackage{tikz}
\usepackage[hidelinks,hypertexnames=false]{hyperref}
\hypersetup{
  pdftitle={Class-Independent Polynomial Sparsification of Monadically Stable Relational Structures and Tree-Order Obstructions},
  pdfauthor={Qian Peng and Peiwei Wu}
}
\newtheorem{mainthm}{Theorem}

\makeatletter
\patchcmd{\@maketitle}{\vskip 2em}{\vskip .25em}{}{}
\patchcmd{\@maketitle}{\vskip 1.5em}{\vskip .75em}{}{}
\patchcmd{\@maketitle}{\vskip 1em}{\vskip .5em}{}{}
\renewcommand*{\l@section}{\addvspace{.35em}\@dottedtocline{1}{0em}{2.5em}}
\renewcommand*{\l@subsection}{\@dottedtocline{2}{2.5em}{3.3em}}
\makeatother
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\DeclareMathOperator{\tp}{tp}
\DeclareMathOperator{\acl}{acl}
\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\rk}{rk}
\newcommand{\cC}{\mathcal C}
\newcommand{\cD}{\mathcal D}
\newcommand{\cK}{\mathcal K}
\newcommand{\OK}{\mathrm{OK}}
\newcommand{\XOR}{\mathbin{\mathrm{XOR}}}

\title{Class-Independent Polynomial Sparsification of Monadically Stable Relational Structures and Tree-Order Obstructions}
\author{Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.} \and Peiwei Wu}
\date{December 30, 2026}

\begin{document}
\maketitle

\begin{abstract}
We prove the sparsification conjecture of Ossona de Mendez. Every
monadically stable graph class is covered by a first-order transduction
of a nowhere dense graph class. The result extends to finite relational
structures of arbitrary fixed arity.

For each finite vocabulary of arity at most \(a\), where \(a\ge2\),
one deterministic algorithm constructs the host from the \(n\)-element
input alone. On each monadically stable class the host has
\((n+2)^{1+o(1)}\) vertices and edges in total. A fixed finite
palette and copying-free decoder suffice. Construction and first-order model checking
for a fixed sentence take \((n+2)^{a+1+o(1)}\) time. Even for fixed
sentences, exact deterministic algorithms may have to read every
entry of a dense table or an unindexed tuple list.

Under joint monadic dependence we characterize the hereditary families
of tree orders that suffice to represent private chains over nowhere
dense graphs. From a width-\(d\) contraction of a binary structure
we construct an ordered matching of joint twin-width at most \(d+2\).
With unrestricted tree orders, matchings and monadically stable
relational reducts yield the same covers.
\end{abstract}

\section*{Introduction}
\addcontentsline{toc}{section}{Introduction}

A star can represent a clique. Mark the leaves and join two distinct
marked vertices whenever they have a common neighbor. Given a disjoint
union of cliques, we can reverse the construction almost by inspection.
We add one center per component, join it to the vertices of that
component, and erase the old edges. What could play the part of the
centers if all we knew about the input was that it belonged to a
monadically stable class?

For graphs, the sparsification conjecture of Ossona de
Mendez~\cite[Conjecture~3.1]{om21} asks whether such a class always
has a first-order representation by a nowhere dense class of graphs.
Dreier, Gajarsk\'y and Pilipczuk~\cite[Appendix~A, Theorem~41]{dgp}
construct \emph{almost} nowhere dense hosts. To see the gap, consider
\(K_t\mathbin{\dot\cup}2^t K_1\). At most \(t\) branch sets meet
edges, so every shallow minor has density \(O(t)\), subpolynomial in
the host order as allowed by~\cite[Definition~37]{dgp}. Yet clique
orders are unbounded at depth zero. For each depth \(r\), our hosts
exclude a fixed clique as a depth-\(r\) minor.

The star construction already solves a ternary example in which
the Gaifman graph is complete and tuple incidence produces a
subdivided clique. Consider a partition \(E\) with one class of each size
\(2,3,\ldots,s+1\), where \(s\ge2\). Suppose we are given only
\[
 R(x,y,z)\quad\Longleftrightarrow\quad x\ne y\land E(x,y)\land\neg E(y,z).
\]
Every two distinct elements occur together in a true tuple, so the
Gaifman graph tells us nothing about the partition. Yet \(R\)
remembers it in full. For distinct \(x,y\), we need only ask whether
\(\exists z\,R(x,y,z)\).

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small},
    point/.style={circle,draw,inner sep=0pt,minimum size=4.2pt},
    aux/.style={rectangle,draw,inner sep=0pt,minimum size=4.6pt}]
  \foreach \i/\a in {1/90,2/18,3/-54,4/-126,5/162}
    \node[point] (g\i) at (\a:1.03) {};
  \foreach \i/\j in {1/2,1/3,1/4,1/5,2/3,2/4,2/5,3/4,3/5,4/5}
    \draw (g\i)--(g\j);
  \node at (0,-1.34) {Gaifman graph};
  \begin{scope}[xshift=4.65cm]
    \node[point] (a) at (0,1.03) {};
    \node[point] (b) at (-1.17,-.83) {};
    \node[point] (c) at (1.17,-.83) {};
    \node[aux] (ab) at (-.585,.1) {};
    \node[aux] (ac) at (.585,.1) {};
    \node[aux] (bc) at (0,-.83) {};
    \draw (a)--(ab) (ab)--(b) (b)--(bc) (bc)--(c) (c)--(ac) (ac)--(a);
    \node at (0,-1.34) {Tuple incidence (detail)};
  \end{scope}
  \begin{scope}[xshift=9.3cm]
    \node[aux] (d) at (-.92,.56) {};
    \node[aux] (e) at (.72,.56) {};
    \foreach \i/\x/\v in {1/-1.42/d,2/-.42/d,3/.04/e,4/.72/e,5/1.40/e}{
      \node[point] (v\i) at (\x,-.65) {};
      \draw (\v)--(v\i);
    }
    \node at (0,-1.34) {Class centers};
  \end{scope}
\end{tikzpicture}
\caption{Three representations for classes of sizes two and three.
Circles are elements. The middle drawing keeps one tuple vertex
(square) per pair in the larger class and only its first two
incidences. On the right each square represents an entire class.}
\end{figure}

One might try to restore the missing information by marking the
clique. With a fixed palette and a fixed number of copies, however,
there are only boundedly many orbits of elements, whereas the class
sizes distinguish at least \(s\) orbits here. At the other extreme,
we could give each true tuple its own vertex and record its arguments.
Fix \(z\) outside the largest class and choose one orientation of
each pair in that class. The corresponding tuple vertices already
give a one-subdivision of \(K_{s+1}\).

The forest of stars still works. We can test \(R(x,y,z)\) by checking
that \(x,y\) are distinct leaves with the same center and that \(z\)
has a different center. In particular, we have found a sparse source
for the relation without having to reconstruct any prescribed
preimage. Our general construction also has to discover which
information many tuples can share, given just the input structure.

\subsection*{The sparsification theorem}

We allow a \emph{first-order transduction} to take a fixed positive
number of tagged copies of the input, with links recording equality
of origin, and to assign finitely many unary predicates arbitrarily.
Fixed first-order (FO) formulas then select a domain of individual
vertices and define each output relation on that domain. A nullary
relation is given by a sentence. For graph outputs the edge test is
symmetric and irreflexive. With one copy we call the transduction
\emph{copying-free}. We write \(T(H,\lambda)\) for the output with
marks \(\lambda\), and \(T(\cD)\) for all outputs on members of \(\cD\)
with all choices of marks, up to isomorphism.

A \emph{half-graph} of order \(s\) has disjoint independent sides
\(a_1,\ldots,a_s\) and \(b_1,\ldots,b_s\), with \(a_i b_j\) an edge
exactly when \(i\le j\). A class is \emph{monadically stable} if no
single FO transduction of the class contains all finite half-graphs.
A \emph{depth-\(r\) clique minor} of order \(s\) consists of \(s\)
disjoint nonempty connected branch sets, with an edge between each
two sets. Each set has a center from which all its vertices can be
reached in at most \(r\) steps inside the set. A class is \emph{nowhere
dense} if for every integer \(r\ge0\) the orders of such minors are
uniformly bounded.

How much must we know about the class to find the host? Once we
fix the vocabulary, the input alone suffices. Its relations may be
given by bit tables or lists of distinct true tuples (Section~\ref{sec:A8}).
On each monadically stable class we obtain a nowhere dense family
of hosts and one decoder for all of them.

\newpage
\begin{mainthm}[Class-independent time exponent]\label{thm:main}
Let \(\Sigma\) be a finite relational vocabulary of maximum arity
at most \(a\), where \(a\ge2\). There is a deterministic algorithm
\(E_\Sigma\) taking only the finite input structure. For each
monadically stable class \(\mathcal C\) of such structures there exist
a nowhere dense class \(\cD\) of finite simple graphs, a finite unary
palette and a copying-free FO decoder \(T\) with the following property.
For each \(A\in\mathcal C\) of size \(n\), the algorithm
returns a marked graph \((H_A,\lambda_A)\) over this palette and a
designated vertex for each element, with
\[
 H_A\in\cD,\qquad T(H_A,\lambda_A)\cong A,\qquad
 \mathrm{time}(E_\Sigma,A)\le (n+2)^{a+1+o(1)}.
\]
The designated vertices realize this isomorphism, including ordered
tuples with repetitions and all nullary bits. For every \(\epsilon>0\),
\[
 |V(H_A)|+|E(H_A)|=O_{\mathcal C,\Sigma,\epsilon}((n+2)^{1+\epsilon}).
\]
For a dense table of actual maximum arity \(a\ge2\) and input
length \(L\), the time is at most \((L+2)^{1+1/a+o(1)}\).

A deterministic algorithm decides \(A\models\varphi\) in time
\((n+2)^{a+1+o(1)}\) for every FO sentence \(\varphi\).
In each time bound \(c+o(1)\) allows any exponent \(c+\epsilon\)
with \(\epsilon>0\), with a multiplicative constant depending on
\(\cC,\Sigma,\epsilon\) and, for model checking, \(\varphi\).
Given numerical ladder bounds for formulas
on two single elements in all finite unary expansions of \(\cC\),
one can compute time constants, a search cutoff, a fixed decoder,
and a shallow clique exclusion at any requested depth. In particular,
computable bounds give computable parameter dependence.
\end{mainthm}

The class need not be decidable or hereditary, and the encoder
never asks for ladder bounds. A \emph{ladder}
for \(\theta\) consists of two lists with \(\theta(a_i,b_j)\) true
exactly when \(i\le j\). Each computation in the last assertion
uses only finitely many bounds on their lengths (Section~\ref{sec:A7}).

\paragraph{Sparsification and model checking.}
Dreier, M\"ahlmann and Toru\'nczyk~\cite[Section~2]{binarymc}
explicitly leave open whether every monadically stable graph class
can be transduced from a nowhere dense graph class.
Theorem~\ref{thm:main} settles this question and constructs the
sparse source for relations of arbitrary fixed arity.

Their model checker applies more widely.
A class is \emph{monadically dependent} (monadically NIP) if no single
FO transduction of it produces all finite simple graphs. Every
monadically stable class is monadically dependent. On this larger
family of graphs and binary structures the uniform algorithm
of~\cite[Theorem~1.1 and the following paragraph]{binarymc} decides
a fixed FO sentence \(\varphi\) in
\(O_{\cC,\varphi,\epsilon}(n^{3+\epsilon})\) time for every
\(\epsilon>0\), improving the earlier
\(O_{\cC,\varphi,\epsilon}(n^{5+\epsilon})\) bound for monadically
stable graphs~\cite[Theorem~1]{focs}. Under monadic stability we
construct the host within the same \(n^{3+o(1)}\) bound. On the
finished host a single evaluation of the translated sentence takes
almost linear time~\cite{gks}. During construction we ask many
queries on one graph at each prefix. For each fixed formula we
share the almost quadratic preprocessing across all assignments
of the unary marks (Section~\ref{sec:A4}).

\paragraph{What the host preserves.}
The encoder may introduce a vertex for an equivalence class of
tuples. The decoder selects individual vertices, and other markings
may give other outputs. In particular, \(\cC\subseteq T(\cD)\)
requires no reverse transduction. In separate work~\cite{pwsep}
we exhibit a monadically stable graph class that is not transduction
equivalent to any weakly sparse class.

For monadically stable graphs with inherently linear neighborhood
complexity, Dreier, Gajarsk\'y and Pilipczuk~\cite[Theorem~1]{dgp}
obtain both bounded expansion and a reverse transduction, constructing
the host in \(O(n^4)\) time. Their general construction
takes \(O_\epsilon(n^{4+\epsilon})\) time and gives the almost
nowhere dense hosts discussed above~\cite[Theorem~41]{dgp}.
Our \(n^{3+o(1)}\) construction gives nowhere density in the sense
of shallow minors~\cite{sparsity}, without the two extra guarantees.

Other representations place restrictions on the source or the
decoder. For bounded rankwidth, recovery from bounded treewidth
was studied in~\cite{rankwidth}. Hereditary stable graph classes
admit existential interpretations in an almost nowhere dense class
of quasi-bushes~\cite[Theorem~59 and Claim~60]{bnos}. This applies
to the induced-subgraph closure of any monadically stable graph
class by relativization to a unary mark. For existential-positive
transductions see~\cite{ep}. Le~\cite[Corollary~1.3]{le} obtains
sparsification for monadically stable simple graphs excluding a
fixed semi-induced co-matching by adding loops and removing them
at decoding. Even complements of perfect matchings violate this
exclusion, though they are definable on matchings. Our decoder
uses unrestricted FO formulas.

\subsection*{How the representation is constructed}

What could replace a class center for a ternary relation? A vertex
for \((x,y)\) would turn \(R(x,y,z)\) into a binary test against
\(z\). On the full product, the two projections alone would give
subdivisions of arbitrarily large bicliques. On a definable set
of pairs excluding a fixed biclique, we can store both projections
and proceed by induction on arity.

For the remaining tuples, view the first argument as a row and
the other arguments together as a column. Identify equal rows,
and do the same in every position. Among distinct rows we may
find a group in which all but a bounded number agree in each
column. The exceptions may vary with the column. The majority
answers together form a \emph{profile}.

Give each of three arguments a group label in \(\{0,1\}\) and a
residue modulo \(17\). A triple is true if the labels agree and
the residues have nonzero sum. With equal labels, the last two
residues \(v,w\) exclude just the first residue \(-v-w\).
Replacing the first row by its group profile, or \emph{promoting}
it, gives sixteen votes for true even on the missing row.

Within one group, \((0,0,0)\) and \((0,0,1)\) give opposite answers,
yet every nonempty promotion to group profiles accepts both.
Even with arbitrarily many copies of each row, the quotient has
just \(34\) points per role. The pair construction of
Theorem~\ref{thm:encoding} lets us give each pair of quotient points
in the first two roles a vertex and store its binary relation to the
third role. The vertex for \((0,0)\) rejects \(0\) and accepts \(1\)
in that group.

What takes the place of this small table when the row quotients grow
without bound? Every nonempty promotion decreases a sum of row ranks,
so induction gives us all the promoted relations. To recover the
original bit we use the connection between stability and
types~\cite{shelah}. Call a parameter-free pair formula \emph{small}
if it excludes some fixed biclique throughout the models of the
ladder bounds in Section~\ref{sec:logic}.

Consider a complete tuple type avoiding every small formula on
every pair of positions. Lemma~\ref{lem:two} realizes it with two
independent entries outside a model and all other entries inside.
Independent copies of the two entries give a constant array of
answers, so taking a majority along either axis preserves the bit.
The choice of axes, however, uses the full type, including the bit
we seek. Two completions of the same visible data might choose
different pairs. We compare them on a common graph, keeping a third
position promoted when the pairs are disjoint so that each test
remains visible. Only after proving agreement do we use compactness
to obtain a predictor with finitely many small exceptions
(Corollary~\ref{cor:predictor}). On each exception the pair vertex
again reduces the arity.

\subsection*{The cost of extending a prefix}

On a nonempty input a first-order sentence can check the proposed
presentations and the correctness of a decoder. We try descriptions
in a fixed order and take the first that passes. Why accept one that
may fail on the very next input?

On each monadically stable class one description always passes,
so the search stays within a finite initial segment whose length
the encoder need never know. Each earlier description gives nowhere
dense hosts on the subclass where it passes, and their finite union
is again nowhere dense.

In a direct search the degree of the polynomial still depends on
the lengths of tuples and formulas in those descriptions. To see
how to avoid enumerating long tuples, suppose we already have a host
for the first \(i\) elements. When we add an element \(e\), the new
part of a ternary relation consists of slices such as \(R(x,e,z)\),
\(R(e,y,e)\) and \(R(e,e,e)\), with old elements in all free positions.
In general the new data have arity at most \(a-1\). We put them on
the previous host together with \(e\). For \(a>2\) we encode this
intermediate structure once at arity \(a-1\). For \(a=2\) we already
have a graph with unary marks and nullary bits.

One graph now serves every query about the enlarged prefix.
We search intervals of tuples for the first representative of
each vertex and then for its neighbors. Moving an endpoint changes
only unary marks, so queries of the same translated form can share
the distance and cover computations.

Up to subpolynomial factors, a prefix needs a linear number of queries
at linear cost each, with quadratic preprocessing in total for the
boundedly many query forms. Over all prefixes this gives a cubic term.
Reading the tables and preparing the slices contributes at most the
larger of the cubic and arity-\(a\) terms. Each prefix costs just
one recursive call when \(a>2\). Thus the time exponent satisfies
\[
  T_2=3,\qquad T_a=\max\{3,a,1+T_{a-1}\}=a+1
  \quad(a\ge3).
\]
The final graph is the one direct search would have produced, up to
vertex names. Its decoder need know nothing of the earlier prefixes.

Input access alone forces a dependence on arity. On suitable
monadically stable classes a deterministic exact algorithm can be
forced to read all \(n^a\) table bits or all \(m\) entries of an
unindexed list of distinct tuples in arbitrary order. The latter
holds for every \(0<m<n^a\) and \(n\ge2\) given only \(n,a,m\)
and whole-tuple probes. At each arity a fixed FO sentence suffices
in each model (Section~\ref{sec:A8}).

\subsection*{What changes in the presence of an order?}

The prefix algorithm uses an order that the decoder never sees.
Suppose instead that the order is part of what we must recover.
Already on an edgeless graph, a long linear order supplies a long
ladder. Linear orders are monadically dependent, yet no transduction
of a nowhere dense graph class can recover them all. How far can
we extend Theorem~\ref{thm:main} by giving the decoder a tree order
alongside the sparse graph?

Ossona de Mendez~\cite[Conjecture~4.3]{om21}
asks whether every monadically dependent graph class can be transduced
from a jointly monadically dependent class of tree-ordered graphs
with monadically stable unordered reducts. Buffi\`ere and
Ossona de Mendez~\cite[Conjecture~7.1]{bom} ask for nowhere dense
reducts and hereditary classes on both sides.

We allow induced suborders of rooted tree orders. The predecessors
of each point form a chain, but there may be several minimal points.
We measure sparsity after forgetting the order and dependence with
the order present. On hereditary classes we understand dependence
in its equivalent monadic form, as in~\cite[Section~2.5]{bom}.
By composition, either cover implies monadic dependence of the
outputs. We ask only for one-way coverage, with no bound on host
size. The modelization problem with a constrained poset
in~\cite[Conjecture~7.2]{bom} asks for more structure.

To test how much freedom the host order needs, attach to each vertex
of a sparse graph a private chain of arbitrary positive finite length.
Consider the hereditary family consisting of a chain together with
arbitrarily many isolated points. It has unbounded height and width,
yet cannot accommodate even two mutually incomparable two-point
chains. Could extra host vertices compensate for this omission?

Write \(D(w,h)\) for \(w\) mutually incomparable chains of \(h\)
points each. For a nowhere dense base class containing a nonempty
graph, Theorem~\ref{thm:trees} shows that a hereditary family suffices
exactly when it has unbounded height and either contains every
\(D(w,h)\) or the base graphs admit linear orders making the ordered
class monadically dependent. This holds also for a simple-graph
encoding of the private orders. For all subcubic graphs every such
pattern is necessary, whereas for maximum degree two unbounded
height suffices.

Omitting \(D(w,h)\) confines all starts of \(h\)-point chains to
a part of bounded width. The rest has bounded height. Long private
chains then give their owners distinct codes over the bounded-width
part. Ordering this part lets us compare the codes lexicographically
and hence order the base graph.

For binary structures, admitting such orders is equivalent to
bounded twin-width. Theorem~\ref{thm:linear} gives a direct
construction. Run a width-\(d\) contraction backwards until two
given leaves lie in distinct parts with constant interaction.
Their mutual color is now fixed. An ordered matching records these
events with joint twin-width at most \(d+2\) and admits a
copying-free decoder.

Suppose now that we have a jointly monadically dependent tree-ordered
cover. Can we sparsify its monadically stable reduct by
Theorem~\ref{thm:main} and restore the order on the designated
vertices? In the residue example a unary mark on pair vertices
selects a binary relation on quotient points. On unbounded sorts
such choices could interact with the order. The key to
Theorem~\ref{thm:reduct} is that the same restrictions on new
vertices that guarantee sparsity in Theorem~\ref{thm:main} also
preserve joint monadic dependence under arbitrary marks.
We can then replace edges by matched pairs of leaves. With
unrestricted tree orders, monadically stable relational reducts,
nowhere dense graph reducts and matchings thus give the same covers.
Even the subcubic example admits a tree-ordered matching cover.
Whether every monadically dependent graph class does remains open.

\paragraph{Organization.}
Part~I constructs the encoding (Sections~\ref{sec:logic}--\ref{sec:assembly}),
certifies it (Section~\ref{sec:effective}) and proves the time and
probe bounds (Section~\ref{sec:A}). Part~II treats private chains,
linear orders and changes of reduct in Sections~\ref{sec:B}--\ref{sec:D},
respectively. Appendix~\ref{sec:limits} examines simpler representations
and the limits of membership tests. Appendix~\ref{sec:obstruction}
shows why marked rectangle removal can fail even at ladder height two.

\clearpage
\begingroup
\small
\tableofcontents
\endgroup
\clearpage

\part{Structural Sparsification and~Fast~Model~Checking}

\section*{The structural argument for Theorem A}
\addcontentsline{toc}{section}{The structural argument for Theorem A}

The star representation stores a class once and lets every leaf
point to it. For a general relation we must decide which objects
can play the part of centers and which queries they can answer.
The first question concerns paths in the host. The second concerns
the information left after taking majorities.

\paragraph{Support.}
Work in the models of the theory \(\Gamma\) of singleton ladder
bounds. A pair satisfying a small formula may have its own vertex
with links to both entries. Even two star forests can form a
subdivided clique, so we need a reason why such links are safe
together. Over an elementary submodel \(M\), each allowed vertex
outside \(M\) is defined over \(M\) by a tuple from a unique
component of real elements, its \emph{support}
(Proposition~\ref{prop:support}). An edge between different
supports would join independent points. Independent copies would
then give arbitrarily large bicliques in the predicate witnessing
the edge. Thus paths avoiding \(M\) keep the same support even
when they change predicates. Unbounded clique minors at a fixed
depth would yield just such a path between independent branch
centers (Theorem~\ref{thm:joint}).

\paragraph{Promotion.}
A second kind of vertex represents the majority profile of a
sufficiently long list of distinct rows. If at most \(L\) rows
dissent in each column, any \(2L+1\) positions determine the
profile. More generally, if any \(t\)
positions determine a point, a list of length \(2t-1\) suffices
for unique support, and this threshold is sharp. Write \(F_S\)
for the result of promoting the roles in \(S\). The majorities
commute. A decision tree attaining the original rank in a promoted
role would lift to a tree on the original rows with two distinct
rows left at each leaf. Since we first identify equal rows, a further
test at each leaf separates the two survivors. Thus every nonempty
promotion lowers the sum of the rank bounds (Proposition~\ref{prop:descent}).

\paragraph{Agreement.}
On a complete type avoiding every small pair formula, the two
independent entries of Lemma~\ref{lem:two} give profiles preserving
the answer. To compare two choices on the same visible graph we
swap components, keeping another argument promoted so that the
tests use only the \(F_S\) available by induction. For disjoint
pairs, disagreement would force four links in a matching on four
vertices. For overlapping pairs, it would force two sequences of
translates of a test, with each row answering zero on one sequence
and one on the other up to one exception per sequence. A finite
invariant family of profiles rules this out
(Corollary~\ref{cor:orbit}).

\paragraph{A finite predictor.}
Even the condition \emph{there are at most \(n\) elements}, viewed
as a binary formula on real elements, excludes \(K_{n+1,n+1}\).
Thus no real pair in a finite input avoids \emph{all} small formulas.
Compactness applied to Theorem~\ref{thm:agreement} gives a visible
formula \(Q\) correct outside finitely many small pair relations
(Corollary~\ref{cor:predictor}). On each exception, replacing the
pair by its vertex lowers the arity. This completes the induction
of Theorem~\ref{thm:encoding}.

\section{Logical setting and finite bounds}\label{sec:logic}

We work with nonempty universes until Section~\ref{sec:assembly}.
Brackets around a condition denote its truth value.

\begin{definition}[Ladders]\label{def:ladder}
A ladder of order \(s\) for a bit test \(\theta(x,y)\) consists of
lists \(a_1,\ldots,a_s\) and \(b_1,\ldots,b_s\) with
\[
                   \theta(a_i,b_j)=[i\le j]\qquad(1\le i,j\le s).
\]
The two blocks of variables may be tuples. The ladder height is the
supremum of the orders, with value zero if there is no positive order.
\end{definition}

The entries on either side are distinct since their patterns on the
other side differ. Transposing and reversing both lists preserves a
ladder. Unbounded strict, reversed or complementary order patterns,
even with unspecified diagonal, also yield unbounded ladders. Take
interleaved disjoint index lists, reversing their order or exchanging
the odd and even roles to put the desired bit on the diagonal.

\subsection{The theory supplied by singleton bounds}

The hypotheses concern finite structures, but we want to vary
entries of a tuple independently over an elementary submodel.
For this we put the finite inputs into a theory that retains just
the ladder exclusions we can justify in larger models. In particular,
the size of a new mark can be arbitrary and finite.

For each formula \(\theta(x,y)\) on two real elements in \(\Sigma\)
with any specified finite palette of unary predicates, choose an
integer \(h(\theta)\ge1\) bounding its ladder height on all such
expansions of \(\cC\). To see why the bound exists, suppose otherwise.
Two tagged copies would let us select the two lists and evaluate
\(\theta\) on the original sort via the origin links. Retaining only
cross edges with the indicated orientation of the test and its transpose
would give all half-graphs. In fact one copy suffices if we thin by the
two cross-equality bits
\([a_i=b_j]\) and \([a_j=b_i]\) for \(i<j\), using the finite Ramsey
argument below. Neither bit can be constantly true on three indices.
The odd rows and even columns of the thinned lists are disjoint and
still give a ladder. Two extra marks select them.

Let \(\Gamma\) be the following countable theory in the original
vocabulary. For each \(\theta\) exclude the ladder of order
\(h(\theta)+1\) for all interpretations of its marks by finite lists.
Precisely, for a palette \(U_1,\ldots,U_f\) and every vector
\((l_1,\ldots,l_f)\) of nonnegative integers replace \(U_i(z)\) by
\(\bigvee_{\nu=1}^{l_i}z=c_{i,\nu}\), using fresh variables. Universally
quantify the list entries in the sentence excluding that ladder.
The empty disjunction is false. Include also the case of no marks.
Write \(\cK=\Mod(\Gamma)\) with the nonempty-universe convention.
Every nonempty member of \(\cC\) belongs to \(\cK\). In an infinite
model we use these bounds only for \emph{finite} new marks on real
elements, of unrestricted finite size. A fixed number of parameters
can be named by singleton marks.

\subsection{Compactness, elementary submodels and finite bounds}

Compactness will let us compare two encodings on a common model
and later replace an infinite collection of tests by a finite one.
We give a proof that also explains how to search for the finite
refutations used by the compiler. For the structural proof we need only
countable languages. Section~\ref{sec:D2} extends the argument to the
arbitrary cardinalities used in Section~\ref{sec:D3}.
Sorts can be coded by disjoint unary tags on a nonempty universe,
relativizing all quantifiers, so auxiliary sorts may be empty.

\begin{lemma}[Compactness and finite refutations]\label{lem:ground}
A countable theory with no model has a finite subsystem with no
model. For a presented theory, inconsistency can be detected by a
search for a finite propositionally inconsistent set of ground
instances after introducing witness functions and equality laws.
\end{lemma}

\begin{proof}
After putting each sentence in prenex form with fresh bound
variables, we replace each existential variable by a fresh function
of the preceding universal variables. The functions have separate
names for each sentence. In any model, successive choices of
witnesses satisfy the resulting universal sentences. Conversely,
the functions supply witnesses for the original sentences.

Adding a constant if necessary, we enumerate the instances of these
universal sentences on ground terms, including the equivalence laws for equality
and congruence for all functions and predicates. If every finite
prefix has a Boolean model, choose a coherent truth assignment by
finite branching. At stage \(s\) assign at least the first \(s\)
ground atoms and all atoms of the first \(s\) instances, choosing an
extension that admits arbitrarily long continuations. Ground terms
modulo true equalities now form a model. Congruence makes the functions
on classes and the predicates read from the assignment well defined.
Every tuple of elements has ground representatives, so all universal
sentences hold. Thus inconsistency has a finite witness involving
only finitely many original sentences. Each finite Boolean check is
effective.
\end{proof}

\paragraph{Elementary diagrams and types.}
Write \(M\preceq B\) if the inclusion preserves every formula with
parameters in \(M\). The elementary diagram of a structure consists
of all true sentences with names for its elements. A model of the
diagram contains an elementary copy of the structure. We identify
such a copy with its source. A complete type \(\tp(a/C)\) is the set
of all formulas over parameters in \(C\) satisfied by \(a\), including
negations. Every finite conjunction of a type over an elementary
submodel is realized in that submodel, by existential quantification.

If the type of a subtuple is already realized, we can realize the
whole type with that subtuple fixed in an elementary extension.
Quantifying the missing entries in any finite conjunction gives a
test on the specified subtuple. Compactness with the current diagram
therefore applies. The same argument joins elementary diagrams over
tuples of equal complete type. Increasing elementary chains have
elementary unions, by formula induction taking existential witnesses
in later stages. Here we may work in countable structures throughout.
Starting with a countable set that includes representatives of the
indicated interpreted points, we close under chosen existential
witnesses by countable iteration. Induction on formulas proves
elementarity.

\paragraph{Countable reduction.}
Before choosing bases or joining diagrams we retain only countably
many designated entries and work in countable models. In particular,
given a pair over \(M\preceq B\), we name \(M\) by a predicate in \(B\)
and take a countable elementary substructure of this expansion.
We choose it to contain the pair, its representatives, and all finite
parameters and witnesses for the algebraicity assertions in use, with
representatives in \(M\) for its interpreted parameters. Write \(B_0\) for the reduct
and \(M_0=M\cap B_0\). For each formula the assertion that an
existential test over the predicate has a witness there whenever it
has a witness in the ambient model is first-order. It passes to the
substructure, so \(M_0\preceq B_0\). The finite fiber bounds, membership
or nonmembership in the base, and the complete type of the designated
tuple over the empty set are preserved. All subsequent extensions
and diagram joins can thus start from countable data.

\paragraph{Ramsey thinning.}
For finitely many colors on increasing tuples of a fixed length,
an infinite list has an infinite homogeneous sublist. We argue by
induction on the length, starting with the pigeonhole principle. After
choosing an index we thin the tail by induction with this index prefixed
and repeat within that tail. Infinitely many chosen indices have the
same resulting color and give the required sublist.
Failure of the corresponding finite assertion for a fixed target
size would give an infinite bad coloring by successively choosing
initial segments with arbitrarily long bad extensions. Successive
thinnings handle finitely many tables.

\begin{lemma}[Passage to a sequence]\label{lem:seq}
Fix a countable language, a theory and a fixed finite tuple of
variables for each position. Let the requirements be first-order
schemes on increasing sublists, each formula imposed on every
increasing sublist of its specified length. Suppose every finite
part holds on arbitrarily long finite lists in models of the theory
and survives restriction. One may include fixed auxiliary functions
for data on index pairs. There is a model with an order-indiscernible
sequence satisfying the schemes, indexed by a block \(I\) of order
type \(\omega\) followed by \(p<q\), or by a second infinite block.
Here indiscernibility means equality of complete types on increasing
sublists of equal length.

There is an elementary hull \(M\) of the first block such that for
fixed term tuples \(u_p,v_q\) at the indicated positions,
\(\tp(u_p/Mv_q)\) is finitely satisfiable in \(M\). A term distinct
on distinct indices is outside \(M\) at a later index. A term on
increasing pairs taking different values on disjoint pairs is
outside \(M\) at \((p,q)\).
\end{lemma}

\begin{proof}
The order in which we expand the language matters for the hull.
After including the auxiliary functions, we add witness functions
for all existential formulas, repeating in the growing language
and using a default value on the ambient universe where necessary.
Only then do we add temporary constants for the sequence. On models
expanded by these choices, Ramsey thinning with the relevant finite
truth vectors as colors gives any finite fragment of indiscernibility.
Compactness supplies the sequence.

After forgetting the temporary constants we take the hull of the tuples
on \(I\) under the functions. The witnesses make this hull elementary.
For a finite conjunction over \(Mv_q\) express the parameters from
\(M\) as terms on finitely many indices from \(I\). Replace \(p\) by
an index of \(I\) after all of them. The increasing order is unchanged,
so the new tuple in \(M\) witnesses the conjunction. Equality to any
such earlier term would likewise force the same equality on two
later indices, or on two disjoint increasing pairs beyond the
parameter indices, contradicting distinctness. These comparisons
can all be made on the infinite tail of \(I\) after those finitely
many indices. Finally discard the auxiliary symbols. No stability
assumption on the choices is involved.
\end{proof}

\subsection{From singleton tests to arbitrary blocks}

An argument for a single row and a single column element will
have to apply to a row tested against a whole tuple of arguments.
The extra freedom to mark a finite set will let us remove one
coordinate of a putative counterexample.

\begin{lemma}[Tuple stability]\label{lem:tuples}
For each fixed FO formula on two nonempty blocks of real variables
with a fixed finite palette, the ladder orders in \(\cK\) are
uniformly bounded over all finite interpretations of the marks.
A fixed number of additional parameters is allowed.
\end{lemma}

\begin{proof}
Naming the parameters by singleton marks, choose a counterexample
over all formulas and finite palettes with the smallest sum of
block lengths. Since \(\Gamma\) excludes two singletons, we may
transpose and reverse so that the columns are \((b_j,z_j)\) with
\(b_j\) nonempty and \(z_j\) a single real entry. Write \(a_i\)
for the rows. Ramsey thinning makes the value of
\(\phi(a_i,b_j,z_k)\) on distinct indices depend only on their
order. One six-bit table occurs on arbitrarily long lists.

Orders differing by an adjacent exchange give the same bit. Otherwise
fix the remaining index at the appropriate extreme, name its block
by singleton marks and interleave the other two lists. The different
bits produce unbounded order patterns with smaller total arity.
Adjacent exchanges connect the six orders, so write \(e\) for their
common bit.

We can now isolate the diagonal choice of the last entry. On disjoint
interleaved row and column index sets we mark precisely the \(z_k\) of
the columns by a new finite predicate \(U\). Then
\[
 \exists z\,\bigl(U(z)\land[\phi(a_i,b_j,z)\ne e]\bigr)
       \quad\Longleftrightarrow\quad \phi(a_i,b_j,z_j)\ne e .
\]
Every other column index differs from both \(i\) and \(j\) and gives
\(e\), even if some marked values repeat. The new test gives an
unbounded pattern or its complement on the shorter blocks \(a_i,b_j\).
This contradicts minimality.
\end{proof}

\begin{definition}[Full structure]\label{def:full}
Keep the original sort of \emph{real} elements and adjoin finitely
many interpreted sorts. Each is a definable domain of fixed-length
real tuples modulo a definable equivalence. All predicates are FO on
representatives and invariant under changing representatives.
We call this the full structure and allow successive definitions
using earlier sorts.
\end{definition}

Here and below definitions used uniformly on \(\cK\) are parameter-free
unless parameters are indicated. Substituting representatives,
equivalences for equality and domain restrictions for quantifiers
translates every full formula back to the real language. Flattening
successive tuples gives fixed lengths. Representative maps and their
defining clauses persist in elementary extensions. Every point in
an elementary submodel has a representative there. Thus
Lemma~\ref{lem:tuples} applies to all full formulas, including ones
with interpreted parameters. At this stage all additional marks
are on real elements. The freedom to mark quotient points themselves
in Sections~\ref{sec:A5} and~\ref{sec:D3} requires separate arguments.

\section{Products, components and allowed sorts}\label{sec:products}

Fix an elementary submodel \(M\) of a full structure over \(\cK\).
We will need to decide when a point represented by many real entries
can be treated like a single vertex. We first describe independence
for tuples and then prove a stronger statement for one real element.

\subsection{Products of types}

A family of sets with the finite intersection property extends to
an ultrafilter. Well order all subsets, successively adjoining a set
or its complement while preserving that property. If neither choice
worked, the two finite obstructions together would violate the property.
Taking unions at limits and closing under finite intersections and
supersets gives the required ultrafilter. We call a set in it
\emph{large}. The limit of a bit along
an ultrafilter is the bit with large inverse image.

\begin{lemma}[Commuting limits]\label{lem:limits}
For any bit matrix \(D(u,v)\) of bounded ladder height and ultrafilters
\(P,Q\) on its two sides,
\[
     \lim_{u\to P}\lim_{v\to Q}D(u,v)
       =\lim_{v\to Q}\lim_{u\to P}D(u,v).
\]
The function \(f(v)=\lim_{u\to P}D(u,v)\) is determined by the
values of finitely many rows at \(v\).
\end{lemma}

\begin{proof}
If the limits were \(e\) and \(1-e\), choose successively a row
\(u_i\) of inner column limit \(e\) giving \(1-e\) on all earlier
columns, then a column \(v_i\) of inner row limit \(1-e\) giving
\(e\) on every row chosen so far. Each choice is possible because it
requires only a finite intersection of large sets. The resulting rows
and columns give arbitrarily long order patterns.

For the second assertion, suppose no finite row set determines \(f\).
For each such set \(S\) we can then choose two columns \(v^0_S,v^1_S\)
agreeing on \(S\) with
\(f(v^b_S)=b\). An ultrafilter on the finite sets containing all
upper cones exists by finite intersections. Its images under the
two choices of column give the same limit on every row and opposite
limits on \(f\), contradicting commutation.
\end{proof}

For a type \(p\) over \(M\) choose an ultrafilter \(P\) on tuples of
\(M\) containing the traces of its formulas. This is possible by
finite satisfiability. For two types \(p,q\) with choices \(P,Q\)
define \(p\otimes q\) on formulas over \(M\) by
\[
            (p\otimes q)(\phi)
              =\lim_{u\to P}\lim_{v\to Q}\phi(u,v).
\]
Finite intersections give a consistent complete type with the
diagram of \(M\). By Lemmas~\ref{lem:tuples} and~\ref{lem:limits}
the factors commute with their variables. Putting each factor
innermost shows that only its type matters, since all other
variables then have values in \(M\).

For longer products one may realize the type of the suffix in an
extension. With the outer variables fixed in \(M\), integrating out
the suffix amounts to using that realization as a parameter. The
two adjacent factors thus commute by the same ladder argument, which
allows parameters. Equivalently, the finite determination in
Lemma~\ref{lem:limits} gives the integrated test on \(M\) by a
Boolean table on finitely many instances. Consecutive limits give an
ultrafilter on the corresponding tuples by applying the limits to
indicators of sets. This permits grouping, and permutations permit
grouping any sublist. Marginals and definable maps over \(M\) respect
these products by substitution. For a partial map its domain must
belong to the type under consideration.

\begin{definition}[Independence]\label{def:independent}
We write \(u\perp_M v\) when
\(\tp(u,v/M)=\tp(u/M)\otimes\tp(v/M)\).
\end{definition}

Equivalently \(\tp(u/Mv)\) is finitely satisfiable in \(M\).
An ultrafilter witnessing finite satisfiability gives the displayed
product, since for each row in \(M\) the inner limit evaluates its
actual formula at \(v\). Conversely the outer row limit witnesses
every finite conjunction true in the product. Independence is
symmetric and a point of \(M\) is independent of every tuple. A
point outside \(M\) is dependent on itself. Indeed, its ultrafilter
avoids every finite subset of \(M\), so independent copies have
equality bit zero. All these assertions hold also for interpreted
points. Elementary extension leaves the types and independence of
existing tuples over \(M\) unchanged.

\subsection{The effect of a single marked element}

The product calculus alone describes how two independent tuples
behave. To divide the real elements into components we need to
know what happens when a single point is added. If the point could
destroy independence on both sides, copies of it would distinguish
individual cells in an arbitrarily large array.

With independence read as finite satisfiability, the alternative in
Lemma~\ref{lem:one} is the finite-satisfiability dichotomy of
Braunfeld and Laskowski~\cite[Definition~3.1 and Theorem~1.1]{bl}
(see also the corrigenda~\cite{blcorr}). Their characterization of
monadic NIP (absence of the independence property in all unary
expansions) concerns complete theories with infinite models. Here
\(\Gamma\) need not be complete, and in infinite models we only
control finite marks on real elements. We derive the alternative
directly by marking finitely many witnesses.

\begin{lemma}[Adding one real element]\label{lem:one}
For finite real tuples \(a,b\) and one real element \(z\),
\begin{equation}\label{eq:one}
   a\perp_M b\quad\Longrightarrow\quad
       (a,z)\perp_M b\quad\text{or}\quad a\perp_M(b,z).
\end{equation}
\end{lemma}

\begin{proof}
Suppose both conclusions fail, and suppress the base \(M\) in types. We
can separate the triple from all relevant products by a single formula
\(\psi(a,b,z)\) over \(M\) true on the
triple and false on each of
\[
  \tp(a,z)\otimes\tp(b),\qquad
  \tp(a)\otimes\tp(b,z),\qquad
  \tp(a)\otimes\tp(b)\otimes\tp(z).
\]
The third product would imply both conclusions by grouping.
We obtain the formula by conjoining a distinguishing formula for each
product, orienting the variables by name and replacing any interpreted
parameters by real representatives in \(M\).

For any \(s\ge1\) take the independent product of blocks
\(a_1,\ldots,a_s,b_1,\ldots,b_s\) of the individual types.
For each cell \((i,j)\) add \(z_{ij}\) such that
\((a_i,b_j,z_{ij})\) has the original triple type in product with
the other blocks. Deleting the new entry gives the prescribed
marginal by \(a\perp_M b\). The diagram argument therefore adjoins
the witnesses successively, with no requirements between them.
Taking marginals gives
\[
                  \psi(a_k,b_l,z_{ij})\quad\Longleftrightarrow\quad
                  (k,l)=(i,j).
\]
Indeed, missing just the column, just the row or both gives the three
excluded products in order. If we mark exactly the \(z_{ij}\) with
\(i\le j\), existentially testing this one finite mark produces ladders
of
arbitrary order on the two tuple blocks, contrary to
Lemma~\ref{lem:tuples}.
\end{proof}

The decomposition into components over a model has its antecedents
in Baldwin and Shelah's analysis of coding and dependence of singletons
under unary expansions~\cite[\S4.2, Remark~4.2.5, Lemma~4.2.6 and
Theorem~4.2.9]{bs}. We give the product formulation for real elements
and then extend it to the quotient sorts used as vertices.

\begin{proposition}[Real components]\label{prop:real}
Dependence on real elements outside \(M\) is an equivalence relation.
Call its classes the \emph{logical components over \(M\)}. Every
finite real tuple has product type over \(M\) across its distinct
components, with entries in \(M\) fixed.
\end{proposition}

\begin{proof}
We already have reflexivity and symmetry. For transitivity, two
independent endpoints with a common dependent element would
contradict~\eqref{eq:one}.

For the product assertion we first take one point per component and
induct on their number, the case of two points being the definition. For
at least three,
partition all but the last into two nonempty groups. They are
independent by induction. By~\eqref{eq:one} the last point can be
attached to one of the groups independently of the other. The
enlarged group still has fewer points than the entire list and so
has product type by induction. When adding a further entry to a
represented component we group that component against all the others.
The alternative in~\eqref{eq:one} making the new point independent
of its own component is impossible on taking a marginal. Hence the
enlarged component block remains independent of the rest. This
proves the full product assertion.
\end{proof}

\subsection{Which interpreted points can serve as vertices?}

If every pair could be a vertex, its two projections would already
give subdivisions of arbitrarily large complete bipartite graphs
between disjoint sets of real elements. We therefore restrict the
domain on which pairs may be used. For a longer list there is another
way to prevent the same difficulty. We can require that any short
sublist of a prescribed size determine the point, however the other
entries are chosen.

\begin{definition}[Allowed sorts]\label{def:allowed}
A biclique \(K_{s,s}\) in a binary predicate consists of \(s\)
distinct entries in each role with all cross tests true. The two
roles are treated separately, even on the same sort. We do not
require disjoint lists across the roles. All the
following presentations are fixed FO interpretations over \(\cK\).
Start with the real sort and apply the following rules finitely often.
\begin{enumerate}
\item A tagged copy, definable subset or definable image of a subset
of one earlier sort is allowed.
\item A sort of pairs from earlier sorts on a definable relation
excluding a fixed \(K_{s,s}\) throughout \(\cK\) is allowed.
\item A point may be presented by a list of \(k\) points of an earlier
sort, where \(k\ge2t-1\) and \(t\ge1\). Every point must have a
presentation. For each fixed set of \(t\) positions, agreement there
between any two presentations implies equality of the presented
points. Thus a definable partial function of that sublist recovers
the point, by quantifying the remaining entries.
\end{enumerate}
\end{definition}

Say a component \emph{supports} a point if a finite real tuple from
the component defines it over \(M\), meaning that a formula with
those data singles it out.

The reason for these three rules is that an auxiliary vertex outside
the model must be tied to just one real component. This remains true
even when its presentations involve several components.

\begin{proposition}[Support]\label{prop:support}
Every allowed point outside \(M\) has a unique supporting component.
Tuples of allowed points with disjoint sets of supporting components
are independent over \(M\), ignoring entries in \(M\). Two allowed
points outside \(M\) are independent if and only if their supports
differ.
\end{proposition}

\begin{proof}
Uniqueness comes first. Definitions from different components would
make the point independent of itself by Proposition~\ref{prop:real},
which is impossible outside \(M\). For existence we induct along the
sort construction. The real case is immediate and unary images
inherit a support. In the pair rule two outside entries with
distinct supports would be independent. A product of \(s\) copies of each type over
\(M\) gives \(s\) distinct entries in each role with the original
cross type. This violates the exclusion in an elementary extension.
Thus at most one outside component is needed.

The list rule needs a way to eliminate components that occur too
rarely. Collect the finitely many supporting components of the
entries outside \(M\), choosing in each a real block defining all
its entries over \(M\). These blocks have product type. If each of
two subfamilies defines the point over \(M\), we claim that their
intersection already defines it. Indeed, write the two definitions as
\(f(a,b)=g(a,c)\), with \(a\) the common blocks and \(b,c\) the
respective differences. Since \(b\perp_M(a,c)\), some \(b_0\) in
\(M\) realizes this equality with both functions defined, by finite
satisfiability. Thus \(f(a,b_0)\) suffices.

If a component accounts for at least \(t\) entries, it defines the
point. Otherwise deleting any one component leaves at least
\(k-(t-1)\ge t\) entries, including any entries in \(M\).
Consequently the point is definable over \(M\) with any one
component omitted. Successive intersections of these defining
families leave no component, putting the point in \(M\), just as
when all entries lie in \(M\) to begin with. This completes the
induction. Taking definable images of the product in
Proposition~\ref{prop:real} gives the assertion for tuples with
disjoint support sets.

For the converse on two outside points, suppose \(u\perp_M v\)
and choose defining real tuples \(a,b\) for them from their respective
components. The marginal argument lets us extend the product twice.
First we realize \((u,a')\) of the type of \((u,a)\) independently
of \(v\), keeping \(u,v\) fixed. We then extend the other factor
to \((v,b')\) independently of \((u,a')\). All entries of \(a'\) lie in
one component because the types over \(M\) of the real pairs are
preserved. It supports \(u\) and so is the original component
by uniqueness. The same holds for \(b'\) and \(v\). The two new real
tuples are independent, forcing these components to differ.
\end{proof}

The threshold \(2t-1\) is sharp for this rule alone. For \(t\ge2\)
over a pure set, present every ordered pair \((u,v)\) by \(t-1\)
copies of \(u\) followed by \(t-1\) copies of \(v\). Every \(t\)
positions determine the pair. Yet the two functional projections
on this sort would give a once-subdivided complete bipartite graph
between disjoint sets of real points. A unary mark on the pairs
could even specify an arbitrary binary relation.

\section{Joint sparsity and finite invariant families}\label{sec:joint}

Subdivide each edge of a clique once and put its two halves in
different color classes. Each color forms a star forest, yet
together the two forests give a shallow
clique minor of the original order. Thus we have to control paths
whose edges come from different predicates. What makes our
construction work is that all the predicates refer to the same
real components. A path avoiding the model has constant support
even as the predicate witnessing each successive edge changes.

For monotone classes of finite relational structures, Braunfeld,
Dawar, Eleftheriadis and Papadopoulos proved that NIP is equivalent
to nowhere density of the Gaifman graphs~\cite[Theorem~1.1]{bdep}.
Dreier, M\"ahlmann, Siebertz and Toru\'nczyk developed flip-flatness
and indiscernible sequence methods for graphs~\cite[Theorems~3 and~10]{dmst}.
Przybyszewski and Toru\'nczyk relate nowhere density of Gaifman
graphs to stability of the monotone closure and to monadic stability
together with weak sparsity of the Gaifman graphs~\cite[Theorem~10]{pt}.
They connect forking over models with flip independence at all
radii~\cite[Theorem~16]{pt} and characterize monadic stability of
relational classes by flip-flatness and a separation
game~\cite[Theorem~19]{pt}.

Here the input Gaifman graphs may be complete. Moreover, an arbitrary
unary mark on a quotient sort pulls back to a set of real tuples,
which need not be specified by unary marks on their entries.
Proposition~\ref{prop:support} lets us work instead with the unique
real component supporting each allowed point outside the model.
We use this support to control paths across all stored predicates.

\begin{definition}[Sparse encoding]\label{def:encoding}
A sparse encoding has finitely many disjoint tagged allowed sorts,
FO unary predicates and FO binary predicates, each binary predicate
excluding some fixed biclique throughout \(\cK\). Its underlying
simple graph joins distinct points occurring together in any stored
binary predicate in either order. The \emph{visible language}
consists of the tags and the stored predicates. Its formulas
translate to the full language. For \(M\preceq B\) we use \(H-M\)
for deletion of the points of \(M\) in the visible sorts of \(H\).
\end{definition}

\begin{lemma}[Paths off a model]\label{lem:path}
In the graph of a sparse encoding, all vertices of a path avoiding
\(M\) have the same support over \(M\). In particular no such path
connects independent outside points.
\end{lemma}

\begin{proof}
If the ends of an edge had distinct supports, they would be independent
by Proposition~\ref{prop:support}. Taking products with as many copies
of each type as the exclusion size of the predicate witnessing the
edge would give distinct copies in either role, with that predicate
true on every cross pair. This contradicts its exclusion. Equality
of supports therefore propagates along the path, and the last assertion
follows from the converse in Proposition~\ref{prop:support}.
\end{proof}

\begin{theorem}[Joint sparsity]\label{thm:joint}
For a fixed sparse encoding and every integer \(r\ge0\), some \(b\)
excludes a depth-\(r\) \(K_b\) in the underlying graph for every
model in \(\cK\), including infinite models.
\end{theorem}

\begin{proof}
Suppose some fixed \(r\) allows unbounded clique orders. We shall
obtain two independent centers connected by a path missing the
model. Choose one center per branch set and, for each increasing
index pair, a path of length at most \(2r+1\) between the centers
inside the two sets, using one connecting edge. Paths on disjoint
index pairs are disjoint. Thinning first by the individual endpoint
sorts and then by the length and ordered word of sorts along each
path, including both endpoints, gives one such choice on arbitrarily
long lists.

To apply Lemma~\ref{lem:seq} to the centers we include auxiliary
functions selecting each internal path position from the two centers,
with arbitrary defaults elsewhere. The path requirements and
disjointness for disjoint index pairs are first-order schemes on at
most four indices. The centers at \(p,q\) are independent over the
earlier hull by finite satisfiability. Both centers are outside the
hull by distinctness, and each internal vertex is outside by
distinctness on disjoint pairs. This contradicts Lemma~\ref{lem:path}.
The argument allows successive edges to come from different
predicates, including predicates introduced in different parts of
a construction.
\end{proof}

\subsection{Decision trees and invariant profiles}

In the agreement proof two families of tests will be translates
of a single test by automorphisms of the visible graph. One family
would force an eventual zero on every row, the other an eventual
one. Since the exceptional indices may depend on the row, there
need be no single index at which to compare all rows. Finite rank
will let us make the comparison on a finite invariant family of
limit profiles instead.

\begin{definition}[Row rank]\label{def:rank}
For a bit test \(D(w,z)\) a full binary decision tree of depth \(d\)
has tests \(z\) at its internal nodes and outgoing edges labeled
\(0,1\). Every root-to-leaf path of answers must be realized by a
single row \(w\). The row rank \(\rk D\), also called the Littlestone
dimension~\cite{littlestone}, is the supremum of such depths, with
rank \(-1\) for no rows. A row's \emph{profile} is the function
\(z\mapsto D(w,z)\).
\end{definition}

\begin{lemma}[Finite rank]\label{lem:rank}
Each fixed full FO test on two tuple blocks has uniformly finite row
rank on \(\cK\), also with a fixed number of parameters.
\end{lemma}

\begin{proof}
Suppose the ranks were unbounded. We name tests at all internal
nodes of an infinite binary tree and require a separate witnessing
row for each specified finite path. A sufficiently deep finite tree
meets every finite part of these requirements, so compactness and
passage to a countable elementary submodel give a countable matrix
containing the tests and witnesses.
Along each infinite path the sets of rows realizing its finite prefixes
have the finite intersection property. A row ultrafilter extending
them gives a limit profile agreeing with the entire path. Distinct
paths give different profiles at their first split.

By tuple stability and Lemma~\ref{lem:limits}, every such limit
profile is a Boolean table on finitely many rows. There are only
countably many choices of these data, whereas the infinite binary
paths are uncountable by diagonalization.
\end{proof}

\begin{lemma}[A finite invariant set]\label{lem:finite}
Let a group \(G\) act on a nonempty countable set \(W\) and a
countable test set \(Z\), preserving a finite-rank test \(D(w,z)\).
In the closure of the row profiles under finite agreement there is
a nonempty finite \(G\)-invariant set of profiles.
\end{lemma}

\begin{proof}
A profile is in the closure if every restriction to finitely many
tests occurs on a row. Give the closure the topology of finite
agreement. It is compact by diagonal subsequences on the countable
coordinates, or by finite branching on successive initial segments.
Its rank cannot increase, since a finite tree uses finitely many
tests. The action \( (g f)(z)=f(g^{-1}z) \) preserves the closure.

To find a finite invariant family, we repeatedly remove all isolated
profiles. At each step the remaining set is closed and invariant.
A point surviving \(j\) removals has a tree of depth \(j\) in the
original closure in every basic neighborhood of the point. For
\(j=0\) we need only the point itself. At the induction step there
are two distinct points in the neighborhood surviving the previous
removals. A test distinguishing them splits the neighborhood into
two smaller ones to which we can apply induction. Finite rank thus
forces the process to terminate. Its last nonempty set is compact
and discrete, hence finite.
\end{proof}

\begin{corollary}[Opposite eventual answers]\label{cor:orbit}
Under the hypotheses of Lemma~\ref{lem:finite}, fix \(z_*\in Z\).
There are no infinite lists \(g_s,h_s\) in \(G\) such that for
every \(w\in W\)
\begin{equation}\label{eq:orbit}
 \begin{aligned}
 D(w,g_s z_*)&=0 &&\text{for all but at most one index }s,\\
 D(w,h_s z_*)&=1 &&\text{for all but at most one index }s .
 \end{aligned}
\end{equation}
The exceptional indices may depend on \(w\).
\end{corollary}

\begin{proof}
Both restrictions pass to the closure because at most two tests witness
a violation. If a member of the finite invariant family has
bit \(1\) at \(z_*\), its \(g_s\)-translates have bit \(1\) at their
respective \(g_s z_*\). By finiteness the same translate must serve two
indices, contradicting the first restriction. A bit \(0\) at \(z_*\)
leads to the same contradiction with the \(h_s\).
\end{proof}

\section{Two independently varying positions}\label{sec:two}

We now isolate a property of a complete tuple type that makes it
possible to lower arity. For example, if two entries form a pair
in the graph of a function, one vertex suffices to record both.
The relevant generalization of a function graph is a definable
relation excluding some biclique. We call such a formula small.
The adjective refers to the rectangles it can contain, regardless
of how many pairs satisfy it.

\begin{definition}[Small formulas and free pairs]\label{def:free}
Fix allowed sorts for the two roles. A parameter-free full formula
\(B(u,v)\) is \emph{small} if for some \(s\ge1\) it excludes \(K_{s,s}\)
on all of \(\cK\). A complete pair type over the empty set is
\emph{free} if it contains no small formula.
\end{definition}

Extra definable sorts can always be translated away. Thus adjoining
such sorts later does not change freeness.

\begin{lemma}\label{lem:free}
A pair type is free if and only if it has a realization by two
independent points outside some elementary submodel \(N\). For an
existing realization of a free pair in a countable model one can
find such an \(N\) in a countable elementary extension, keeping the
pair and any other designated entries.
\end{lemma}

\begin{proof}
Every finite conjunction in a free type holds on arbitrarily large
complete rectangles. Pairing the two lists by index, we require
distinctness in each role and impose the conjunction on every
row-column pair, including equal indices. Lemma~\ref{lem:seq} then
applies to the entire type, since each finite part uses just one
such conjunction. The row at \(p\) and the column at \(q\) both
lie outside the earlier hull and are independent by finite
satisfiability. Joining diagrams over this pair preserves an existing
realization. Conversely, the product of arbitrarily many copies of
each of two independent outside points realizes complete rectangles
of their pair type.
\end{proof}

Write \(u\in\acl(C)\) if some formula over finitely many parameters
from \(C\) puts \(u\) in a finite set. An element algebraic over a
model belongs to it, by counting that finite set using elementarity.
If \(u\notin\acl(C)\), each finite conjunction in its type over \(C\)
has infinitely many solutions. Hence the same type can be realized
outside any prescribed countable list by adjoining the inequalities
to an elementary diagram.

The next step concerns a possible dependence hidden by parameters.
For instance, a function defined with parameters in \(M\) need not
itself give a small parameter-free relation. We show that mutual
algebraicity nevertheless puts the pair in some such relation.

\begin{lemma}[Interalgebraicity]\label{lem:interalg}
Let \(a,b\) be allowed points outside \(M\) with
\(a\in\acl(Mb)\) and \(b\in\acl(Ma)\). Then their type over the
empty set is not free.
\end{lemma}

\begin{proof}
Suppose the type is free. We will compare two bases, one witnessing
interalgebraicity and the other independence, and use their different
effects on copies of the pair to construct a ladder. First we apply
the countable reduction of Section~\ref{sec:logic} to the pair over
\(M\), retaining the data for both algebraicity assertions. Write
\(M\) for the resulting countable base. Lemma~\ref{lem:free} gives
a common countable extension in which \(a,b\) are independent
outside a second countable base \(N\). Their supports over \(N\)
are distinct components \(A,B\).

\emph{Copies over the first base.}
Starting with \(t_0=(a,b)\), choose pairs \(t_i=(a_i,b_i)\) so
that every finite sublist realizes the product of copies of
\(\tp(a,b/M)\). For \(i>0\) require in addition that neither entry
belongs to \(\acl(M\cup N)\).
For this purpose we choose an ultrafilter on pairs in \(M\) for
\(\tp(a,b/M)\). At each step we take its limit against all parameters in
a countable model containing both bases and the preceding data,
realizing the resulting type in an extension. Its joint type with the
previous pairs over \(M\) is the product by finite satisfiability.
Each coordinate ultrafilter avoids finite sets, so a finite set
defined over the current model is avoided as well. This gives the
required sequence. Permutation of products shows that every
ordering of any given number of distinct positions has the same
type over \(M\).

\emph{Support over the second base.}
For each \(i>0\), the supports of \(a_i,b_i\) over \(N\) coincide.
Suppose they differ. By the common type over \(M\) a fixed formula
with \(b_i\) and parameters in \(M\) puts \(a_i\) in a set of size
at most \(d\). Replace interpreted parameters by real representatives
in \(M\). Conjoin to the formula the condition that its fiber in the
first variable has size at most \(d\). Thus this bound holds for all
choices of the parameters.

Put those real parameters supported over \(N\) in the component
of \(a_i\) into \(c\), and the remaining ones outside \(N\), together
with \(b_i\), into \(e\). Parameters in \(N\) may stay in the base.
By Proposition~\ref{prop:support}, \((a_i,c)\perp_N e\).
If \(a_i\notin\acl(Nc)\), choose \(d+1\) distinct realizations of
its type over \(Nc\). Take the product over \(N\) of their joint
tuple including \(c\) with the type of \(e\). Each marginal on one
realization, the common \(c\) and the common \(e\) has the original
type. The bounded fiber would contain all \(d+1\) points. Hence
\(a_i\in\acl(Nc)\subseteq\acl(M\cup N)\), a contradiction.

\emph{Removing the parameters.}
Infinitely many later pairs therefore avoid at least one of \(A,B\).
After interchanging the roles if necessary, retain infinitely many
avoiding \(A\). Now \(a\) is independent over \(N\) of \(b\) and
any finite list of these pairs taken together. In particular it is
nonalgebraic over those data. Indeed any number of distinct product
copies of \(a\) can be realized against the same data, keeping the
data fixed by the marginal argument. Move \(t_0\) to the last position of
any such finite list and use permutation indiscernibility over
\(M\). In every finite list of distinct retained pairs, the first
entry of the last pair is nonalgebraic over its second entry and
all preceding pairs, without parameters from \(M\). Each putative witness of
algebraicity, including its finite fiber bound, is a first-order
test on that list.

In the resulting orientation \(a\in\acl(Mb)\), so we can choose a formula
\(D(x,y,z)\) and a tuple \(c_*\) in \(M\) such that
\(D(a_i,b_i,c_*)\) holds throughout and the \(x\)-fibers are uniformly
finite for every \(y,z\), guarded as above. We construct a new sequence
\(t'_i\) with the same ordered finite types over the empty set.
At each step we first realize the prescribed extension type of the
next pair. By nonalgebraicity we can keep the new second entry and
the preceding pairs fixed while varying the first entry within its
type to avoid the finitely many fibers for parameters \(c_j\) already
chosen, \(j<i\). We then choose \(c_i\) making \(D\) true on the
whole prefix through \(i\). Such a parameter exists by the prefix
type, since \(c_*\) worked on the old sequence. Thus
\[
                         D(t'_i,c_j)=[i\le j].
\]
This contradicts tuple stability. If there are no parameter variables,
the first entry would already be algebraic over the second, also a
contradiction.
\end{proof}

We are ready to pass from a free pair to a whole tuple. To replace
an entry by a majority without changing the answer, we will need to
vary it while controlling every other argument. We therefore seek
a realization with all but two positions in the base. We start with
two independent blocks outside it and use interalgebraicity to show
that minimal such blocks must be singletons.

\begin{lemma}[Two positions]\label{lem:two}
Let \(m\ge2\) and let \(\pi\) be a complete type over the empty set
of an \(m\)-tuple on allowed sorts. If every pair of distinct
positions has free type, there exist a realization \(x\models\pi\),
an elementary model \(M\) in its ambient structure and distinct
positions \(i,j\) such that
\[
        x_i,x_j\notin M,\qquad x_i\perp_M x_j,\qquad
        x_l\in M\quad(l\notin\{i,j\}).
\]
\end{lemma}

\begin{proof}
Lemma~\ref{lem:free} lets us realize a chosen pair independently outside
a countable model \(M_0\). After adding the remaining entries by type we
collect the positions supported in the two chosen components into
nonempty blocks \(I,J\). By Proposition~\ref{prop:support} the two
blocks and the tuple of remaining entries have product type over
\(M_0\), allowing entries in \(M_0\).

Take a countable elementary model \(M\) containing \(M_0\) and the
remaining entries. Realize the two blocks anew by the product of
their old ultrafilters on \(M_0\), evaluated against parameters
in \(M\). With the remaining entries fixed this gives the old joint
type over \(M_0\), since for tests with the two blocks in \(M_0\)
the remaining entries evaluate their own type. The same ultrafilters,
viewed as supported on \(M_0\) inside \(M\), give independence over
\(M\). Every block entry stays outside \(M\) by the equality test.

We now minimize \(|I|+|J|\) among countable configurations with two
nonempty independent blocks outside the base entrywise and all other
positions inside it. In this minimization we no longer insist on a
single support per block.

If \(i,j\in I\) are distinct and \(x_i\notin\acl(Mx_j)\), we can
reduce the first block. In fact, for a countable elementary \(M'\)
containing \(M,x_j\), we can realize the type of the \(I\)-block over
\(Mx_j\) with the entry at \(i\) outside \(M'\). Projecting any finite conjunction to that
position gives infinitely many choices, so all required inequalities
can be imposed.

Take the \(J\)-block by its old ultrafilter on \(M\) against \(M'\)
and the new \(I\)-block. Independence over \(M\) gives the original
joint type over \(M\). Writing \(x'_I,x'_J\) for the new blocks,
each entry of \(x'_J\) stays outside \(M'\) and
\(\tp(x'_J/M'x'_I)\) is finitely satisfiable in \(M'\). Move the \(I\)-entries now in \(M'\) to the
fixed positions. At least \(i\) remains and \(j\) has been removed,
contradicting minimality. Thus every ordered pair in \(I\) satisfies
the algebraicity assertion. If \(|I|\ge2\), Lemma~\ref{lem:interalg}
contradicts freeness. The same argument gives \(|J|=1\).
\end{proof}

\begin{remark}\label{rem:different}
The two positions are chosen after the full type is given. The lemma
does not permit prescribing the pair while fixing all other entries.
Two full types compatible with the same observations may require
different pairs.
\end{remark}

\section{Promoting coordinates by majority profiles}\label{sec:promotion}

In the example modulo \(17\), a test with equal group labels
excludes one residue from the corresponding group of rows. Which
residue it excludes depends on the test, but the same seventeen
rows work for every test. This uniformity is what we require of
a presenting list. We will choose its length so that taking
majorities in several coordinates is unambiguous and so that a
decision tree for profiles can be converted back into one for
individual rows.

Let \(R\) be a fixed full FO relation on \(m\ge2\) allowed sorts
\(X_1,\ldots,X_m\) with disjoint role tags. For the moment suppose
that in each role distinct points have distinct profiles against
all tuples in the other roles. Section~\ref{sec:assembly} will arrange
this by quotienting. We use uniform integer row-rank bounds \(d_i\ge1\)
with \(x_i\) as object and the remaining tuple as test, and write
\(d=\max_i d_i\). With \(L\ge1\) bounding the ladder heights in
all these orientations, we choose an odd \(k\) such that
\begin{equation}\label{eq:k}
 k>\max\{2(L^2+L),\,2^{d+1}L\}.
\end{equation}
All these choices are independent of the particular input. The
length \(k\) is a list length and may greatly exceed the arity \(m\).

\begin{definition}[Promotion]\label{def:promotion}
A presentation in role \(i\) is a list of \(k\) distinct members
of \(X_i\) such that at each original test tuple at most \(L\)
entries disagree with the majority. Identify presentations with the
same majority function on all original tests. Their quotient is
the sort \(P_i\). Replacing an argument in \(X_i\) by a point of
\(P_i\) is called \emph{promotion}.
\end{definition}

These conditions are first-order since \(k,L\) are fixed. Any
\(2L+1\) positions determine each majority. Since \(k>4L\),
the list rule applies with \(t=2L+1\). For \(S\subseteq [m]=\{1,\ldots,m\}\), write \(F_S\)
for the relation obtained by promoting exactly the roles in \(S\).
Here \(F_\varnothing=R\). There are two possible ambiguities. The
answer might depend on the presenting lists, or on the order in
which we take the majorities. Comparing the row and column majorities
of a single matrix resolves both.

\begin{lemma}[Simultaneous promotion]\label{lem:majority}
There are unique FO evaluations \(F_S\) such that for each \(i\in S\)
the value at a presented profile is the majority of
\(F_{S\setminus\{i\}}\) on any presenting list in role \(i\), with
at most \(L\) exceptions. Any order of promotion gives these values.
\end{lemma}

\begin{proof}
We induct on \(|S|\), the case of one promotion being the definition.
For two proposed last roles the presenting lists give a
\(k\)-by-\(k\) matrix with these roles unpromoted and the other
roles as prescribed. By induction every row and every column has at most \(L\) exceptions
to its own majority. If \(a\) row majorities have one value and
\(b\) column majorities have the other, every entry of their
rectangle is exceptional on at least one axis. Hence
\begin{equation}\label{eq:rectangle}
                              ab\le L(a+b).
\end{equation}
Both \(a,b>k/2\) are impossible by \(k>4L\), so the two successive
majorities agree. With \(b>k/2\) we get
\[
                    a\le L+\frac{L^2}{b-L}<L+1.
\]
Together with its transpose this bounds the exceptions at either
last step. We have proved agreement of the two orders for fixed
lists. To vary one list we can therefore promote its role before
the other last step, where independence of representatives follows
by induction. Comparing every pair of possible last steps proves
the claim. These tests are FO on representatives even when real
entries repeat.
\end{proof}

\begin{proposition}[Rank decrease]\label{prop:descent}
The bound in role \(i\) for \(F_S\) is \(d_i-\mathbf 1_{i\in S}\).
In particular every nonempty promotion strictly decreases the sum
of the stated bounds.
\end{proposition}

\begin{proof}
Suppose a tree exceeds the asserted bound by one level, and fix
one realizing object per leaf. We first remove the promotions
from the \emph{tests}. At each internal node we replace the promoted
coordinates of its test tuple one by one with individual list
members, keeping the answers on all the chosen objects below that
node. By Lemma~\ref{lem:majority} each replacement rules out at most
\(2^{d+1}L\) choices, so \eqref{eq:k} leaves a choice at every step.
All tests are now original.

If the object role was original, this contradicts its bound \(d_i\).
Otherwise the resulting tree has depth \(d_i\). At each leaf at most
\(d_iL\) members of a list presenting its realizing profile disagree
somewhere along the path. At least two distinct members remain since
\(k>2^{d+1}L\ge d_iL+1\).
An original test distinguishes them by profile distinctness.
Splitting each leaf by such a test gives an original tree of depth
\(d_i+1\), again impossible.
\end{proof}

\begin{example}[A ternary relation]\label{ex:ternary}
In each of three roles take \((g,u)\) with \(g\in\{0,1\}\) and
\(u\in\mathbb Z/17\mathbb Z\). A triple is true when its group
labels agree and its residues have nonzero sum. On any axis a
nonempty test column selects one group with a single point omitted.
In a three-ladder the last column would put all three rows in one
group, and the first would miss two of them while seeing the third.
This is impossible. After a positive answer, the remaining points
in one group have rank at most one, since any further split has a
side of size one. A first nonempty column leaves distinguishable
points on both sides, so the rank is two.

Thus \(L=d=2\) and \(k=17\) satisfy~\eqref{eq:k}. The members of
one group present a profile. Promoting any nonempty set of roles
to these group profiles leaves precisely agreement of the three
group labels. Before promotion the omitted residue in one role
depends jointly on the other two arguments.
\end{example}

For an explicit decoding in Example~\ref{ex:ternary}, take the row
quotients \(X_i\) of Theorem~\ref{thm:encoding}, each of size \(34\).
We may add \(B(x,y)=[\max_i |X_i|\le34]\) on the first two roles
to the exceptions of Corollary~\ref{cor:predictor}, since it excludes
\(K_{35,35}\) throughout \(\cK\). On \(Z_B=\{(x,y):B(x,y)\}\)
store the binary test \(D((x,y),z)=R(x,y,z)\), which itself excludes
\(K_{35,35}\) since \(Z_B\) is empty unless \(|X_3|\le34\).
For \(x=(g,u)\) and \(y=(g,v)\) the missing neighbor in group \(g\)
is exactly \((g,-u-v)\), so the two projections and \(D\) recover
the bit lost by every group majority.

\subsection{Profiles of independent sequences}

No fixed size bound covers the general case. For a complete type
avoiding every small formula on every pair, Lemma~\ref{lem:two}
gives two entries that we can vary independently over a model
containing the others. Their joint copies give a constant array of
answers, whose bit survives either majority. We first show that
the copies on each axis really do present a profile.

\begin{lemma}[Stream profiles]\label{lem:stream}
For \(x\in X_i\setminus M\) take a sequence \(x^0=x,x^1,\ldots\)
of product copies of its type over \(M\), called a stream.
Every \(k\)-sublist presents the same \(p_i\in P_i\cap M\).
For each fixed test, including any promotions in the other roles,
all but at most \(L\) stream entries give the answer obtained by
using \(p_i\).
\end{lemma}

\begin{proof}
Extending the product marginal successively and taking a union gives
the stream in a countable elementary extension, with distinct entries.
At each original test one bit must occur with at most \(L\) exceptions.
Otherwise each bit would occur at least \(L+1\) times, allowing
every pattern of length \(L+1\) on the same \(L+1\) chosen entries
as the test varies. Indeed, we can first select distinct indices
giving the desired bits in order, using arbitrary permutations.
Equality of the ordered product types transports the existential
assertion about the test to our chosen entries. Taking the successive
column patterns of a ladder of order \(L+1\) gives a contradiction.

Every \(k\)-sublist therefore presents the same profile. Two disjoint
such sublists are independent and both define the profile, which
puts it in \(M\). For tests with other promotions apply
Lemma~\ref{lem:majority} on every \(k\)-sublist. Any \(L+1\)
exceptions could be included in one such sublist, which is impossible.
The assertion persists in extensions, since each presentation and
its universal agreements are first-order.
\end{proof}

\begin{corollary}\label{cor:board}
If just two original entries are outside \(M\) and they are independent
over \(M\), take their streams in a joint product extending that pair.
Every pair of stream entries gives the original bit with the other
positions fixed. Replacing either or both by their profiles gives
the same bit, also when the other entry stays at its initial value.
\end{corollary}

\begin{proof}
Since all pairs have the original type over \(M\) and all other
entries are there, the array of answers is constant. Taking the
majority first on one axis and then on the other preserves its value.
\end{proof}

\section{Two pointed encodings on a common graph}\label{sec:swaps}

Suppose we can read every relation in which at least one argument
has been promoted. Corollary~\ref{cor:board} would tell us how to
read the original bit if we knew which two positions to vary and
which profiles to use. But the choice in Lemma~\ref{lem:two} is
made in the full language. Two full completions of the same visible
data might choose different pairs, and even for the same pair they
might supply different profiles. We compare the completions directly.

With \(R,X_i,P_i,F_S\) as in Section~\ref{sec:promotion}, suppose
that the sparse encoding \(H\) contains the sorts \(X_i,P_i\) and has
fixed visible formulas defining all \(F_S\) for \(S\ne\varnothing\).
It may contain additional data. We require only the ability to
\emph{evaluate} a promoted relation. Which lists present a given
profile may be invisible.

\begin{theorem}[Agreement]\label{thm:agreement}
Consider two full structures over \(\cK\), each pointed by an
original tuple in \(\prod_i X_i\). Suppose every pair of positions
in each tuple has free full type and the tuples have the same
complete type over the empty set in the visible language. Then their
\(R\)-bits agree.
\end{theorem}

Suppose the two bits are \(0,1\), respectively. We retain the
pointed tuples and their representatives in countable elementary
substructures as in Section~\ref{sec:logic}. Translating visible
formulas preserves the type comparison. Applying Lemma~\ref{lem:two}
separately to the two complete full types gives bases \(M,N\) and
two-element sets \(I,J\) of varying positions. The joint streams
of Corollary~\ref{cor:board} on each side yield profiles \(p_i\in M\)
for \(i\in I\) and \(q_j\in N\) for \(j\in J\), respectively.

It is important that we have made these choices before identifying
the visible structures. The original tuples still have the same
visible type because each realization has its prescribed full type.
We now put both choices on a common graph. Section~\ref{sec:agreement}
will finish the proof by comparing them there.

\subsection{Identifying the visible graphs and moving stream entries}

We need two kinds of freedom in the common graph. We must be able
to move a stream entry while fixing its own base, and later to
confine the move to two connected components. The first step uses
elementary diagrams. The second uses the fact that every visible
predicate is unary or binary.

\begin{lemma}\label{lem:common}
After countable elementary extensions the two full structures may
be taken to have the same visible part \(H\) and the same pointed
tuple \(x\). For each stream there are visible automorphisms carrying
its first point to each of its other points and fixing the visible
part of its own original base pointwise.
\end{lemma}

\begin{proof}
Name the pointed tuple by constants. Since the pointed visible
structures are elementarily equivalent, we can join the visible
elementary diagram of the first to the full diagram of the second.
Indeed, existentially quantifying the new names in any finite part
of the additional diagram gives a visible test of the distinguished
tuple, true also on the second side. This embeds the first visible
part elementarily in the visible part of a full elementary extension
of the second.

To reverse the inclusion, we extend the first full structure to include
the enlarged second visible part over the original first visible part.
Elementarity of the inclusion makes the same finite argument work with
parameters. Alternating these steps and identifying the images gives
interleaving chains, so at the unions the visible parts coincide.
The full languages outside the visible part are kept separate,
and both original bases remain elementary in their own structures.

Forget the distinguished constants for the automorphism assertion.
For each stream the map sending its first point to a specified later
point over its own visible base is partial elementary, by equality
of the full types over that base and translation of visible tests.
Regard the two full structures as one structure with shared visible
sorts and private copies of the remaining sorts and symbols.
A partial elementary map in the visible language can be extended
over one more visible point by imposing its transported visible
type over the range in an elementary extension of this combined
structure. Each finite part is possible by elementarity of the
partial map, by quantifying the new point. We do the same for the
inverse maps. At each of countably many stages, countably many such
steps suffice to cover every visible point of the preceding stage on
both sides of every map. We may pass to countable elementary submodels
containing these data. The unions of the maps are automorphisms of the
common visible union. Both full structures have extended
elementarily. The maps themselves need only preserve the visible
language.
\end{proof}

We now use ordinary connected components of the graph of \(H\),
reserving logical components for supports. Write \(M,N\) also for
their visible parts. For \(i\in I\) let \(U_i^s\) be the component
of the \(s\)-th stream point in \(H-M\), with \(U_i^0=U_i\) containing
\(x_i\). For \(j\in J\) define \(V_j^s\) in \(H-N\), with
\(V_j^0=V_j\). Within the first family all components are distinct,
including across the two streams, by independence and
Lemma~\ref{lem:path}. The same holds within the second family.

\begin{lemma}[Component swaps]\label{lem:swap}
One can interchange any two designated components of a single
stream, carrying their stream points to one another and fixing
every point outside the two components, by a visible automorphism.
All copies in that stream have exactly the same neighbors in their
own base.
\end{lemma}

\begin{proof}
Lemma~\ref{lem:common} gives an automorphism taking the initial
component to a specified copy over the base. For two later copies
we compose through the initial component. We use the resulting
isomorphism on one component, its inverse on the other and the
identity elsewhere. This preserves unary data and all binary
predicates within each piece. Distinct components off the base have
no edges between them, and the original automorphism fixes the base
pointwise, so all incidences across the pieces are preserved as well.
This last observation also gives equality of the neighborhoods.
\end{proof}

\subsection{Visible tests and replacement}

A swap need not carry a presenting list to a presentation of the
image profile. We can nevertheless compare answers by looking at
stream entries one at a time. For these tests to remain visible
when we undo one promotion, some other argument must stay promoted.
This is why a third position enters the comparison of different
pairs.

In the comparison \(F\) denotes the visible evaluation with at least
one promotion. The role tags specify the promoted set. Undisplayed
arguments keep their original values in \(x\). For example, when
\(i\ne j\), \(F(p_i,q_j)\) changes exactly those two positions.
Corollary~\ref{cor:board} on the two sides gives
\begin{equation}\label{eq:bits}
 \begin{aligned}
 F(p_i)&=0, & F(p_i,p_{i'})&=0 &&(i,i'\in I,\ i\ne i'),\\
 F(q_j)&=1, & F(q_j,q_{j'})&=1 &&(j,j'\in J,\ j\ne j').
 \end{aligned}
\end{equation}

\begin{lemma}[Replacement]\label{lem:replace}
Suppose there is already a promotion in a role other than \(i\in I\).
If all arguments other than \(x_i\) avoid \(U_i\), replacing \(x_i\)
by \(p_i\) preserves the visible answer. The corresponding assertion
holds for \(V_j,q_j\). For \(i\in I,\ j\in J,\ i\ne j\) this gives
\begin{equation}\label{eq:cross}
 \begin{aligned}
 F(p_i,q_j)=0 &\ \Longrightarrow\ q_j\in U_i,\\
 F(p_i,q_j)=1 &\ \Longrightarrow\ p_i\in V_j .
 \end{aligned}
\end{equation}
Moreover, if a visible automorphism fixes infinitely many entries
of a stream, its image of that stream's profile agrees with the
profile on every test with at least one other promotion.
\end{lemma}

\begin{proof}
Only finitely many copies can contain one of the other arguments.
Thus infinitely many swaps from \(U_i\) to its copies fix all those
arguments, and the original bit occurs infinitely often on the
stream. Lemma~\ref{lem:stream} identifies it with the profile bit.
The same argument works over the second base. In~\eqref{eq:cross}
all other original arguments avoid the relevant component, either
because they lie in the base or by disjointness within its family.
The two implications now follow by applying the first assertion
to~\eqref{eq:bits}.

For the last assertion, let \(g\) fix a subsequence pointwise and
let \(z\) be the remaining arguments, including another promotion.
The original profile at \(g^{-1}z\) gives the eventual answer along the
fixed subsequence. Applying \(g\) to these visible tests
gives the eventual answer on that same subsequence at \(z\), which
is also the original profile's value there. The other promotion
ensures visibility even when the stream entry is unpromoted.
\end{proof}

\subsection{How the two families can intersect}

We can move a component freely within its own family. The difficulty
is to know which entries of the other family move with it. The two
bases can intersect arbitrarily, but a component that could reach
two different opposite components through its own base would give
us many short paths. Swapping their endpoints would then produce
a forbidden shallow minor.

\begin{lemma}[Neighbors in the opposite family]\label{lem:contact}
No \(U_i^s\) has neighbors in \(M\) lying in two different designated
components \(V_j^t,V_{j'}^{t'}\) of \(H-N\). The two components may
come from the same stream. The symmetric restriction holds with the
bases exchanged.
\end{lemma}

\begin{proof}
A path of length \(\ell\) between the two putative neighbors with
interior in \(U_i^s\) gives, by swaps over \(M\), infinitely many
internally disjoint paths of that length with the same endpoints.
We can now move the endpoints to arbitrarily many copies of their
two components over \(N\). Even within one stream we can take
disjoint lists of target copies avoiding both sources. For any
cross pair the two moves are independent disjoint swaps. Hence
every cross pair admits infinitely many internally disjoint paths
of length \(\ell\).

For lists of any finite size \(b\), choose one such path per pair
successively, avoiding all other endpoints and earlier interiors.
Only finitely many candidate paths for a pair can meet the forbidden
finite set internally. We obtain a subdivision of \(K_{b,b}\).
We take the \(b\) diagonal paths as separate branch sets and assign the
interiors of the off-diagonal paths to the sets of their left endpoints.
With the left endpoints as centers these sets give a
depth-\(\ell\) \(K_b\). This contradicts Theorem~\ref{thm:joint}
on the common host, which is still the encoding of a model of
\(\Gamma\).
\end{proof}

\begin{definition}[Links]\label{def:link}
Initial components \(U=U_i,V=V_j\) are \emph{linked} if \(U\)
meets \(N\), \(V\) meets \(M\), and \(U\) has a neighbor in
\(M\cap V\).
\end{definition}

When both intersections are nonempty the last condition is symmetric.
From the indicated edge follow a path inside \(U\) to a first point
of \(N\). Until that point the path stays in \(V\), giving a neighbor
of \(V\) in \(N\cap U\). The first point of \(U\) may already lie in
\(N\). The reverse implication follows in the same way. This path
argument applies to copies too. By Lemma~\ref{lem:contact} the links
among initial components form a matching.

\begin{lemma}[Intersections of copies]\label{lem:copies}
Let \(U=U_i\) meet \(N\) and \(V=V_j\) meet \(M\).
\begin{enumerate}
\item If \(U,V\) are not linked, each \(U_i^s\) meets at most one
\(V_j^t\), including the initial copies.
\item If \(U,V\) are linked, every \(V_j^t\) avoids every \(U_{i'}^s\)
for \(i'\in I\setminus\{i,j\}\).
\end{enumerate}
Both assertions hold with the two families exchanged.
\end{lemma}

\begin{proof}
For the first assertion we show that, in the absence of a link, an
intersection forces the two copies to coincide. Suppose \(U_i^s\) meets
\(V_j^t\).
If \(V_j^t\) meets \(M\), travel within it from an intersection
point to a first point of \(M\). This gives an \(M\)-neighbor in
\(V_j^t\) for \(U_i^s\), hence for \(U\) by Lemma~\ref{lem:swap}.
Since \(U\) meets \(N\), the symmetric path argument gives an
\(N\)-neighbor in \(U\) for \(V_j^t\), hence for \(V\). This is a
link. Otherwise \(V_j^t\) avoids \(M\) and lies entirely in \(U_i^s\).
If \(U_i^s\) meets \(N\), a path in it gives an \(N\)-neighbor in
\(U_i^s\) for \(V_j^t\), hence for \(V\). Since \(V\) meets \(M\),
we get an \(M\)-neighbor in \(V\) for \(U_i^s\), hence for \(U\),
again a link. In the remaining case \(U_i^s\) avoids \(N\) and is
itself contained in \(V_j^t\). It cannot meet a second copy.

For the second assertion the link ensures that every \(V_j^t\) has an
\(N\)-neighbor in \(U_i\). If \(V_j^t\) avoids \(M\) it lies in \(U_i\)
by that edge.
Otherwise an intersection with \(U_{i'}^s\) gives an \(M\)-neighbor
in \(V_j^t\) for \(U_{i'}^s\), hence for \(U_{i'}\). If \(U_{i'}\)
meets \(N\), the path argument gives \(V_j^t\) a second \(N\)-neighbor
in \(U_{i'}\), forbidden by Lemma~\ref{lem:contact}. If \(U_{i'}\)
avoids \(N\), then \(i'\in J\), since otherwise \(x_{i'}\in N\).
Consequently \(U_{i'}\subseteq V_{i'}\). An edge from it to \(V_j^t\)
outside \(N\) is impossible since \(i'\ne j\).
\end{proof}

\section{Agreement in the three overlap cases}\label{sec:agreement}

The two chosen pairs can overlap in zero, one or two positions.
When they are disjoint, the replacement rule will force four links
where the matching property permits at most two. With a common
position we must instead keep track of a profile as the other
arguments move. The resulting tests will force opposite eventual
answers in a single orbit.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small,inner sep=2pt},
    pair/.style={line width=.55pt},action/.style={->,line width=.55pt},
    point/.style={circle,draw,inner sep=0pt,minimum size=4.8pt,line width=.6pt}]
  \foreach \shift/\titletext/\entry/\profile/\moved in
    {0/Disjoint/x_j^s/q_j/\sigma q_j,
     5/One common position/x_c^s/p_c/gp_c,
     10/Same pair/y/q'/gq'}{
    \begin{scope}[xshift=\shift cm]
      \node at (0,1.88) {\titletext};
      \node[point,fill=black] (fixed) at (-.4,.56) {};
      \node[point] (tracked) at (-.4,0) {};
      \draw[action] (fixed) -- (.48,.56);
      \draw[action] (tracked) -- (.48,0);
      \node[anchor=east] at (-.55,.56) {\(\entry\)};
      \node[anchor=west] at (.55,.56) {\(\entry\)};
      \node[anchor=east] at (-.55,0) {\(\profile\)};
      \node[anchor=west] at (.55,0) {\(\moved\)};
    \end{scope}
  }
  \foreach \pos/\role in {-1.62/i,-.34/h,.34/j,1.62/j',3.38/a,5/c,6.62/b,9.1/x,10.9/y}
    \node at (\pos,1.18) {\(\role\)};
  \foreach \start/\finish/\side in
    {-1.4/-.56/I,.56/1.4/J,3.60/4.78/I,5.22/6.40/J,9.32/10.68/I=J}
    \draw[pair] (\start,1.18) -- node[above,font=\footnotesize] {\(\side\)}
      (\finish,1.18);
\end{tikzpicture}
\caption{Each panel shows the chosen pairs and the action of one
automorphism on a fixed entry (filled dot) and a possibly moving
profile (open circle). On the left, assuming no link between \(U_i\)
and \(V_j\), \(s\) ranges over an infinite subsequence of the second
stream at \(j\). In the middle it ranges over the whole first stream
at \(c\). On the right the swaps fix \(V'\) pointwise, hence also \(y\).}
\end{figure}

\paragraph{Which tests stay visible?}
The relation between a stream and its profile may be invisible.
Even if a swap fixes the stream, how can we compare the profile
with its image? The last column shows which other position stays
promoted so that Lemma~\ref{lem:replace} applies.

The first row applies to any exclusive positions \(i\in I\setminus J\),
\(j\in J\setminus I\), with \(I=\{i,h\}\), \(J=\{j,j'\}\).
In the middle row write \(I=\{a,c\}\), \(J=\{b,c\}\).
In the last row the entries
\(x,y\) lie in components \(U,V\) on the first side and \(U',V'\)
on the second. Write \(q'\) for the second side's profile of \(y\)
and \(z\) for any first-coordinate profile outside \(V'\).
Each swap exchanges a listed component with a copy. Write \(\sigma\)
for the swap in the first row. In each of the last two rows \(g\)
ranges over the group \(G\) generated by the indicated swaps, giving
the profile orbits \(Gp_c\) and \(Gq'\), respectively.

\begin{center}
\small
\renewcommand{\arraystretch}{1.2}
\setlength{\tabcolsep}{3.2pt}
\begin{tabular}{@{}lllll@{}}
Case & Swaps & Profile images & Fixed pointwise & Other promotion\\
\hline
Exclusive \(i,j\) (no \(U_i\)--\(V_j\) link) & \(U_i\) & \(\sigma q_j\) &
  a subsequence at \(j\) on side two & \(p_h\)\\
One common role & \(U_a,V_b\) & \(Gp_c\) &
  stream \(c\) on side one & \(p_a\) or \(q_b\)\\
Same pair & \(U,U'\) & \(Gq'\) &
  \(V'\), hence \(y\) & \(z\notin V'\)
\end{tabular}
\end{center}
In the first two cases a fixed infinite subsequence gives equality
of answers in the presence of the other promotion, without identifying
the profile vertices. The last case uses replacement at the fixed
point \(y\) and needs no fixed subsequence.

The proof compares bits only by equality, disagreement and eventual
value. We may exchange the two full structures and complement all
the evaluated bits at the same time. This keeps the convention that
the first side gives \(0\). It does not require recomputing profile
sorts or the sparse encoding.

\subsection{Exclusive positions and the disjoint case}

The first step also serves the case of one common position. Any
position exclusive to the first pair must be linked to every
position exclusive to the second.

\begin{lemma}\label{lem:exclusive}
For any \(i\in I\setminus J\) and \(j\in J\setminus I\), the
components \(U_i,V_j\) are linked.
\end{lemma}

\begin{proof}
We have \(x_i\in N,\ x_j\in M\), so the opposite-base intersections
are nonempty. If there were no link, we could use the symmetry just
described to assume \(F(p_i,q_j)=0\). Then \(q_j\in U_i\)
by~\eqref{eq:cross}. Let \(h\) be the other member of \(I\), which
is distinct from \(j\).

To move the profile out of \(U_i\), choose a swap \(\sigma\) with a
designated copy. By the first
part of Lemma~\ref{lem:copies} the two components moved by this
swap meet at most two components of the second stream at \(j\).
Thus \(\sigma\) fixes infinitely many entries of that stream.
Displaying roles \(i,h,j\), we have
\begin{equation}\label{eq:third}
           F(x_i,p_h,q_j)=1,\qquad F(p_i,p_h,q_j)=0 .
\end{equation}
Indeed start with \(F(q_j)=1\) and \(F(p_i,q_j)=0\) and replace
at \(h\). The point \(q_j\in U_i\) and all other arguments avoid
\(U_h\). The swap fixes \(p_i,p_h\) and all undisplayed entries,
which belong to \(M\). Hence \(F(p_i,p_h,\sigma q_j)=0\).
Since \(\sigma q_j\) avoids \(U_i\), replacement at \(i\) gives
\[
                         F(x_i,p_h,\sigma q_j)=0 .
\]
The promotion at \(h\) lets us use the fixed subsequence assertion
of Lemma~\ref{lem:replace} on \(q_j,\sigma q_j\) in this last test.
It contradicts~\eqref{eq:third}. For the opposite cross bit the
exchanged argument uses the other member of \(J\).
\end{proof}

If \(I\cap J=\varnothing\), Lemma~\ref{lem:exclusive} forces all
four cross links. This contradicts the matching property. The third
role in~\eqref{eq:third} allowed the use of a visible test even after
undoing the promotion at \(i\).

\subsection{Exactly one common position}

We will move the components belonging to the two exclusive positions
while fixing an entire stream at the common position. Its profile
can move, but a second promotion will let us compare all its images.

Write \(I=\{a,c\}\) and \(J=\{b,c\}\), with \(a,b,c\) distinct.
By Lemma~\ref{lem:exclusive}, \(U_a,V_b\) are linked. Again assume
\(F(p_a,q_b)=0\), so \(q_b\in U_a\). In this case we display roles
in order \(a,b,c\). Let \(G\) be the group generated by swaps of
\(U_a\) with its copies and of \(V_b\) with its copies. This group
fixes the entire first stream at \(c\) pointwise. For the first
generators this follows from disjointness within the first family, and
for the second from part two of Lemma~\ref{lem:copies} with \(i'=c\).
The undisplayed entries lie in both bases and are also fixed.

Let \(W=G p_c\). For every \(w\in W\),
\begin{equation}\label{eq:overlap}
                F(p_a,x_b,w)=0,\qquad F(x_a,q_b,w)=1 .
\end{equation}
For \(p_c\) the first equality follows from~\eqref{eq:bits}.
For the second start with \(F(x_a,q_b,x_c)=1\) and replace at \(c\).
Both \(x_a\) and \(q_b\) lie in \(U_a\) and the other arguments avoid
\(U_c\). The fixed subsequence assertion of Lemma~\ref{lem:replace}
extends both equalities to \(W\), since there is another promotion
in each test.

To compare the resulting orbits, take \(z_*=(x_a,x_b)\) and the test
\[
                   D(w,(u,v))=F(u,v,w)
                  \qquad(w\in W,\ (u,v)\in Gz_*).
\]
It is invariant because the undisplayed entries are fixed. It has
finite rank by translation to the full language and
Lemma~\ref{lem:rank}. At \(z_*\) its value is zero if \(w\notin U_a\)
and one if \(w\notin V_b\), by replacement using~\eqref{eq:overlap}.
For the swap \(g_s\) from \(U_a\) to \(U_a^s\), \(s>0\), apply the
zero assertion to \(g_s^{-1}w\). Thus \(D(w,g_s z_*)=0\) unless
\(w\in U_a^s\). The swaps \(h_s\) from \(V_b\) to \(V_b^s\) likewise
give \(D(w,h_s z_*)=1\) unless \(w\in V_b^s\). Each family is
disjoint, so these are precisely the two impossible restrictions
of Corollary~\ref{cor:orbit}.

\subsection{The same pair}

There is now no third position to promote. Instead we will move
components of the first coordinate on both sides while keeping the
second original entry fixed. The first task is to show that the
swaps we need really do fix that entry.

When \(I=J\), write \(x,y\) for the two original entries.
On the first side their components are \(U,V\) and their profiles
are \(p,q\). On the second side the corresponding components are
\(U',V'\) and the profiles are \(p',q'\). All undisplayed entries
belong to both bases.
After transposing the coordinates and exchanging sides with bit
complementation if needed, assume \(F(p,q')=0\). Then \(q'\in U\)
because \(F(x,q')=1\).

We first claim that \(U'\) meets \(M\). If it did not, then
\(U'\subseteq U\) since it contains \(x\). As \(q\in M\) avoids \(U'\),
replacement gives
\(F(p',q)=F(x,q)=0\). Since \(F(p',y)=1\), we have \(p'\in V\).
Swap \(U\) to a copy, fixing \(p\in M\) and \(p'\in V\). The image
\(w\) of \(q'\) avoids both \(U\) and \(U'\), and
\[
                         F(p,w)=0,\qquad F(p',w)=1
\]
by the cross bit and \(F(p',q')=1\). Replacement at \(x\) makes
both equal to \(F(x,w)\), a contradiction.

A path in \(U'\) from \(x\) to its first point of \(M\) supplies
an \(M\)-neighbor in \(U'\) for \(U\) and all its copies. We claim
that all these components avoid \(V'\). If \(V'\) misses \(M\) then it lies in
\(V\), since it contains \(y\). If \(V'\) meets \(M\) and intersects
one of the indicated copies, a path in \(V'\) to its first point
of \(M\) supplies a second neighbor in \(V'\), contradicting
Lemma~\ref{lem:contact}.

Now let \(G\) be generated by the swaps of \(U\) and of \(U'\)
with their respective copies. Each generator fixes \(V'\) pointwise,
so \(y\) is fixed. For \(w=gq'\in W=Gq'\) we claim
\begin{equation}\label{eq:same}
                       F(p,w)=0,\qquad F(p',w)=1 .
\end{equation}
For any first-coordinate profile \(z\notin V'\), the point \(g^{-1}z\)
also avoids \(V'\). Consequently
\[
             F(z,w)=F(g^{-1}z,q')=F(g^{-1}z,y)=F(z,y).
\]
This applies to \(p'\in N\), and to \(p\) unless \(p\in V'\).
In the latter event \(p\) is fixed, so \(F(p,w)=F(p,q')=0\).
This proves~\eqref{eq:same}.

We can now apply Corollary~\ref{cor:orbit} to \(D(w,u)=F(u,w)\)
for \(w\in W\) and \(u\in Gx\). Again the test is invariant and of finite rank.
By~\eqref{eq:same} and replacement its value at \(x\) is zero off
\(U\) and one off \(U'\). Transporting these values by the two families
of swaps gives opposite eventual answers, since a fixed \(w\) belongs to
at most one target copy in each family. The contradiction
in~\eqref{eq:orbit} thus rules out the last case and proves
Theorem~\ref{thm:agreement}.

\subsection{A finite predictor}

Agreement concerns complete visible types and excludes every small
pair formula. To use it in a finite encoding we need only finitely
many of these tests and exceptions, as we now show.

\begin{corollary}\label{cor:predictor}
There are finitely many small formulas \(B_l(x_{i_l},x_{j_l})\)
on specified pairs of distinct positions and a visible FO formula
\(Q(x)\) such that on every model in \(\cK\)
\[
       \bigwedge_l\neg B_l(x_{i_l},x_{j_l})
                  \quad\Longrightarrow\quad (R(x)\leftrightarrow Q(x)).
\]
\end{corollary}

\begin{proof}
Consider two disjoint universes carrying copies of the full theory
with named original tuples. Require opposite \(R\)-bits, forbid every
small formula on its indicated pair in both copies and require all
visible formulas to agree at the two tuples. These last conditions
are ordinary first-order equivalences once we translate each test
in its own copy. Theorem~\ref{thm:agreement} makes this theory
inconsistent, so compactness leaves only finitely many exclusions
and visible tests. Taking the union of the exclusions on the two
sides, we see that every vector of visible answers realized away
from them determines a unique \(R\)-bit. The disjunction of the
vectors with bit one, assigning zero to unrealized vectors, defines
\(Q\). The algorithms will need no decision procedure for smallness
or realizability.
\end{proof}

\section{Induction, assembly and decoding}\label{sec:assembly}

We can now assemble the encoding. Identifying equal rows first
ensures that an extra split is available in the rank argument.
Each promotion then lowers the sum of the rank bounds, while each
exception to the visible predictor lets us reduce the arity.
Several exceptions may apply to a tuple, but every one of their
decoders reads a restriction of the same relation.

\begin{theorem}[Encoding a relation]\label{thm:encoding}
For every fixed positive-arity full FO relation \(R\) on a finite
list of allowed sorts there is a sparse encoding containing these
sorts and a visible FO formula recovering \(R\) on all of \(\cK\).
All parts of the encoding are interpreted over the same full input.
\end{theorem}

\begin{proof}
A unary predicate can be stored directly. For \(m\ge2\) we induct
lexicographically on the arity \(m\) and the sum of nonnegative
uniform row-rank bounds for the individual roles. Lemma~\ref{lem:rank}
supplies such bounds, with zero also available for an empty row
family. If a sort occurs repeatedly we give the roles fresh tags
and functional links.

\emph{Quotienting equal rows.}
For each position identify points with equal answers on every tuple
of the other positions. This is a unary image as in
Definition~\ref{def:allowed}. Store the quotient map by a binary
predicate, which excludes \(K_{2,2}\) by functionality. Simultaneous
quotienting is well defined by changing one coordinate at a time.
Distinct quotient points have different profiles, and ranks cannot
increase since a tree pulls back by choosing representatives for
its objects and tests. A query on the original sorts is recovered
by following the stored maps. Use the quotients as \(X_i\).

If a bound is zero, the corresponding quotient has at most one
point in every model. Otherwise a distinguishing test would give a
tree of depth one. We can therefore drop that position by existential
quantification and apply the lower-arity assertion. Every actual query
has the unique required entry in that role, and an empty sort leaves no
original query.

\emph{Encoding the promoted relations.}
When all bounds are positive, Section~\ref{sec:promotion} applies.
For each nonempty \(S\subseteq[m]\), Proposition~\ref{prop:descent}
lets us encode \(F_S\) by induction. We combine these encodings
with the argument and profile sorts, identifying the specified common
sorts and giving all private sorts and predicates fresh names.
Relativizing each old decoding formula to its own sorts and predicates
now gives a sparse encoding \(H\) as required in
Theorem~\ref{thm:agreement}. Each binary predicate keeps its own
exclusion on the same class \(\cK\), so Theorem~\ref{thm:joint}
controls their union.

\emph{Encoding the exceptions.}
Take the small formulas and \(Q\) of Corollary~\ref{cor:predictor}.
For each selected \(B=B_l\) with positions \(i,j\) introduce
\[
                  Z_B=\{(u,v)\in X_i\times X_j:B(u,v)\}.
\]
The pair rule permits this sort, and we store both functional
projections. A pair belongs to the set exactly when a vertex with
these projections exists, in which case it is unique. In the
restriction of \(R\) to this pair set we replace the two positions
by that vertex. The projections restore their original order. The
new full relation has arity \(m-1\), so the outer induction applies
whatever its ranks.

If one or more pair sets apply, any one of their restricted decoders
gives the answer, since all of them read restrictions of \(R\).
Outside their union we use \(Q\) relativized to \(H\). These
finitely many guarded answers give a single formula. Thus each
recursive step lowers either the arity or, at fixed arity, the sum
of rank bounds. Only the stored predicates enter the graph, even
when the formula recovers a dense relation.
\end{proof}

\begin{remark}[Empty sorts]\label{rem:empty}
Every sort used in a visible formula is included in its encoding
and has a tag, which can have empty extension. Quantifiers are
relativized to that tag also inside negations and sentences.
Existential and universal quantification over an empty sort thus
give false and true, respectively. A terminal rank bound requires
no further profile level and introduces no auxiliary terminal tag.
\end{remark}

\subsection{From the stored predicates to a simple graph}

Applying Theorem~\ref{thm:encoding} to each positive-arity symbol of
\(\Sigma\) on the real sort, we take the finite union with one shared
real sort, retaining it even if there are no such symbols. The
remaining task is to read an ordered binary predicate from undirected
edges. We give its two roles separate copies, so that even a single
real element filling both roles can follow two different links.
This preserves the order of arguments without requiring distinct
entries or symmetry.

\begin{proposition}[Graph representation]\label{prop:graph}
The union admits a representation by a nowhere dense class of
simple graphs with a copying-free FO decoder, including empty
inputs and nullary symbols.
\end{proposition}

\begin{proof}
Each point of the union gets one base vertex. For each stored binary
predicate \(D\) on sorts \(X,Y\), a left copy of \(X\) and a right
copy of \(Y\) receive separate tags \(L_D,R_D\). We match each copy
vertex to its base vertex and join the left copy of \(u\) to the
right copy of \(v\) exactly when \(D(u,v)\) holds. These are all
the edges. Copies are allowed sorts, the matchings exclude \(K_{2,2}\)
and the copied predicates retain their bounds. Theorem~\ref{thm:joint}
applies to the entire graph, including all links,
after forgetting the marks. Distinct role and predicate tags give a
simple graph even when \(D\) has a diagonal or several predicates
hold on the same pair.

Write \(E\) for graph adjacency. With the intended tags the following
formula on base vertices tests \(D(u,v)\).
\[
    \exists l\,\exists r\,
       \bigl(L_D(l)\land R_D(r)\land E(u,l)\land E(l,r)
                                     \land E(r,v)\bigr).
\]
The use of a walk of length three permits \(u=v\). Unary data
are marks on the base vertices. After substituting the graph
tests in the decoding formulas and restricting quantifiers to the
appropriate base tags, formula induction recovers the original
evaluations. The real base vertices form the output domain.

One isolated marker with a special tag carries a truth mark for
each true nullary symbol. Testing for a marker with the corresponding
mark recovers that symbol even on the empty input, when the marker
is the entire graph and no real vertices are selected. Adding an
isolated vertex cannot create a clique minor of order at least two.
All output vertices already occur in the marked graph, as required.
\end{proof}

\paragraph{Simple graph outputs.}
When the requested output is a simple graph, let \(\psi(x,y)\) be
the decoded adjacency test on the selected domain. Use
\[
                x\ne y\land\psi(x,y)\land\psi(y,x).
\]
This gives a simple graph for arbitrary marks and preserves every
correctly decoded simple graph. Apply this convention to the final
adjacency test only. General relational outputs keep their ordered
arguments and diagonal entries.

\section{Effective certification and the polynomial algorithm}\label{sec:effective}

The proof of Theorem~\ref{thm:encoding} chooses two positions by
inspecting a complete type. A finite encoder can bypass this choice.
It suffices to recognize a description that decodes the given input
and to know that each fixed description produces sparse graphs
wherever it passes in \(\cK\). We first give a direct search and
show how numerical ladder bounds let us certify a description for
the whole theory. Section~\ref{sec:A} below accelerates this direct
search to the \((n+2)^{a+1+o(1)}\) bound of Theorem~\ref{thm:main}.

\subsection{Descriptions and a local first-order check}\label{sec:desc}

We can check an encoding before building its graph. Starting from
the real sort, a description \(P\) presents each new sort by a
definable set of real tuples of fixed positive length modulo a
definable equivalence. All formulas are FO on flattened representatives,
with equality in earlier sorts read through their equivalences.

Each step witnesses a rule of Definition~\ref{def:allowed}. For an
image, \(P\) gives the graph of a surjection from a definable subset
of an earlier sort. For pairs, two projections identify the new sort
bijectively with a definable relation on two earlier sorts. A point
may have several list presentations. Here \(P\) fixes \(t\ge1\),
\(k\ge2t-1\) and a relation presenting each point by at least one
\(k\)-tuple from an earlier sort. Two lists agreeing in any \(t\)
positions must present the same point.

On these representatives \(P\) defines the stored unary and binary
predicates, specifying a biclique \(K_{s,s}\), \(s\ge1\), to exclude
for each binary predicate and each pair domain. Using only these
predicates and the sort tags, \(P\) proposes an FO definition on real
points for each positive-arity input relation. Proposition~\ref{prop:graph}
supplies the graph conversion and the nullary marker.

We index descriptions by length and then lexicographically over a
fixed finite alphabet, skipping ill-formed strings and invalid sort
references.

\begin{lemma}[Local certification]\label{lem:local}
From \(P\) one can compute a sentence \(\OK_P\) in the input
vocabulary such that on every nonempty finite input satisfying it
the description constructs a correctly decodable marked graph.
For fixed \(P\) the graphs on
\(\cK\cap\Mod(\OK_P)\) have uniform shallow clique exclusions at
every depth.
\end{lemma}

\begin{proof}
The sentence asserts the equivalence axioms on the domains,
invariance of all defining tests under changes of representatives
and the presentation requirements, including domain restrictions,
functionality and the specified surjectivity or bijectivity. For
every pair domain and stored binary predicate with exclusion size
\(s\), it forbids \(s\) pairwise distinct points in each role with
all \(s^2\) cross tests true, using the relevant equivalences for
equality. Finally, after translating the decoding formulas on
representatives back to the original vocabulary, we require that
they agree with the corresponding input predicates on every real
argument tuple. All these conditions are finite FO tests on the
given input, irrespective of infinite types, ranks or class properties.

On a finite passing input we enumerate each domain in input order,
retaining the first representative of each equivalence class by pairwise
tests. Invariance ensures that evaluating the stored predicates on these
lists gives the same abstract result in any enumeration order.
The last conjuncts and Proposition~\ref{prop:graph} give correct
recovery.

For fixed \(P\) the models of \(\Gamma\) on which \(P\) passes form
the elementary subclass axiomatized by \(\Gamma\cup\{\OK_P\}\).
The finite-mark bounds, presentations and exclusions all hold
throughout this subclass and its elementary extensions. The arguments
of Sections~\ref{sec:logic}--\ref{sec:joint} apply with this theory.
Thus even a description that passes only on part of the class gives
uniformly sparse graphs on that entire part.
\end{proof}

\subsection{An encoder without class advice}

If only finitely many descriptions can be chosen on a class, we
can combine their palettes and let a single decoder read the choice
from the graph. We name each mark by the string index and its local
mark index. An index tag on the isolated marker identifies the chosen
description, with an extra index reserved for the empty case.

\begin{theorem}[Local search]\label{thm:local}
The following deterministic procedure halts on every finite input.
On each monadically stable class the direct search uses a bounded
prefix of descriptions, a finite palette and a single copying-free
decoder. Its hosts form one nowhere dense class. Its direct
implementation takes polynomial time, with an exponent that may
depend on the class. Section~\ref{sec:A6} implements the same choice
of description within the bound of Theorem~\ref{thm:main}.
\end{theorem}

\begin{proof}
Consider the following search in the fixed enumeration.
\begin{quote}
\textsc{DirectSearch}\((A)\)
\begin{enumerate}
\item If the universe is empty, return the empty-case marker with
the nullary bits.
\item Read strings in the fixed order, skipping those with invalid
syntax. For each description \(P\), evaluate \(\OK_P\) on \(A\)
by finite loops.
\item At the first success construct the graph of
Lemma~\ref{lem:local}, put its index tag on the marker and return
the graph with its marks.
\end{enumerate}
\end{quote}
For termination on a single nonempty input of size \(n\), one
possible description uses full product sorts of lengths two, three
and so on up to the largest required arity. At each step pair the
previous tuple with one real point and specify \(s=n+1\) for that
pair domain. It passes the exclusion because the real role has
size \(n\). Store the functional projections with exclusion size
two, and mark each tuple sort by the appropriate predicates.
Following the projections tests an ordered tuple exactly. Unary
symbols can be stored directly. This gives a finite passing string
for each individual input, without a uniform sparsity conclusion
from these particular strings.

Now fix the promised class. Theorem~\ref{thm:encoding} and the union
in Section~\ref{sec:assembly} supply a single description \(P_*\)
with \(\Gamma\models\OK_{P_*}\). Thus on this class the search never
goes beyond the finite prefix ending at \(P_*\). By Lemma~\ref{lem:local}
the unmarked outputs belong to a finite union of nowhere dense graph
classes, with the empty-case graph added. At each depth the maximum of
their exclusion thresholds and two suffices. This gives one class
\(\cD\) for all depths, using only finitely many tag names. A single
decoder takes a finite disjunction over this
prefix, guarding the domain and each output test by the corresponding
index tag on the marker. The disjunction includes the empty branch and
the nullary tests. For simple graph outputs we apply the adjacency
convention of Section~\ref{sec:assembly} to the guarded disjunction.
No FO formula has to parse an unbounded string index.

Fix \(P\), put \(N=n+2\), and let \(w,a\ge1\) bound the representative
lengths and input arities, respectively. Flatten the tests for
verification, enumeration and construction, renaming bound variables
apart. If \(v\) is the largest number of free and bound real variables
in any one test, the bit cost even on sequential tapes is at most
\begin{equation}\label{eq:time}
                           C_P(n+2)^{v+6w+2a+6}.
\end{equation}
Scanning a tuple list once per table entry costs \(O_\Sigma(N^{2a})\)
comparisons. For each of the \(O_P(N^{2w})\) ordered pairs of
candidate representatives, the tests use \(O_P(N^v)\) assignments,
each scanning at most \(O_P(N^a+N^{2w})\) table entries and graph
records. Since records and counters have \(O_P(\log N)\) bits,
even charging \(O_P(N^2)\) bit steps per record for comparisons and
tape movement gives~\eqref{eq:time} with \(C_P\) computable from \(P\).
Summing over the fixed prefix gives a polynomial bound, since the
cost of generating, parsing and translating it is independent of \(n\).
\end{proof}

\subsection{A uniform compiler from numerical bounds}

Suppose that for each formula \(\theta(x,y)\) on singleton variables,
with its specified finite unary palette, we are given an integer
upper bound as in Section~\ref{sec:logic}. A bound by formula length,
or by quantifier rank and palette size for fixed \(\Sigma\), suffices.
The answers may come from an algorithm or from an oracle. We assume
no computable majorant for an arbitrary class, and the compiler
requires neither a membership procedure nor a list of members.

\begin{theorem}[Compilation]\label{thm:compiler}
There is a uniform algorithm which, for every valid bound function,
terminates with a description \(P\) satisfying \(\Gamma\models\OK_P\).
It computes the decoder and a polynomial bound, as well as a cutoff,
decoder and polynomial bound for the local search. With the same
interface it computes a shallow clique exclusion for any given
depth \(r\). Each terminating computation queries only finitely many
numerical bounds.
\end{theorem}

\begin{proof}
By Lemma~\ref{lem:ground} we can search for \(P\) together with a
finite ground refutation of \(\Gamma\cup\{\neg\OK_P\}\). The list
substitutions of Section~\ref{sec:logic} enumerate \(\Gamma\) in
length-lexicographic order of the codes for formulas, palettes and
list lengths, including empty palettes and zero lengths. We record
each oracle reply \(h\) and use \(\max\{1,h\}\).

Fix a fresh constant and index witness functions by sentence and
existential position. For each valid \(P\) among the first \(s\)
strings, stage \(s\) tests the first \(s\) axioms together with
\(\neg\OK_P\). In this finite language we instantiate the resulting
universal sentences, including equality and congruence laws, on all
ground terms of depth at most \(s\), retaining any deeper terms
in the instances. We return \(P\) if their finite truth table has
no satisfying assignment. Any countermodel would supply one.

For the description \(P_*\) in the proof of Theorem~\ref{thm:local},
\(\Gamma\models\OK_{P_*}\), so a finite refutation exists. Since
witness names persist, all its axioms, symbols and substitutions
occur together at some stage. The search thus halts and the recorded
replies suffice to replay it.

Together with the graph decoder and a separate empty case, the returned
description works for every nonempty input of the class. Its string
index also bounds the local search on the promised class. We can form the finite
palette and guarded disjunction for that entire prefix, maximize
the exponent in~\eqref{eq:time} and sum the cost constants including
the fixed syntactic work.

For fixed \(r\), dovetail the same refutation search over clique
orders \(b\ge2\) for the theory
\[
            \Gamma\ \cup\ \{\OK_P,\ \Phi_{P,r,b}\},
\]
where \(\Phi_{P,r,b}\) asserts a depth-\(r\) \(K_b\) in the
interpreted graph. This is first-order. Choose a center per branch
and for each pair one connecting edge and paths of lengths at most
\(r\) from the corresponding centers to its endpoints. Require
all vertices assigned to different branches to be disjoint. These
paths certify internal radius at most \(r\) in their union within
each branch, and any minor model supplies such witnesses.
For \(b\ge2\) the isolated marker can be omitted. Disjoin over
the finite tags and translate the vertices back to real
representatives. By Theorem~\ref{thm:joint} on the passing subclass
some \(b\) gives inconsistency even allowing infinite models, so the
search terminates. For local search repeat for every valid description
in the finite prefix and take the maximum with two. Each requested
depth may require additional bound queries. Its finite record of
answers together with the compilation record suffices to replay
that computation. No single finite record for all depths is required.
\end{proof}

The compiler thus bounds how far the local search can run.
The exponent in~\eqref{eq:time}, however, still depends on the
lengths of the representatives and formulas encountered along the
way. To remove that dependence we change how the search evaluates
its tests, keeping both their order and the graph it returns.

\section{Class-independent sparsification and model checking}\label{sec:A}
\paragraph{Why build the host more than once?}
Suppose the first \(i\) elements have already been encoded. The
current graph answers every question about old tuples, while the
tuples involving the next element form a collection of lower-arity
slices. For a ternary input these are at most binary. This suggests
paying for a new graph in exchange for a drop in arity. The saving
would be lost if we paid that price separately for each question
about the enlarged prefix. We shall build one graph and let the
questions differ only in their formulas and unary markings.

The graph evaluator must therefore do most of its work before it
sees the marks, with an exponent independent of the formula. We
develop it in Sections~\ref{sec:A1}--\ref{sec:A4}. Its internal order
for constructing neighborhood covers is unavailable to the decoder.
We then show how to find the vertices of a quotient without scanning
the long tuples that present them, and why the old graph and the new
slices together still form a monadically stable class. Both arguments
use the freedom to encode arbitrary definable relations on the sorts
of Definition~\ref{def:allowed}, beyond the original vocabulary.
Theorem~\ref{thm:encoding} gives precisely this freedom, and
Lemma~\ref{lem:local} lets us check each candidate on the current
prefix.

\subsection{A deletion procedure in nowhere dense graphs}\label{sec:A1}

A local query will lead us into a ball, where we delete a few
vertices and ask further questions. We need a bound on the depth of
this recursion even when each choice of ball depends on the previous
answers. The following procedure allows all such choices.

Fix an integer \(R\ge 1\). In the current graph at step \(j\) we
choose any center \(c_j\) and any induced subgraph containing it
inside its closed \(R\)-ball. For each earlier \(i<j\), nesting
provides a path \(P_{ij}\) of length at most \(R\) from \(c_i\)
to \(c_j\) in the graph \emph{just before} step \(i\). From the
chosen subgraph we delete \(c_j\) and all vertices of these paths
that are still present. The next step takes place in what remains,
so the deletion at this step costs at most \(1+(j-1)(R+1)\) vertices.

\begin{lemma}[Bounded deletion runs]\label{lem:run}
Every such run on a nowhere dense class has bounded length depending only
on the class and \(R\).
\end{lemma}

\begin{proof}
Suppose that arbitrarily long runs were possible. Deleting a center
prevents its reuse and gives a useful separation property. For
\(i<j<k<l\), paths \(P_{ij}\) and \(P_{kl}\) are disjoint by the
deletion at \(j\). We use finite Ramsey on at most four indices to
make all lengths equal to \(l_0\) and all equalities between path
positions depend only on the order and equalities of the indices.
Since there are finitely many such tables, one occurs on arbitrarily
long thinned lists. Thus any finite argument with that table may
leave as many gaps between indices as necessary. We recall the
elementary Ramsey argument in Section~\ref{sec:logic}.

Write \(w_s(i,j)\) for the vertex at position \(s\) of \(P_{ij}\). A
position is constant in the second index if it agrees for two choices
there with the first fixed. By the table it then always agrees in this
situation. Define constancy in the first index likewise. No position can
be constant in both, since this makes it globally constant (compare via a
larger common last index), contrary to disjointness. If
\[
  w_s(i,j)=w_t(k,l),
\]
any index on just one side may be varied in an interval preserving the
index pattern, with the other side fixed. Thus that position is constant
in the varied index. In particular there are no such equalities for
disjoint pairs. For pairs sharing just one index, both positions must
depend only on that common index.

We now separate the indices into rows in the first half of a
thinned list and columns in the second half. Along each path the
initial position depends only on the row, the terminal position
only on the column. Consider the stretch ending at the first
position that depends only on the column and beginning at the last
position before it that depends only on the row. In its interior
neither index can vary without changing the vertex. These stretches
form a subdivision of a complete bipartite graph. Indeed, their internal
vertices are private by the equality argument, the row endpoints for
different rows and the column endpoints for different columns are
distinct, and endpoints from opposite sides are distinct by simplicity of
their common cell path. For a square of order \(b\), take the diagonal
paths as branch sets and add to each the interiors of the other paths in
its row. These have internal radius at most \(R\) about the row endpoints
and give a depth-\(R\) clique minor of order \(b\), a contradiction.
\end{proof}

\subsection{Localization with a radius that survives repeated deletion}\label{sec:A2}

Lemma~\ref{lem:run} bounds the number of deletions for a single
radius. If a new application of localization increased that radius
after every deletion, we could no longer appeal to the lemma. We
therefore budget the distances by quantifier depth.

In a graph with unary colors we allow tests
\(\operatorname{dist}(u,v)\le t\), taking the distance between
components to be infinite. For a quantifier-depth budget \(q\) set
\(d_q=1,\ d_j=8d_{j+1}\) for \(j<q\). At syntactic depth \(j\),
meaning under that many enclosing quantifiers, we admit distance
tests up to \(d_j\). Ordinary FO input without distance atoms meets
this condition. Local renaming lets us use at most \(q+2\) variables
along a branch. Moving a test to an earlier level can only increase
its allowance.

A formula on a nonempty subtuple is called local here if, with all marks
restricted, its value is preserved on every induced subgraph containing
the union of the closed balls of the stipulated radius about that
subtuple. Each such assertion below concerns a particular marked graph
and restrictions of its existing marks. The marks need not be computable
locally.

\begin{lemma}[Localization]\label{lem:localization}
On a given graph, a formula starting at depth \(j\) can be replaced by a
Boolean combination of truth constants and tests on nonempty subtuples of
its free variables, using extra unary sets. Each test

\begin{enumerate}
\item satisfies the same syntax budget starting at \(j\),
\item can hold only on arguments of diameter at most \(d_j\), and
\item is local of radius \(r_j\), where \(r_q=1\) and
\(r_j=r_{j+1}+8d_{j+1}\).
\end{enumerate}

The number and syntax sizes of the tests and extra sets are bounded in
terms of the starting syntax and budgets. To perform the replacement,
apart from elementary set operations and distance computations, one only
needs evaluations at all vertices of local \emph{unary} tests from
strictly deeper quantifier levels. The syntax and locality of every such
requested test meet the corresponding budgets.
\end{lemma}

\begin{proof}
The atomic case is immediate, with nullary bits treated as constants,
and Boolean operations simply combine the lists of tests. The issue
is how to handle a witness for \(\exists z\) once we have replaced
the child at level \(j+1\). Write \(d=d_{j+1}\) and \(r=r_{j+1}\).
After distributing into a finite disjunction of conjunctions of signed
tests, we can pull all tests omitting \(z\) outside the quantifier.
Let \(x_1,\ldots,x_k\) be the remaining variable names other than
\(z\), listed without repetition. Whenever one of them is farther
than \(d\) from the witness, a test involving both has underlying
bit zero, before taking its sign.

Suppose first that the witness is within \(d\) of some \(x_i\).
With this variable as anchor we can tell, by individual distance
atoms outside the existential, which variables are within \(2d\)
of the anchor. In each branch any test mentioning an excluded
variable has underlying bit zero. The existential retains the guard
\(\operatorname{dist}(z,x_i)\le d\), and the new test also requires
all retained variables to lie within \(2d\) of \(x_i\). Its
diameter bound is \(4d\). In a
restriction preserving the prescribed balls all guards are correct, every
possible witness is still present and all child tests are preserved,
since \(r+d\) suffices for the witness ball. The guards against excluded
variables are separate signed atoms in the Boolean combination. No new
quantifier level has been used.

If the witness is farther than \(d\) from all \(k\) arguments,
the substitutions leave only signed unary tests on \(z\). We can
evaluate their conjunction \(P\) at every vertex and retain the
answer set, allowing also constant false or true. For \(k=0\)
nonemptiness suffices. Otherwise we greedily choose vertices of
\(P\) pairwise farther than \(2d\) apart. If we find \(k+1\),
each argument rules out at most one, so the far existential holds
for every tuple. If we run out of choices sooner, \(P\) lies in the
union of at most \(k\) balls of radius \(2d\) about the chosen centers
\(v\).
For each center we mark
\[
  B_v=P\cap B_{2d}(v),\qquad C_v=B_{3d}(v).
\]
The unary marks identify the set \(J\) of arguments in \(C_v\).
All others are automatically far from every member of \(B_v\).
When \(J\) is empty we need only test \(B_v\) for nonemptiness.
In the remaining branches we use
\[
  \bigwedge_{i\in J}C_v(x_i)\ \land \exists z\left(B_v(z)\land
  \bigwedge_{i\in J}\operatorname{dist}(z,x_i)>d\right).
\]
It has diameter bound \(6d\). When the guards pass, all marked candidates
are within \(5d\) of each retained argument in the original graph. A
restriction preserving the prescribed balls thus preserves them and the
distance tests. The new unary sets are kept fixed under this restriction.
Taking the disjunction over centers and branches proves the claim,
including for the empty graph. Whenever the construction evaluates
a unary test from a child, the earlier sets needed by that child
are already available.
\end{proof}

\paragraph{Remembering paths through deleted vertices.}
Deleting a bounded set \(S\) may lengthen a distance between two
surviving vertices. We show how to retain the old distances with
unary marks, so that every admitted formula on arguments outside \(S\)
can be evaluated off \(S\) within the same budgets. For each
quantified variable we distinguish the remaining graph from the
individual points of \(S\), whose mutual data we record. Adjacency
to a removed vertex becomes a unary mark. For surviving endpoints
we take the disjunction of the distance test in the remaining graph
and
\[
  \bigvee_{s\in S}\bigvee_{b=0}^{t}
  [\operatorname{dist}_{\mathrm{old}}(u,s)\le b]\ \land [\operatorname{dist}_{\mathrm{old}}(v,s)\le t-b].
\]
Each bracket is a unary test of an old distance. Indeed, a short
path either survives or visits a deleted vertex, and the two marked
bounds conversely give a walk of the required length. Deleted
endpoints require only marks or constants, which also handles a free
variable fixed at a deleted vertex. Removing a quantifier moves tests
only to earlier levels, so the translation respects the budgets
throughout the formula.

\paragraph{Consequence for stability.}
Every nowhere dense class is monadically stable. Here a ladder of order
\(s\) for a test \(\phi\) consists of lists \(a_i,b_j\) with
\(\phi(a_i,b_j)=[i\le j]\) for \(1\le i,j\le s\). Failure of monadic
stability is equivalent to unbounded ladders for some binary test on
single vertices with finitely many unary colors. Indeed, in a purported
half-graph transduction we can thin the matched pairs to fixed copy tags
and translate the edge test back using a separate unary predicate per
tag. Conversely, two tagged copies with side marks turn the ladders into
half-graphs.

To see why a long ladder forces a long deletion run, fix \(q\) and use
Section~\ref{sec:A1} with
\(R=3d_0+r_0+1\). At a given stage of the deletion procedure we localize
the binary test and thin the matched indices until the unary answers
agree on the rows and on the columns, losing only a bounded factor. All
pairs farther
apart than \(d_0\) then have one common default bit. Either the full
upper triangle or the strict lower triangle must therefore be near. In
the former case the last column is close to every row and the first row
close to every column. In the latter discard the first and last matched
indices, using the first column and last row of the untrimmed list as
hubs. In either case the remaining entries are within \(3d_0\) of a
common vertex. On the induced \(R\)-ball there, the Boolean combination
with the marks restricted still has the entire remaining ladder, by
locality. We may therefore take this ball in the next step of
Section~\ref{sec:A1} and translate the formula after discarding matched
indices that touch the deletion. Since neither rows nor columns repeat,
we lose at most twice the number of deleted vertices, with the syntax
budget unchanged. At any fixed number of
steps all losses and formula sizes are uniformly bounded by iteration,
independent of graph size. Unbounded initial ladders would allow more
steps than Section~\ref{sec:A1} permits. Thus the stability assertion
follows directly from localization and bounded deletion runs.

\subsection{Counting points with short descriptions}\label{sec:A3}

We will need to count two kinds of objects, the traces of balls and
the vertices of a quotient. Both admit short tuple descriptions.
The link with density is that the entries of selected tuples span
cliques in a graph all of whose subgraphs we can recover. Too many
edges in such a graph would give short subdivisions of large cliques.
We first make this last step precise. A length-\(h\) subdivision
replaces every edge by a path of exactly \(h\) edges with fresh,
mutually disjoint internal vertices.

\begin{lemma}[Density and subdivisions]\label{lem:subdivision}
For every \(\eta>0\) there is \(L=L(\eta)\) such that, for every fixed
\(t\ge3\), every sufficiently large \(n\)-vertex graph with at least
\(n^{1+\eta}\) edges contains as a subgraph a length-\(h\) subdivision of
\(K_t\) for some \(1\le h\le L\). In particular, the edge bound on any
nowhere dense class is \(n^{1+o(1)}\).
\end{lemma}

\begin{proof}
The idea is to pass to a much smaller graph of comparable density
whose length-two subdivision lies in the current graph. In a graph
on \(N\) vertices of edge-to-vertex ratio \(a=|E|/N\), a random
bipartition gives a cut retaining at least half the edges in
expectation. We keep such a cut and repeatedly delete vertices of
degree below \(d=\lfloor a/2\rfloor\). When \(d\ge 2t\), this leaves
a nonempty bipartite graph, since otherwise the deletions would
account for strictly fewer than \(dN\) edges. On writing the sides
as \(A,B\) with \(|A|\le |B|\), we let each \(b\in B\) select \(d\)
neighbors in \(A\).

Call a pair in \(A\) rich when selected together by at least \(t^2\)
vertices of \(B\). A rich \(K_t\) yields a length-two subdivision by
assigning distinct witnesses greedily. Otherwise each selected \(d\)-set
has at least \(\binom d2/\binom t2\) nonrich pairs, by counting its
\(t\)-subsets, each of which contains one.

Include each element of \(A\) independently with probability \(1/d\),
obtaining \(U\). For each \(b\), the probability that exactly two of its
chosen neighbors survive and form a nonrich pair is at least
\[
  \frac{\binom d2}{\binom t2} d^{-2}(1-1/d)^{d-2}
  \ \ge\ c_t>0 .
\]
Keep one such witness per distinct pair. The resulting simple graph \(J\)
on \(U\) has its length-two subdivision in the bipartite graph and
\(\mathbb E|E(J)|\ge c_t|B|/t^2\). With \(\gamma=c_t/(2t^2)\), we have
\[
  \mathbb E\big[|E(J)|-\gamma d|U|\big]\ge\gamma |B|.
\]
For the iteration we must control the order of the graph as well.
Since \(|E(J)|\le |B|\) and \(\mathbb E|U|=|A|/d\), the event
\(|U|>2|A|/(\gamma d)\) contributes at most \(\gamma |B|/2\)
to this expectation. Some outcome therefore has at most
\(2N/(\gamma d)\) vertices and density at least \(\gamma d\).

We can now repeat the argument with \(J\). Over any fixed number
\(p\) of steps the density stays
at least a positive constant depending on \(t,p\) times \(n^\eta\), and
each step reduces the number of vertices by a factor at least a constant
times \(n^\eta\). Taking \(p>1/\eta\), the process cannot perform \(p\)
reductions for large enough \(n\). The rich case must have occurred.
Substituting the subdivisions multiplies lengths, giving \(L=2^p\). A
subdivision of length at most \(L\) gives a depth-\(L\) minor by
splitting its internal paths between endpoints. This proves the last
assertion as well.
\end{proof}

\paragraph{Tuple selection and neighborhood complexity.}
Dreier, M\"ahlmann, McCarty, Pilipczuk and Toru\'nczyk prove almost
linear neighborhood complexity for monadically dependent graph
classes~\cite[Theorem~2]{neighborhoods}. In their proof of this bound,
Duron, M\"ahlmann and Toru\'nczyk~\cite[Lemma~3.1 and proof of
Theorem~1.1]{tuplecodes} use unary samples to select one coordinate
at a time, losing a logarithmic factor per position. We use the same
selection method. The lemma below abstracts the hypothesis to disjoint
sets of definable codes. We realize every subgraph of the selected
support graph and count support cliques by degeneracy. For ball traces
we obtain the codes from the stability rank.

\begin{lemma}[Counting by tuple codes]\label{lem:counting}
In a monadically dependent class of structures, mark sets \(X,Y\) of
individual points. Suppose a fixed FO relation assigns to each \(y\in Y\)
a nonempty set of codes in \(X^k\) for a fixed \(k\ge1\), with no code
shared by different points. Uniformly for every \(\epsilon>0\),
\[
  |Y|=O_\epsilon((1+|X|)^{1+\epsilon}).
\]
Finitely many additional colors are harmless. This applies to tuple
descriptions of a point once it is known that we can mark points
themselves. We will prove that hypothesis for the quotient sorts in
Section~\ref{sec:A5}.
\end{lemma}

\begin{proof}
Write \(m=|X|>0\). For a collection of nonempty subsets of \(X\), counted
with multiplicities, group sizes into \([2^i,2^{i+1})\). On the largest
group retain points of \(X\) independently with probability \(2^{-i-1}\).
A set in the group meets the sample in just one point with probability at
least \(1/8\), by the binomial formula. Thus one unary mark picks a
unique point for at least a fraction \(1/[8(1+\lfloor\log_2 m\rfloor)]\)
of the collection.

Applying this sampling argument successively to the possible next
coordinates of codes, we extend the chosen prefix for each surviving
\(y\). Quantification over the remaining positions expresses both
extendibility and uniqueness in FO. On a final marked subset \(Y'\)
of size at least
\[
  |Y|[8(1+\lfloor\log_2 m\rfloor)]^{-k}
\]
we have fixed FO coordinate functions and distinct selected tuples.
Join two different entries of \(X\) whenever they occur in a common
selected tuple. The advantage of having chosen the coordinates
definably is that we can transduce every subgraph. For each desired
edge, a witness \(y\) receives a mark indicating the two positions
of that edge. Independent marks for the position pairs allow one
witness to serve several edges, and a further mark selects the vertices.

Every subgraph on \(u\) vertices has \(O_\eta(u^{1+\eta})\) edges for
each \(\eta>0\). Otherwise the density lemma gives unbounded clique
subdivisions with a common bounded path length, by passing to a
subfamily. Retain exactly the paths for the desired edges and all branch
vertices. Testing for paths of that length with internal vertices off the
marked branch set would give every graph. This contradicts dependence.
Consequently repeated deletion of a minimum-degree vertex has at most
\(C_\eta m^\eta\) later neighbors per deleted vertex. Each selected tuple
has a clique as support. Count possibilities by the first deleted support
member to obtain
\[
  |Y'|\le k^k m\sum_{j=0}^{k-1}
  \binom{\lceil C_\eta m^\eta\rceil}{j}.
\]
Taking \(\eta<\epsilon/(2k)\) absorbs the power loss and the fixed
logarithmic powers fit in the rest. If \(X\) is empty so is \(Y\).
\end{proof}

\paragraph{How many different traces can balls leave?}
The order used in Section~\ref{sec:A4} will be built by repeatedly
restricting balls to smaller vertex sets. Its analysis depends on
the number of distinct restrictions.
Fix an integer \(b\ge1\) and a nowhere dense graph class, enlarged here
by taking all induced subgraphs. For any nonempty \(A\) the distinct
intersections of closed \(b\)-balls with \(A\) number
\(O_\epsilon(|A|^{1+\epsilon})\). To see this, rows are centers and tests
are membership of a vertex of \(A\). By Section~\ref{sec:A2} and the
finite rank argument in Lemma~\ref{lem:rank}, the row decision-tree rank
is bounded by a fixed \(h\). One can equivalently use the finite-rank
proof there directly on matrices with a bounded ladder height. No
effectiveness of \(h\) is needed here.

To obtain the codes, we mark \(A\) and one center per trace.
A trace can be described by the mistakes of a predictor, using at
most \(h\) elements of \(A\) and a bounded sequence of bits. Starting
with all rows, the predictor chooses the bit whose subfamily has
larger decision-tree rank, preferring zero in a tie. We assign empty
families rank \(-1\). Each comparison is first-order. For each of the
finitely many candidate depths we can quantify a finite binary tree of
tests and a realizing row for each leaf. Whenever a prediction disagrees
with the target row, we record the test and its true bit and restrict
the rows accordingly. The rank then strictly decreases, since two
children with the old rank would extend a tree by one level. After at
most \(h\) mistakes the predictor is right everywhere. The final signed
list determines the trace by the same FO rank comparisons. We group
the lists by length and bit sequence, padding them to a common positive
length with arbitrary entries of \(A\). The trace bound now follows by
applying Lemma~\ref{lem:counting} to each group, using
Section~\ref{sec:A2} and the implication from stability to dependence.

\subsection{Evaluating FO on a nowhere dense class}\label{sec:A4}

For a single fixed FO sentence, almost linear time
suffices~\cite{gks}. In the interval search of Section~\ref{sec:A5},
each answer can determine the next endpoint. Moving it changes the
unary marks but leaves all distances on the current prefix graph
intact. For each fixed formula we compute distances and covers once
in almost quadratic time, then spend almost linear time per marking.

Dreier et al.~\cite[Theorem~14]{focs} construct neighborhood covers
of subpolynomial overlap for monadically stable graphs. Their
Theorem~16 gives Welzl's low-crossing order. Their Lemma~17 turns
a vertex order with few crossings per closed neighborhood into a
distance-one cover. We use a variant for \(b\)-balls. A block starting at \(v\)
extends as far as \(B_{2b}(v)\) permits, so its enlargement lies in
\(B_{3b}(v)\). To find the order we use the weight-doubling method
of Chazelle and Welzl~\cite{cw}.
Dreier and Kuske~\cite[Theorems~1.2 and~1.4]{welzl}
give randomized algorithms for linear neighborhood complexity
and explain after Theorem~1.4 how to obtain subpolynomial crossing
bounds under almost-linear neighborhood complexity.
For a set system on \(m\) points with \(m\) sets and dual shatter
function \(O(l^d)\), Csik\'os and Mustafa~\cite[Corollary~2]{cm}
obtain a spanning path with \(\widetilde O(m^{1-1/d})\)
crossings per set in expected \(\widetilde O(m^2)\) time.
For balls, Section~\ref{sec:A3} allows each \(d>1\) by symmetry.
Here we implement the greedy rule deterministically on the full
ball incidence table, without requiring a shatter bound as input.
For a different approach to rank-preserving locality see
Dreier and Toru\'nczyk~\cite{locality}.

\begin{proposition}[Graph evaluation]\label{prop:evaluate}
Fix an FO sentence or unary formula on a graph with finitely many
unary predicates. On any nowhere dense class, a deterministic
algorithm preprocesses an \(n\)-vertex graph in \((n+2)^{2+o(1)}\)
time. Given any assignment of the predicates, it then returns
the truth bit or all unary answers in \((n+2)^{1+o(1)}\) time per
assignment. Neither stage needs sparsity parameters. The bounds
hold with any positive slack in the exponents, with constants
depending on the class, formula and slack.
\end{proposition}

\begin{proof}
We first seek an order in which each closed \(b\)-ball occupies
few intervals. Such an order will let us group nearby vertices into
blocks so that each vertex belongs to few of the enlarged blocks.
On a graph with \(m\) vertices, we give each ball weight one and
start with all vertices active. While at least two remain, we choose
a pair minimizing the total weight of the balls separating it, with
ties settled by a fixed enumeration. We join the pair by a tree
edge, deactivate one endpoint and double the weight of every ball
separating the pair. A ball continues to participate even after its
center becomes inactive.

Fix \(0<\delta<1\). With \(u\) active vertices the minimum fraction of
weight separating a pair is \(O_\delta(u^{-1+\delta}\log(2u))\).
Sample \(l=\lfloor u^{1-\delta}\rfloor\) balls independently by weight.
Choose \(\epsilon>0\) so that \((1-\delta)(1+\epsilon)<1\).
By symmetry of distance the membership vectors are ball traces on
the sampled centers. Repetitions add no new traces. The trace bound
gives \(O_\epsilon(l^{1+\epsilon})\) vectors, fewer than \(u\) for
large \(u\).

Some pair must therefore agree on the sample. If every separating
fraction exceeded \(3\log(u)/l\), each pair would agree with probability
at most \(u^{-3}\). Summing over pairs gives a contradiction. Enlarging
the constant covers the remaining small values of \(u\).

Each step multiplies the total weight by one plus this minimum fraction.
Thus its final logarithm is \(O_\delta(m^\delta\log(2m))\), which bounds
the number of tree edges crossing each ball up to a constant factor. The
edges form a tree by the deletion order. In first-visit order on a
traversal using each edge twice, each ball is a union of \(m^{o(1)}\)
intervals, since deleting positions cannot increase the number of bit
changes. Here and below \(m^{o(1)}\) as an upper bound means
\(O_\epsilon((m+2)^\epsilon)\) for every \(\epsilon>0\), uniformly in the
class.

\paragraph{Computing the order by interval updates.}
The difficulty in implementing this rule is that one doubling may
change many pair costs. To update them in intervals we would like
to have the very order we are computing. Orders on two halves of
the vertex set will suffice.
The same tree construction works on any subset of \(s\) vertices,
keeping all \(m\) balls of the original graph restricted to this
subset. In the sampling proof the active vertices are still tested
against the original sampled centers. The initial total weight
is \(m\), even when several balls have identical restrictions.
With \(W\) the final total weight, summing the logarithmic increases
over the active sizes gives
\[
 \log W\le \log m+
 O_\delta\Bigl(\sum_{u=2}^{s}u^{-1+\delta}\log(2u)\Bigr)
 =\log m+O_\delta(s^\delta\log(2s)).
\]
Each ball is doubled at most \(\log_2 W\) times, uniformly over
subsets. All weights and sums of weights use \(m^{o(1)}\) bits,
including the \(O(\log(2m))\) bits for summing \(m\) terms.

For a set of size \(s\ge2\) we recursively order two nearly equal
halves, starting each time with unit weights and stopping at
singletons. The concatenation of the two orders gives an array in
which each ball and its complement are unions of \(m^{o(1)}\)
intervals by the bound on each half. A scan of the \(m\) membership
rows finds all the intervals.

This concatenation serves only to index the computation. We run the
greedy construction afresh on the set of size \(s\), and its new tree
determines the traversal order we return. For each active vertex
\(v\) we maintain an array in which position \(u\) holds the weight
separating \(v,u\), with the diagonal and inactive positions disabled.
An increment \(w\) to a ball adds, in each row \(v\), precisely \(w\)
on the intervals of opposite membership. Initializing each ball with
an increment of one gives the starting costs.

A scan of the row minima finds a globally minimizing pair, with
ties settled by original vertex indices. Scanning the \(m\) bits
at each endpoint identifies the separating balls. For each of
these we add its old weight to the arrays as above and double its
weight. Retiring one row also disables its position in every
remaining row.

A balanced binary tree over each array stores the minimum active
entry with its index and a pending increment for the subtree. A fully
covered node receives the increment at once. Push pending increments
to the children before descending at either boundary and recompute
minima on the way back. Empty nodes remain disabled. Only two boundary
paths and their siblings are visited, giving \(O(\log(2s))\) operations
per interval addition or point deletion. Thus one ball update costs
\(s\,m^{o(1)}\) bit operations. There are \(m^{1+o(1)}\) updates,
including initialization, by summing the crossing counts over balls.
The arrays, scans and deletions take an additional
\(O((s^2+sm)m^{o(1)})\) time. At each depth of this balanced recursion
the subset sizes sum to at most \(m\), so the total time is
\(m^{2+o(1)}\). The bound on the number of intervals at each step
comes from the greedy tree on each half, independently of the orders
used to compute those trees.

\paragraph{From a low-crossing order to a cover.}
Cut the order greedily into blocks. A block starting at \(v\) is the
longest initial segment of the remaining order inside \(B_{2b}(v)\). Its
cluster is the union of the closed \(b\)-balls of its members, inducing a
subgraph contained in \(B_{3b}(v)\). Each vertex belongs to at most
\(m^{o(1)}\) clusters. In fact the blocks whose clusters contain \(x\)
meet \(B_b(x)\), and each interval of that ball meets at most two blocks.
Once a block starts within the interval it must include its entire
remaining suffix by the triangle inequality. This proves both coverage
and the overlap bound, including isolated vertices.

\paragraph{Evaluating a formula on the cover.}
For a sentence or a unary formula with all answers requested, we
keep the syntax budget of Section~\ref{sec:A2} for the original
quantifier rank \(q\), even when later formulas are shorter.
With \(b=r_0\) and \(R=3b\) fixed throughout, we apply
Lemma~\ref{lem:localization} at every call. The same recursion
computes both the arrays requested during localization and any
final local unary arrays.

\begin{enumerate}
\item A block's cluster contains the \(b\)-balls of all its members.
By locality we can therefore evaluate their tests inside the cluster.
\item Within the cluster we take the next deletion of
Section~\ref{sec:A1}, using the block start as center and the earlier
graphs on this branch as history. The translation of
Section~\ref{sec:A2} gives a recursive unary query on the remaining
graph and a sentence for each required deleted argument, obtained
by fixing it in the translation. On an empty graph the empty
quantifier rules give the sentence answers and all arrays are empty.
\item Since the blocks partition the vertices, their answers assemble
into arrays for the prescribed Boolean operations with the truth
constants. For sentences only the constants remain after localization.
\end{enumerate}

Every recursive call loses at least its center, so induction on
graph size proves correctness on arbitrary graphs. The translated
test may cease to be local. This causes no difficulty because we
used locality on the intact cluster \emph{before} translation and
localize afresh at the next call with the same budgets. The algorithm
needs no bound on run length, crossing counts or ranks.

\paragraph{Preprocessing and query costs.}
Once the initial rank budget is fixed, the graph alone determines
the cover, centers, paths, deletions and all induced graphs in the
recursion, using fixed vertex indices for all choices. We can thus
build just one child per block and reuse it for every call on that
block, whatever the formula or marks. Even on arbitrary inputs this
preparation terminates by strict decrease of the graph size.

On a nowhere dense class Lemma~\ref{lem:run} bounds the depth by a
constant \(H\). Formula lengths, palettes and the number of calls
per block are bounded by iterating the finite syntactic operations
\(H\) times. For a node of size \(m>0\), the sum of the cluster
sizes, hence also of the nonempty child sizes, is
\(O_\eta(m^{1+\eta})\) for every \(\eta>0\) by the overlap bound.
At depth \(i\) the sum of node sizes is at most
\(C_\eta^i n^{1+i\eta}\), using \(m\le n\) at each step. Taking
\(\eta\) arbitrarily small for fixed \(H\), the sums of node sizes
and of cluster sizes over the whole recursion are each
\((n+2)^{1+o(1)}\) as upper bounds. Counting repeated calls multiplies
these bounds by at most a constant. Charge empty calls to their blocks.

Store distances and shortest-path predecessors from every vertex in
each node and in each intact cluster. On \(m\) vertices this takes
\(m^{2+o(1)}\) time by breadth-first search from each source using
adjacency lists and Lemma~\ref{lem:subdivision}. All these graphs
are induced subgraphs of the original graph. Building the cover
costs \(m^{2+o(1)}\) as above, including a scan of each member's ball
to form cluster lists. Inducing a graph costs at most quadratic
many indexed adjacency lookups in its own size. Retain local indices
and the maps to parent indices. The paths from earlier centers can
then be read in their own graphs in boundedly many steps, as both
length and depth are bounded. One scan of a cluster suffices to
identify the deleted points. Summing the quadratic costs using the
size sums gives the stated preprocessing time, including logarithmic
index costs.

With these tables, localization needs only a bounded number of scans
per node apart from its recursive calls. For each far clause, scan
the candidate set, testing distance to at most \(k+1\) chosen centers
by lookup, and construct the indicated marks by scans. Tests on
tuples in near clauses remain formulas until evaluated recursively.
Restricting marks, recording distances and adjacency to deleted
points in the intact cluster, and assembling the answers take a
bounded number of scans per cluster. No fresh distance search or
graph copy is needed. The same size sums give the asserted time
per assignment, including the cost of reading the marks.
\end{proof}

\subsection{Allowed sorts, their sizes and how to enumerate them}\label{sec:A5}

One host vertex may have many presentations by long real tuples.
We need to count the vertices and find one presentation of each
without scanning all those tuples. Counting by tuple codes requires
arbitrary marks on the quotient points. Even one such mark can
pull back to a relation of high arity on the input.

Recall from Section~\ref{sec:desc} that each sort is a quotient of
a definable set of nonempty real tuples. The sentence \(\OK_P\)
checks the presentation rules starting from the real sort.
These allow definable images of subsets, pairs on relations excluding
a fixed biclique, and lists of length \(k\ge2t-1\), \(t\ge1\), in
which any \(t\) fixed positions determine the point. We can add
relations on these sorts even when we never intend to store them.

\begin{lemma}[Joint expansion of a stable class]\label{lem:expand}
Take any monadically stable class, allowing finitely many unary input
marks. On any subclass where a fixed list of sorts is allowed, the
structure consisting of these sorts, the real points and any fixed finite
list of FO relations on them, of any fixed arities, is monadically
stable. All the sorts in this conclusion can therefore be marked
arbitrarily and simultaneously.
\end{lemma}

\begin{proof}
We can give each new point its own vertex before introducing any
of the arbitrary marks. To do so, we strengthen the elementary theory
of Section~\ref{sec:logic} for the marked inputs by the FO sentences
certifying the sort rules on the subclass. Theorem~\ref{thm:encoding}
encodes each specified relation on the allowed sorts, retaining all
designated sorts and using distinct private tags. Unary data need
only marks. By Theorem~\ref{thm:joint} the combined encoding is
nowhere dense over this theory. The conversion of
Section~\ref{sec:assembly} then gives a single nowhere dense class
of simple graphs and a fixed FO transduction recovering the whole
many-sorted structure, with an extra isolated marked vertex for
sentence bits. The conclusion follows by Section~\ref{sec:A2} and
composition, since the new marks can now be put on individual
vertices.
\end{proof}

\paragraph{How many auxiliary vertices are there?}
Include, for each designated sort, its relation between a point and all
its flattened representatives on the real sort. This is an invariant FO
relation, of arity one plus the representative width. In
Lemma~\ref{lem:expand} take the points in that sort as \(Y\) and the real
elements as \(X\) in Section~\ref{sec:A3}. The representatives are
nonempty as a family and no representative is shared. Hence each sort has
size \(O_\epsilon((n+2)^{1+\epsilon})\). This applies in particular on
the passing subclass of each fixed description. The graph conversion uses
only a constant number of copies and an isolated marker. For the edge bound, choose \(\delta>0\) with
\((1+\delta)^2\le1+\epsilon\). Use slack \(\delta\) in the vertex
bound and apply Lemma~\ref{lem:subdivision} with exponent \(\delta\)
to the resulting nowhere dense graphs.

\paragraph{Finding representatives by interval queries.}
An interval containing a presentation of a point may tell us nothing
new if that point already appeared to its left. We should discard
the interval only when this happens to every point it contains.
The algorithm alone sees the input enumeration of the real universe. At
representative width \(w\) this gives a lexicographic order on the
\(n^w\) tuples. For an interval \([L,U]\) we ask
\[
  \exists x\in [L,U]\ \bigl(\operatorname{Dom}(x)\ \land \neg\exists y<L\ (\operatorname{Dom}(y)\land E_P(x,y))\bigr),
\]
where \(E_P\) is the sort equivalence and the variables here are blocks
of length \(w\). This is exactly the test that the interval contains the
first representative of at least one point. The earliest representative
of a witnessing class is no later than \(x\) and cannot precede \(L\).
Both endpoints are fixed for each query. Each comparison with a fixed
tuple is a finite disjunction by first differing coordinate, using only
unary initial segments and singleton marks. The syntax is fixed for the
sort.

Starting with the whole range, we bisect only positive intervals and
emit the positive singletons. For \(M\) quotient points this costs at
most
\(1+2M\lceil\log_2(n^w)\rceil\) tests for \(n\ge1\), since at any one
level the positive intervals are disjoint. Endpoints use
\(O(w\log(n+2))\) bits.

We can enumerate the stored binary predicates without scanning the
product of two representative lists. For a predicate \(D\), fix each
first representative \(u\) in its left sort in turn, naming its
coordinates by singletons. Run the interval search on the right
sort with the extra conjunct \(D(u,x)\) on the witness \(x\).
Invariance under the right equivalence means that the earliest
representative of any witnessing class still satisfies this conjunct.
Thus the emitted right representatives are exactly those adjacent
to \(u\), with the same names as in the original enumeration.
Locate their indices by binary search in the sorted list.

If the left sort has \(M\) points and \(D\) has \(e_D\) true ordered
pairs, this takes at most
\(M+2e_D\lceil\log_2(n^w)\rceil\) queries for right width \(w\).
Each true pair contributes its own edge between role copies in
Proposition~\ref{prop:graph}, including a diagonal pair. Hence both
\(M\) and \(e_D\) are \((n+2)^{1+o(1)}\) as upper bounds. A single query
per point suffices for each unary predicate. Including sort enumeration
this gives
\((n+2)^{1+o(1)}\) queries of finitely many shapes for a fixed passing
description. Each failed candidate costs just its FO check, and
first success bounds all indices on the promise.

\subsection{Adding an element and induction on arity}\label{sec:A6}

Write \(A_i\) for the induced prefix on the first \(i\) input elements,
with nullaries unchanged. A domain mark shows that all prefixes
belong to a monadically stable class. On each nonempty prefix we
use the \emph{first} passing description in the enumeration of
Section~\ref{sec:effective} and record its index, the correspondence
between real vertices and input elements, and its actual decoder.
One description passes on every nonempty member of the prefix class.
All first successes therefore lie in the finite segment ending at
that description. The empty prefix uses the isolated marker.

For a ternary relation, the new element \(e\) can occupy one,
two or all three positions, giving for example \(R(x,e,z)\),
\(R(e,y,e)\) and \(R(e,e,e)\). Specifying all its positions leaves
only old arguments to vary. This convention also tells the decoder
exactly which slice to read when arguments repeat.

Given the marked graph \(H_i\) for the old prefix, we form \(B_i\)
by adjoining to \(H_i\) an isolated vertex \(e\) for the next element.
We retain the old colors and give the new vertex a separate mark.
For each positive-arity symbol \(D\) and nonempty subset \(J\) of
its positions, we record a slice \(D_J\) on the old real vertices.
Its value is the input value when
\emph{exactly} the positions in \(J\) are filled by \(e\) and the
remaining positions, in their original order, are filled by the slice
arguments. Positive-arity slices are false off their designated domain. A
slice with no remaining argument is one bit. This construction uses only
arities at most \(a-1\) beyond the graph. The old nullaries can be read
from the marker. With a fixed preceding index, \(A_{i+1}\) is
FO-interpretable in \(B_i\) by taking the old real vertices plus \(e\),
using the old decoder relativized to \(H_i\) on old arguments and the
indicated slice on other arguments. A mark on \(A_{i+1}\) goes on its
designated vertices. The case distinction respects repeated entries.

\paragraph{Stability of the intermediate inputs.}
The slices and the old graph must be considered together. Even two
star forests can have a union with unbounded shallow clique minors
(Proposition~\ref{prop:forests}). Here both parts come from the
same marked extension of the prefix.

We use two closure properties of monadic stability and monadic
dependence. Both pass to transduction images, including induced
substructures selected by a domain mark. Indeed, transductions
compose by pairing copy tags, keeping separate unary marks for each
earlier tag and relativizing quantifiers to the earlier domain.
Both properties also pass to finite unions of classes. Suppose a
transduction witnesses failure on a finite union. For each \(s\)
ask for the half-graph of order \(s\) in the stability case, or
the disjoint union of all \(s\)-vertex graphs in the dependence
case. One constituent supplies these outputs for unbounded \(s\).
A further mark selects any desired half-graph or graph, respectively.

To show that the intermediate structures \(B_i\) form a monadically
stable class, fix a possible preceding description and consider
nonempty old prefixes. Mark \(e\) and the old domain in \(A_{i+1}\),
and restrict to inputs on which the description passes on that
domain. This is a monadically stable class. The old real sort is a
definable subset. Relativizing each subsequent presentation to the
old domain preserves its FO certification conditions, including its
biclique exclusion. The graph conversion uses tagged copies, with
separate copies of the singleton for the isolated marker and \(e\).
All graph relations, colors and slices are FO over these sorts.
Lemma~\ref{lem:expand} applies, and forgetting surplus data gives
\(B_i\). Empty old prefixes give only bounded structures. Taking
the finite union over the relevant indices proves the claim.
We may use separate vocabularies or disjoint tags with unused
symbols interpreted as empty.

\newpage
\paragraph{One graph for all queries at a prefix.}
We use one graph \(J\) representing \(B_i\) for all queries at
this step. The graph we keep, \(H_{i+1}\), represents the enlarged
prefix itself.

\begin{figure}[htb]
\centering
\begin{tikzpicture}[every node/.style={font=\small},box/.style={draw,
  rounded corners=1.5pt,minimum height=8mm,inner xsep=7pt}]
  \node[box] (h) at (0,.65) {\(H_i\)};
  \node[box] (s) at (0,-.65) {\(e\) and slices};
  \node[box] (b) at (2.7,0) {\(B_i\)};
  \node[box] (j) at (6.05,0) {\(J\)};
  \node[box] (n) at (10.05,0) {\(H_{i+1}\)};
  \draw[->] (h.east)--(b.west);
  \draw[->] (s.east)--(b.west);
  \draw[->] (b)-- node[above]{encode once} (j);
  \draw[->] (j)-- node[above]{interval queries} (n);
  \node[below=5pt] at (j.south) {vary the marks};
\end{tikzpicture}
\caption{Extending a prefix. A single recursive call produces \(J\)
when \(a>2\). At \(a=2\) we take \(J=B_i\) with nullary bits kept
separately. Only \(H_{i+1}\) is needed at the next step.}
\end{figure}
For \(a=2\) the slices carry only unary and nullary data. The graphs
\(B_i\) form a nowhere dense class by Section~\ref{sec:effective}
and the isolated point construction. Thus Section~\ref{sec:A4}
answers every query of Section~\ref{sec:A5} on \(A_{i+1}\) after
translation to \(B_i\).

For \(a>2\) the stability just proved lets us encode \(B_i\) once at
arity \(a-1\). Translate each query through the actual decoder of
this encoding, copy its unary marks to the designated vertices of
\(J\), and apply Section~\ref{sec:A4}. The same \(J\) works for
all assignments of the marks, however many queries we ask.

In either case the first passing description on \(A_{i+1}\) gives
\(H_{i+1}\). For model checking we translate the sentence to the final
host and apply Section~\ref{sec:A4}. The outer call takes \(a\) to be
the maximum of two and the actual symbol arities, including unary and
nullary vocabularies at the binary base. A larger arity bound only
weakens the estimate.

\par\medskip
\noindent\begin{minipage}{\linewidth}
\small
\begin{verbatim}
encode(A, a)
    H = empty-domain marker with the nullary data
    for the next element e in input order
        B = graph H with its marks, isolated e and the new slices
        if a = 2
            J = B as a colored graph, keeping nullary bits separately
        otherwise
            J = encode(B, a - 1) with its vertex map and decoder
        to answer any query on the enlarged prefix
            translate the query through B and then J
            preprocess J once per translated query shape, on first use
            put its unary marks on the designated vertices of J
            evaluate it on J by the graph procedure
        find the first passing description using these queries
        H = build its graph by interval search and tests on representatives
    return H, the real vertex map and the actual decoder

evaluate(A, sentence, a)
    encode A at arity a
    evaluate the translation on the result by the graph procedure
\end{verbatim}
\end{minipage}
\par\medskip

The search terminates even off the promise. For each particular input it
can use the full successive product sorts with biclique threshold one
larger than the real universe, as explained in
Section~\ref{sec:effective}. All tests are exact even on inputs on which
they may be slow. Calls to smaller arities do not need class data. Each
returned graph is precisely the construction on the current prefix up to
the choice of names. Induction on arity and then on prefix length proves
correctness without relying on a time bound to justify termination.

\paragraph{The cost of extending a prefix.}
Put \(N=n+2\). By Section~\ref{sec:A5} both \(H_i\) and \(B_i\)
have at most \(N^{1+o(1)}\) vertices. Applying the same estimate
on the finitely many intermediate classes gives this bound for \(J\).
Here and below the constants may depend on the class, vocabulary,
fixed tests and positive slack. For exponent \(c\ge1\) and target
slack \(0<\eta\le1\), substitution of an almost-linear size bound
costs at most \(\eta\) in the exponent if both estimates use
\(\delta=\eta/(3(c+1))\), since \((1+\delta)(c+\delta)\le c+\eta\).
The arity bounds the nesting depth of these substitutions.

On the promised class the search examines only a bounded initial
segment of descriptions. Thus only finitely many decoders and
translated query shapes occur. Preprocessing \(J\) on first use
of each shape costs \(N^{2+o(1)}\) in total per prefix by
Proposition~\ref{prop:evaluate}.
Section~\ref{sec:A5} gives at most \(N^{1+o(1)}\) queries per prefix.
Even adaptively chosen singletons and initial segments are unary
assignments, each read, lifted along the vertex maps and evaluated in
\(N^{1+o(1)}\) time. Endpoint arithmetic and representative lookups
cost polylogarithmically many bit operations per tuple. Including
preprocessing and writing the hosts, the total query cost over all
prefixes is \(N^{3+o(1)}\).

We use indexed arrays with logarithmic-bit indices, allowing for
the fixed description widths, and charge bit costs for long integers.
Preparing the input tables once costs \(N^{a+o(1)}\), even from lists
of distinct tuples (Section~\ref{sec:A8}). At each prefix we can copy
the graph, add \(e\) and materialize all slices of \(B_i\) in
\(N^{\max(2,a-1)+o(1)}\) time. Each slice entry is either false off
the designated domain or a direct table lookup via the vertex map.
For \(a=2\) this finishes the preparation of \(J\). For \(a>2\)
each of at most \(n\) recursive calls costs \(N^{T_{a-1}+o(1)}\)
by induction and the substitution estimate. Thus
\[
  T_2=3,\qquad T_a=\max\{3,a,1+T_{a-1}\}=a+1
  \quad(a\ge3).
\]
After the last batch of prefix queries, only one translated sentence
remains on the final host. It can be decided in almost linear
time~\cite{gks}. For uniformity we use Proposition~\ref{prop:evaluate}
even here. Its \(N^{2+o(1)}\) cost, including fresh preprocessing,
leaves \(T_a\) unchanged.
For dense tables of actual maximum arity \(a\ge2\)
we have \(L\ge n^a\), so the bound in input length is
\((L+2)^{1+1/a+o(1)}\), at most \((L+2)^{3/2+o(1)}\).
A sparse tuple list need not have this length.

The bounded set of final indices gives a finite palette and a single
decoder on the promised class. The index on the isolated marker
selects a disjunct, including a separate empty case. No construction
history or input order is needed. This proves the advice-free bounds
of Theorem~\ref{thm:main}. For queries on a given tuple, name its
entries by singleton marks on the designated vertices and evaluate
the resulting sentence.

\subsection{Effective constants when ladder bounds are available}\label{sec:A7}

Suppose an oracle bounds the ladder height of each formula on two
single elements over all expansions by its specified finite unary
palette. We need such bounds also for the \(B_i\). Since an arbitrary
mark on a quotient sort need not pull back to unary marks on the
input, we pass through the sparse host of the joint expansion.

\paragraph{From descriptions to shallow minors.}
The compiler's cutoff bounds the list of valid descriptions \(P\)
and hence the list of tests.
Lemma~\ref{lem:ground} allows fixed FO restrictions, so the search
works over \(\Gamma\cup\{\OK_P\}\) even if this theory has no model.
For the joint expansion of Section~\ref{sec:A5} we fix the initial
sorts and presentations and require FO agreement on representatives
of the designated points. Theorem~\ref{thm:encoding} ensures success.

For each \(R\), Theorem~\ref{thm:joint} excludes some \(K_b\) as a
depth-\(R\) minor even over infinite models. The parallel refutation
search of Theorem~\ref{thm:compiler} finds such a \(b\ge2\) using the
bounded path formula on representatives, disjoining over tags and
omitting the isolated marker.

\paragraph{From shallow minors back to ladders.}
The proof of Lemma~\ref{lem:run} bounds the number \(m\) of distinct
centers joined pairwise by paths \(P_{ij}\) of length at most \(R\)
with \(P_{ij}\cap P_{kl}=\varnothing\) for \(i<j<k<l\). Their union
inherits the exclusion and has at most \(m+(R-1)\binom{m}{2}\)
vertices. Testing all such unions for successive \(m\) gives a
computable run bound \(H\).

For a fixed test, \(H+1\) iterations of Section~\ref{sec:A2} over
all greedy list lengths and truth bits bound formula sizes, marks
and branching. With \(j\) unary tests and \(s\) deleted vertices,
\(2^{2j}(t+2+2s)\) matched pairs suffice to retain \(t\). Some
pattern of unary answers on the two sides occurs at least \(t+2+2s\)
times. We lose at most two indices at the boundary and two per
deleted vertex. Working backwards from one pair bounds ladder
heights on colored graphs. Singleton tests on the joint expansion
pull back through the decoder with separate marks for each of the
\(k\) copy tags. Thinning to a fixed tag pair costs at most a
further factor of \(k^2\).

\paragraph{Counting and evaluation.}
By Lemma~\ref{lem:rank}, the ladder bound for a ball test rules out
some decision-tree depth. To find the first such depth we need only
test bit matrices with one row per leaf and one column per internal
node. This determines the prediction formulas of Section~\ref{sec:A3}.
For each application of Lemma~\ref{lem:counting}, translate the path
tests of lengths \(1,\ldots,L(\eta)\) on selected subgraphs through
the coordinate selectors and edge marks. If \(h\) is the largest
resulting ladder bound, a subdivision of order \(2(h+1)\) at any
one of these lengths is impossible. Retaining just the paths of a
half-graph would give a ladder of order \(h+1\).

To compute the density threshold in Lemma~\ref{lem:subdivision},
take \(c_t=1/(32t^2)\), since
\((1-1/d)^{d-2}\ge1/4\) for \(d\ge2\), and \(\gamma=c_t/(2t^2)\).
At density \(a\ge4\) we have \(d\ge a/4\), so each reduction retains
density at least \(\gamma a/4\) and reduces the order by a factor
at least \(\gamma a/8\). For \(p\eta>1\) it suffices to take \(n\)
large enough that
\[
  (\gamma/4)^p n^\eta\ge8t+4,\qquad
  n\bigl[8/(\gamma(\gamma/4)^p n^\eta)\bigr]^p<1.
\]
All slacks can be rational. The inequality \(\log x\le x^\alpha/\alpha\)
for \(x\ge1,\ \alpha>0\) absorbs the logarithmic factors with explicit
constants. Once the trace constant is known,
\((1-\delta)(1+\epsilon)<1\) gives a computable threshold for fewer
than \(u\) traces in the sampling argument with \(u\) active vertices.

On a subset of size \(s\) retain all \(m\) balls in
Section~\ref{sec:A4}. A common bound for bit lengths, interval
counts and doublings per ball is
\(F=C_\delta(\log(2m)+s^\delta\log(2s))\). The \(O(mF)\) updates
cost \(O(smF^3\log(2s))\) bit operations in total apart from
logarithmic indexing costs. Summing over the balanced recursion
on halves thus allows any positive slack by choosing \(\delta\)
small enough. For the cover recursion first compute \(H\), then
choose the overlap exponent so that the loss \(H\eta\) in the
size sums fits the prescribed slack. The evaluator itself needs
neither the ranks nor \(H\).

\paragraph{Returning to the smaller arity.}
A domain mark gives ladder bounds for prefixes by relativization.
For each old description, apply the joint search to marked one-element
extensions, relativizing the passing sentence to the old domain.
This gives ladder bounds for \(B_i\) with all slices. Empty prefixes
contribute a separate constant. Recurse at smaller arity, splitting
the time slack as in Section~\ref{sec:A6}. The formula sizes and
operation counts in Sections~\ref{sec:A4}--\ref{sec:A6}, summed over
query shapes and maximized over descriptions, give explicit size
and time constants for any rational slack.

For fixed \(\Sigma\) and, in model checking, fixed \(\varphi\),
only finitely many oracle values enter each computation. Computable
bounds give computable parameter dependence, completing the proof
of Theorem~\ref{thm:main}. The encoder itself uses no oracle.
Membership alone need not supply ladder bounds (Proposition~\ref{prop:halting}).

\subsection{Input access and the dependence on arity}\label{sec:A8}

How much of the arity dependence comes from reading the input?
Even with unlimited computation between probes, a full scan can
be necessary.

For the time bounds we write \(n\) and the indices \(0,\ldots,n-1\)
in binary without padding. Only the algorithm sees this order.
Each relation of positive arity is a bit table in tuple order or a
list containing each true tuple once. Entries within a tuple may
repeat. Each nullary symbol takes one bit. Padded or redundant lists
incur extra reading and normalization costs in the actual input
length. A dense table of \emph{actual} maximum arity \(a\ge2\)
ensures \(L\ge n^a\). An arity bound alone does not.

We count only input probes by deterministic exact encoders returning
explicit marked hosts. For any fixed decoder, nonisomorphic inputs
must give different marked outputs, even with recovery only up to
isomorphism. For each promise we also give an encoding and decoder
attaining the lower bound.

\begin{proposition}[Dense bits, including diagonals]\label{prop:query}
For one \(k\)-ary relation, \(k\ge2\), promised to be empty or
a single ordered tuple on \(n\) elements, the deterministic worst-case
bit-query complexity is exactly \(n^k\). The class is monadically
stable. When a probe reads at most \(b\) bits, at least
\(\lceil n^k/b\rceil\) probes are necessary in the worst case.
\end{proposition}

\begin{proof}
One scan suffices to encode the relation on an edgeless graph with
a singleton mark for each role when the tuple is present. Different
roles may name the same point. A further unary set, nonempty exactly
in the singleton-tuple case, serves as an existence flag. This also
gives stability by Section~\ref{sec:A2} and composition.
On the empty table an unread bit could be flipped without changing
the computation. This would give identical marked outputs for
nonisomorphic inputs. All \(n^k\) positions must therefore be
inspected. If diagonals are excluded the same reasoning on injective
tuples gives \(n(n-1)\cdots(n-k+1)\) for \(n\ge k\).
\end{proof}

\begin{proposition}[Unindexed lists in arbitrary order]\label{prop:list}
The list oracle gives \(n,k\) and the tuple count \(m\). A probe at
a position returns the whole tuple there. No other information, such
as byte offsets or total serialized length, is available.
For \(k\ge2\) and \(n\ge4\) there is a monadically stable promise
with duplicate-free lists of the same tuple count
\[
             m=\lfloor n/2\rfloor n^{k-1}
\]
on which exactly \(m\) tuple probes are necessary and sufficient in
the deterministic worst case.
\end{proposition}

\begin{proof}
For a set \(S\) of size \(\lfloor n/2\rfloor\), take as baseline all
tuples whose first coordinate belongs to \(S\). We also allow one
deletion from this relation together with one insertion starting
outside \(S\). As before, monadic stability follows by interpreting
the relation on an edgeless graph with a mark for \(S\), a change flag and
singleton marks for the coordinates of both exceptional tuples.

On the baseline, replace the tuple at any uninspected list position
by a tuple starting outside \(S\). This preserves \(m\) and all probed
answers. Unpadded binary encodings may differ in byte length.
Every first-coordinate fiber originally had size
zero or \(n^{k-1}\). The perturbed list has an intermediate fiber
size, so the structures are nonisomorphic. Conversely, after reading
the list once, recover \(S\) by testing whether each fiber has
strictly more than \(n^{k-1}/2\) members. This works since
\(n^{k-1}\ge4\). Scanning the resulting table in memory finds any
deletion and insertion and gives the required marks.
\end{proof}

The empty-table adversary also applies to the fixed sentence
\(\exists x_1\cdots\exists x_k\,R(x_1,\ldots,x_k)\). For the
list promise just proved, the sentence
\[
  \exists x\,\exists\bar y\,\exists\bar z\,
  (R(x,\bar y)\land\neg R(x,\bar z)),
  \qquad |\bar y|=|\bar z|=k-1,
\]
detects exactly the presence of an intermediate fiber, so the
same adversary forces \(m\) probes. To cover all nontrivial list
lengths with a single class and sentence at each arity, we need a
test that works on both short and long lists. Placing the diagonal
first makes every prefix comparable with it by inclusion. A single
replacement can destroy comparability at either end of the range.

\begin{proposition}[Every list length]\label{prop:all-lengths}
For each \(k\ge2\) there is a monadically stable class with one
\(k\)-ary symbol and an FO sentence such that for every \(n\ge2\)
and \(0<m<n^k\), both exact encoding and deciding the sentence
have deterministic worst-case cost exactly \(m\) tuple probes.
\end{proposition}

\begin{proof}
On a universe \(A\) of size \(n\) order the diagonal tuples
\(\Delta=\{(x,\ldots,x):x\in A\}\) before all other tuples, with
lexicographic order within each group. Besides the first \(m\)
tuples we allow the variant obtained by replacing the first tuple
by the last of the full order, and we close under isomorphism.
For fixed \(k\) a bounded number of marks on an edgeless graph
defines any initial segment. We record the group of the cutoff
and, in each coordinate, the singleton cutoff entry and the set
strictly below it. The first differing coordinate suffices for the
comparison. Singleton marks for the two exceptional tuples and
a flag implement the variant. This proves monadic stability and
gives a decoder. After reading the list one can find suitable marks
even by exhaustive search.

The distinguishing sentence says that \(R\subseteq\Delta\) or
\(\Delta\subseteq R\). The initial segment satisfies it, while
the variant omits a diagonal tuple and contains a nondiagonal one.
The adversary answers fresh probes from the \(m-1\) common tuples
without repetition and gives the same answer whenever a position is
revisited. Both completions remain possible until the last position is
read. This forces \(m\) probes
even up to isomorphism. At \(m=0\) and \(m=n^k\) the tuple count
alone determines the relation.
\end{proof}

These bounds exclude an absolute time exponent in \(n\) across
all arities in the respective access models. At arity \(a=k\) the
dense examples leave one power of \(n\), up to subpolynomial
factors, between input access and our time bound. For short lists
the probe bound does not address the additional computation.

\clearpage
\addtocontents{toc}{\protect\newpage}
\part{Ordered Hosts: Tree Orders, Twin-Width,~and~Reducts}

On a chain of \(2^d-1\) points, \(d\ge1\), the \(2^d\) initial
segments have VC dimension one. No segment contains the later of two
points without the earlier. Yet testing membership at the median of
the remaining interval halves the possible cuts at each step, giving
a full decision tree of depth \(d\). The incidence graphs are definable
on marked linear orders, hence monadically dependent by
Section~\ref{sec:B4}. Thus monadic NIP gives no uniform bound on the
decision-tree rank used in Part~I (Proposition~\ref{prop:descent}).

Given the order, a decoder answers each query by one comparison.
Which tree orders suffice with a nowhere dense graph reduct and
joint monadic dependence?

Section~\ref{sec:B} classifies hereditary order families for private
chains. A missing disjoint union of chains forces the base to admit
a linear order preserving monadic dependence. Section~\ref{sec:C}
equates this with bounded twin-width and turns a width-\(d\)
contraction into a linearly ordered matching of joint twin-width at
most \(d+2\). In Section~\ref{sec:D} we apply Theorem~\ref{thm:main}
to the monadically stable reduct and restore the order, preserving
joint dependence under arbitrary marks. With unrestricted tree
orders, such reducts, nowhere dense graphs and matchings give the
same covers.

\section{Tree orders and private chains}\label{sec:B}

Write \(D(w,h)\) for \(w\) mutually incomparable chains of \(h\)
points each, where \(w,h\ge1\). A chain with isolated points can
have arbitrarily large height and width yet omit \(D(2,2)\).
Can a first-order decoder compensate by using a larger host?

A tree order is a strict partial order in which each point's
predecessors form a chain. Several minimal points are allowed.
We call a family hereditary if it is closed under induced suborders
and isomorphism. A \emph{dependent cover} uses a fixed FO transduction
of a jointly monadically dependent class of tree-ordered simple graphs
with nowhere dense graph reducts. Both properties persist under
induced substructures.

\begin{mainthm}[Private orders on a sparse graph]\label{thm:trees}
Let \(\mathcal G\) be any nowhere dense class of finite simple graphs
containing a nonempty graph. For each vertex keep the vertex as a center
and attach a nonempty private finite linear order of arbitrary length.
Retain the graph on the centers, the map to the owning center and the
orders on the separate fibers. Denote this class by \(F(\mathcal G)\).
The same assertions hold for the simple-graph version defined in
Section~\ref{sec:B4}.

\begin{enumerate}
\item These classes are monadically dependent.
\item Let \(\mathcal T\) be any hereditary family of tree orders. There
is a dependent cover using only orders in \(\mathcal T\) \emph{if and
only if} \(\mathcal T\) has unbounded height and at least one of the
following holds.
\begin{itemize}
\item \(\mathcal T\) contains every \(D(w,h)\).
\item The graphs of \(\mathcal G\) admit a choice of a linear order per
graph with the resulting ordered class monadically dependent.
\end{itemize}
\item For \(\mathcal G\) the class of all subcubic graphs, containing
every \(D(w,h)\) is necessary and sufficient. For the class of all
graphs of maximum degree at most two, unbounded height alone suffices.
\end{enumerate}
\end{mainthm}

For subcubic bases no increase in host size can compensate for
the missing \(D(2,2)\) in our example, or indeed for any missing
\(D(w,h)\). The family of all disjoint unions of chains suffices.

\paragraph{Passing to induced suborders.}
The rooted definition in \cite[Section~2.2]{bom} requires a unique
minimum. We use its closure under induced suborders. A finite order
with linearly ordered predecessor sets becomes rooted on adjoining
a new minimum. For unrestricted covers the new point can be isolated
in the graph and ignored by a domain mark. On nonempty hosts one
tagged copy of a marked singleton supplies it, so joint dependence
is preserved by composition. Empty hosts give only bounded cases.
Taking the hereditary closure permits deletion of the root again.
Our height statements and restricted order families use the
induced-suborder convention throughout. Requiring a minimum in
\emph{every} nonempty induced suborder would force a linear order,
since two incomparable points have no minimum in their own suborder.
Under that stricter reading, item~3 of Theorem~\ref{thm:trees}
rules out universal coverage even for hereditary graph classes.
Indeed the simple-graph example there remains monadically dependent
on taking its hereditary closure, and any cover of that closure
would cover the example.

\paragraph{Why joint dependence matters.}

Without a joint dependence requirement every finite relational structure
in a fixed vocabulary can be decoded from a linearly ordered matching.
For each element we make an ordered block with a marked header and a
port for every occurrence in a true tuple. Each true tuple has its own
block, with a header carrying its symbol and one port per argument in
position order. Matching the two ports of each occurrence records the
incidences. Unary marks distinguish the kinds of headers, ports and
argument positions. Belonging to a specified block means lying at or
after its header with no other header intervening, including at the
position tested if different from the specified header. A relation holds
if a block of its symbol has ports matched into the queried element
blocks in the prescribed roles. This handles repeated entries, empty
domains and zero-argument tuples. An isolated dummy position may always
be added. These tests give a fixed copying-free FO decoder. The matching
has unordered twin-width zero by contracting the matched pairs first, and
it is nowhere dense. Thus dropping joint dependence cannot characterize
the target in the absence of a size restriction.

There is a reason for measuring sparsity on the reduct. If we include
a linear order in the Gaifman graph, the result is a clique and
nowhere density bounds the host size. Including a tree order makes
every chain a clique, so its height is bounded. For binary hosts,
nowhere density of the full Gaifman graph then implies stability
by Section~\ref{sec:A2}. In the other direction Theorem~\ref{thm:main}
gives a cover with an antichain order.

\paragraph{How private chains induce an order on the base.}
The points at which a long chain can start form a set of bounded
width as soon as the host order omits the prescribed pattern.
We can linearly order this set with a few unary marks. The key
is to show that a long chain in the \emph{output} must leave many
distinct traces on this set in the \emph{host}. Otherwise we could
find a long ladder using only the sparse relations away from it.
We first show how to recognize the sparse part and then prove the
separation lemma that makes this reasoning precise.

\subsection{From weak sparsity to nowhere density in the dependent case}\label{sec:B1}

A graph class is weakly sparse if some \(K_{s,s}\) is excluded as a
subgraph. A weakly sparse monadically dependent class is nowhere dense.
This is the graph case of Przybyszewski and Toru\'nczyk~\cite[Theorem~10]{pt}.
Their result also applies to weakly sparse Gaifman graphs after
forgetting the order in Section~\ref{sec:D5}. We include the finite
argument because it explains how dependence controls the union of
the old graph with the comparisons we retain outside the distinguished
set.

If there are arbitrarily large clique minors of a fixed depth, use their
centers as in Theorem~\ref{thm:joint} to obtain paths of bounded length
on increasing pairs of indices, with paths on separated pairs disjoint.
The Ramsey argument of Section~\ref{sec:A1} gives arbitrarily large
squares of bounded-length paths, one per cell, with common length,
private interiors and endpoints depending on the row and column
respectively. On arbitrarily large such squares a further thinning
ensures that adjacency of vertices at two given positions along the
paths depends only on equality and order of the row indices and of the
column indices. For example select the rows from an early interval and
the columns from a late interval in the original Ramsey argument and
include adjacency in the table on up to four indices. One table recurs
on arbitrarily large examples.

The row endpoint has just its row index, the column endpoint just its
column index, and each internal position has both. An adjacency between
positions whose index sets are incomparable by inclusion would give the
forbidden biclique. Fix the common indices, let one index unique to each
side vary over \(s\) choices, keeping all other indices fixed and
preserving the table pattern by using separated intervals. Distinct
choices give distinct vertices on each side. Thus there are no edges
between internal vertices of different cells, no edges from an endpoint
to the interiors of nonincident cells, and no edges directly across the
two endpoint lists. This also rules out path length one.

Mark rows, columns and the internal vertices of any selected cells. The
relation of being joined by a path of the specified length with all
internal vertices marked internally recovers exactly the selected cells.
A path cannot change cells internally, and in a selected cell the given
path works even if there are chords. With one column for each desired
edge we can select its two incidences and output the rows, adjacent
whenever they share a selected column. This would transduce every graph.

We will also use that a fixed finite union of weakly sparse edge
predicates is weakly sparse. Otherwise color the edges of a large
complete bipartite graph by a witnessing predicate. Taking a square and
thinning increasing pairs of indices by the color from the earlier row to
the later column gives a large monochromatic rectangle, using early rows
and late columns. The same argument works for a bounded set of edge
orientations. A relation of bounded out-degree after orientation excludes
a biclique by counting its edges.

\subsection{Separating instability by tests over a distinguished subset}\label{sec:B2}

In the application the distinguished set will consist of the possible
starts of long chains. For the moment it can carry completely
arbitrary relations. We want to detect a long ladder by inspecting
how its rows interact with parameters from that set.

Suppose the vocabulary consists of a fixed finite number of unary and
binary predicates, including a named set \(U\). Some binary relations are
confined to \(U^2\), with no restriction at all there. The others have a
nowhere dense union graph \(G\), joining distinct arguments of any such
relation in either direction. Fix a formula \(\phi(x,y)\) on individuals.

\begin{lemma}[Separation by tests over a distinguished set]\label{lem:separate}
There exist a finite list of FO formulas \(\theta_i(x,\bar z_i)\) and an
integer \(l\) such that a ladder of order \(l\) for \(\phi\) cannot have
all its rows giving identical answers to all the \(\theta_i\) on all
parameter tuples from \(U\). Tuples of length zero are allowed. In
particular if only \(m\) different such answer vectors occur, a ladder
has at most \((l-1)m\) rows.
\end{lemma}

The conclusion concerns a finite list and requires no ordering of \(U\).
The proof uses algebraic closure in the full language only as a way of
obtaining a finite list by compactness.

\begin{proof}
Suppose that no finite list and threshold work. By compactness
as in Section~\ref{sec:logic} we obtain an infinite ladder whose
distinct row vertices \(x_i\) have the same complete type over \(U\).
We include every specified shallow clique exclusion of \(G\), each
expressible in FO by naming bounded paths within the branches. For
each formula and pair of row names, equality of answers is required
universally over the parameter tuple in the predicate \(U\).
This quantification ensures agreement even at elements of \(U\)
in the new model. Let \(B\) be the algebraic closure of \(U\), the union of all
finite sets definable over finite tuples from \(U\). In particular
\(U\subseteq B\), and no \(x_i\) lies in \(B\) by equality of types and
distinctness. Any element in a finite set definable over finitely many
members of \(B\) is in \(B\). Indeed range those parameters over finite
defining sets and guard the new formula by the finite bound on its number
of solutions.

The purpose of taking algebraic closure is to find a finite barrier
between the rows and the distinguished set. Fix a positive radius
\(D\) and the first row \(x\), and let \(F\) consist of the possible
first hits of \(B\) along paths in \(G\) of length at most \(D\)
from \(x\). We claim that \(F\) is finite. Indeed, for different
\(u,v\in F\), concatenating their paths and erasing loops gives a
path of length at most \(2D\) from \(u\) to \(v\) with interior
outside \(B\). If they are nonadjacent, we will show that no finite
set of internal vertices meets all such short paths \emph{in the
whole graph}.

For any fixed size bound \(d\), the union of the inclusion-minimal
internal hitting sets of size at most \(d\) for all paths of length at
most \(2D\) between \(u,v\) is finite. To see this, start with the
empty set and whenever the current set misses a path, branch on
which internal vertex of that path to add. We stop at a hitting
set or at depth \(d\). The branching is finite, and every minimal
hitting set of the allowed sizes occurs by following choices in
that set. Membership in the union is FO over \(u,v\), by quantifying the
bounded sets and the bounded paths and testing minimality. Hence the
union lies in \(B\). Any finite hitting set would contain a minimal one
and using its size for \(d\) would contradict the exhibited path with
interior off \(B\).

Consequently on any finite subset of \(F\) one can route the pairs
successively by paths of length at most \(2D\) avoiding every other
endpoint and all earlier interiors internally, taking direct edges when
available. A large enough set gives a forbidden shallow clique minor.
This proves the assertion about \(F\).

We now cover \(F\) by a finite set \(S\subseteq B\) definable over
a finite tuple from \(U\), taking the union of the defining sets.
The point of using a definable cover is that \emph{every} row is
farther than \(D\) from \(U\setminus S\) in \(G-S\). Indeed, for
each \(u\in U\setminus S\), the existence of a short path to it
avoiding \(S\) is a formula on the row over \(U\). The first-hit
property rules it out at \(x\), hence at every row, without our
having to enumerate the members of \(S\).

To finish, take \(q\) the rank of \(\phi\) and choose \(D>3d_0+r_0+1\)
from Section~\ref{sec:A2} \emph{before} forming \(S\). Delete \(S\) and
discard the finitely many columns touching it, and their matched rows.
Translate \(\phi\) by splitting quantified choices as in
Section~\ref{sec:A2}, recording binary relations to the deleted constants
with unary marks. This does not raise quantifier rank, however large
\(S\) is. Use Section~\ref{sec:A2} on the graph metric of \(G-S\) with
\(U\setminus S\) made a clique. All atomic binary relations on distinct
points are supported on this metric graph. Section~\ref{sec:A2} works
without change for such predicates and infinite graphs. The greedy lists
there stop upon reaching the stated finite targets or upon exhaustion,
and the localization proof uses no finiteness of the ambient graph.

Once we have thinned to constant unary answers on each side, one
triangle of the ladder must be near. Thus after discarding boundary
indices in arbitrarily long
finite subladders all their vertices are within \(3d_0\) of one
\emph{row}. For an upper triangle use the first row, for a strict lower
triangle use the last row. The ball of radius \(3d_0+r_0+1\) there misses
\(U\setminus S\), since the first visit to it cannot use a new clique
edge. Restrict the marked Boolean combination to that ball. It retains
the ladder by locality, but its graph lies in the original nowhere dense
family of bounds. The stability proof of Section~\ref{sec:A2} applies
also to these possibly infinite graphs with the same exclusions, and to
the finitely many binary predicates supported on them. Its argument about
a run only uses finite paths, and fixed distance atoms can also be
expressed by bounded FO formulas. This is a contradiction. The second
assertion follows by taking a matched subladder of rows of one vector.
\end{proof}

\subsection{A tree order missing a fixed union of chains}\label{sec:B3}

Suppose a dependent host class uses no order containing \(D(w,h)\).
The useful distinction is whether a vertex can start a long chain.
Let \(U\) consist of the vertices from which a chain of \(h\) points
starts, counting the starting point. This set is definable and downward closed.
Its width is less than \(w\), because chains above incomparable starting
points are mutually incomparable. Its complement \(W\) has height less
than \(h\).

The two bounds have different uses. Bounded height makes the
comparisons in the complement sparse, whereas bounded width lets
us compare parameters in the distinguished set.

We keep the order on \(U\) as a core relation. Alongside the old graph
we store all comparisons on \(W\), but between \(W\) and \(U\) we need
only the link to the last predecessor in \(U\), if one exists. Excluding
the core relation, the union graph of these binary predicates is weakly
sparse by Section~\ref{sec:B1}. The old reduct excludes \(K_{s,s}\) for
some \(s\) by nowhere density, since contracting a matching of a biclique
gives a depth-one clique minor. Orient the comparisons on \(W\) downwards
for bounded out-degree, and each link towards \(U\). All the new
predicates are definable in the original structure. Their union graph is
monadically dependent, hence nowhere dense by Section~\ref{sec:B1}. The
old order is still definable. For \(u\in U\) and \(v\in W\) compare \(u\)
to the last predecessor of \(v\) in \(U\), allowing equality. There are
no comparisons from \(W\) upwards into \(U\).

We may also use a linear order on \(U\). There are fewer than \(w\)
maximal points there. Assign each point to a maximal point above or equal
to it, using one color per part. Each part is a chain and we concatenate
them in tag order. Thus this enhancement is obtained with unary marks on
the original hosts and remains jointly dependent. This operation gives
the hypotheses of Lemma~\ref{lem:separate}. In the special case of
bounded height we can use \(U=\varnothing\), so Section~\ref{sec:A2}
already implies monadic stability of the joint structure. Conversely
every monadically stable relational class has a dependent cover with
antichain orders by Theorem~\ref{thm:main} and Section~\ref{sec:A2}. This
gives the exact bounded-height case for arbitrary finite relational
vocabularies.

\paragraph{Recovering the base order.}
A point of a private chain can be described by the answers it
gives to the separating tests. A single description cannot occur
often on that chain, for the repeated points would form a ladder.
Thus by making the chains long enough we can choose a point on
each whose description differs from all those chosen earlier.

Suppose these hosts cover \(F(\mathcal G)\). Restricting both arguments
to the same copy tag gives one formula per tag for reflexive order
comparison within a fiber. We use the translation above, including all
the finitely many decoder marks. For each formula we apply
Lemma~\ref{lem:separate}, taking the union of the finite lists and the
maximum ladder threshold \(l\ge2\). For each point of a fiber its code
consists of its tag and the answer vector of its origin on the list, over
\emph{all} parameter tuples from \(U\). These codes have a uniform FO
comparison. Compare tags first, then formula indices and, in the first
differing test, the bits at the lexicographically first distinguishing
tuple of \(U\). The tuple length is fixed for each test. Quantifying a
witnessing tuple and forbidding an earlier difference is FO, including
the empty-tuple case. Finiteness makes this a total order on the distinct
codes.

If a single code is repeated at \(l\) points of a fiber, those points in
order give a ladder of its tag's comparison formula violating
Lemma~\ref{lem:separate}. Given a base graph on \(m>0\) vertices, choose
every fiber to have at least \(ml\) points. Every fiber then has at
least \(m\) different codes, so we can greedily choose one point per
fiber with all chosen codes distinct. A unary mark per tag on the host
designates the
choices, even if different tags use the same origin. Using the owner map,
compare the centers by those codes. This yields an ordered expansion of
each base graph by a single transduction of the jointly dependent host
class. The resulting expansions are jointly dependent by composition. For
an empty graph take its unique order. This proves the necessary
alternative in Theorem~\ref{thm:trees}. The height must be unbounded
since a fiber gives arbitrarily long ladders, which a bounded-height
dependent cover forbids.

\subsection{Positive representations and graph outputs}\label{sec:B4}

There are two ways to realize the private chains. We can leave
them incomparable when the family permits it, or concatenate
them in a suitable order of the owners. The same composition
argument proves joint dependence in both cases.

Start with a monadically dependent base class and replace each
vertex by a nonempty finite linearly ordered block with a marked
first point. We retain the base relations on first points and
the order within each block. If the given jointly dependent base
vocabulary includes a linear order, we may also retain the
concatenated order. We claim that the resulting structures are
monadically dependent.

To see this, work with any fixed unary palette and any binary test of
rank \(q\). The rank-zero type of a tuple is its atomic diagram. At the
next rank retain that diagram and the set of all types at the preceding
rank obtainable by adding one entry. These types form a finite list by
induction and are definable by formulas, using existence and nonexistence
of extension types. Equality of types permits matching successive choices
up to the rank from either structure, preserving the final atomic
diagrams, and implies equality on all formulas of that rank by induction.

Color the base by the unpointed rank-\(q\) types of its colored blocks.
On two different blocks the binary test depends only on the two pointed
block types and the rank-\(q\) type of the pair in the colored base. On a
single block it depends on its two-pointed type and the pointed base
type. Indeed match choices of new blocks in the base and choices of
points locally in their blocks. At most \(q\) further choices in either
comparison are needed. All cross-block data are determined by the base
and the first-point flags. Thus, for distinct blocks, after fixing the
pointed types the test is a fixed FO test on the colored base.

To count the possible answers, recall that any one such binary test has
a uniform finite shattering bound on an arbitrarily colored monadically
dependent class. If
every subset of an arbitrarily large set occurred as a row trace, mark
the set as output and a witness for each desired two-element edge trace.
Adjacency by a marked common witness would produce every graph. A family
shattering at most \(d\) points has at most \(\sum_{i=0}^d\binom mi\)
traces on \(m\) points. Project away the last point, counting projections
once and then counting those with both extensions once more. The latter
family shatters at most \(d-1\) points. Induction using Pascal's rule
proves the estimate, with one trace for dimension zero.

On any \(m\) parameters, the cross-block answers therefore have at most
polynomially many possible vectors, by grouping parameters by their
pointed types and applying the estimate to the finitely many base tests.
Allow the row block to be one of at most \(m\) occupied blocks or
unoccupied, ignoring the local entries for now. Within an occupied block
there are \(O_q(m+1)\) possible local traces, with constants depending
also on the palette. A point is at one of the parameters or in a gap, and
its pointed gap type determines all answers against the parameters.
Matching choices inside the gap by that type and elsewhere identically
preserves all order comparisons. The total trace bound is polynomial.
Even with copies, a transduction to all graphs would have to produce the
incidence graph of a set and all its subsets. Consider the largest tag
class on the element side. The finitely many tests for the tag of the
subset
vertex would have to give exponentially many traces there. This proves
the composition fact.

If \(\mathcal T\) contains every \(D(w,h)\), all finite unions of chains
are available by heredity. We give each base vertex a block consisting
of its center followed by its fiber, keeping just the old graph edges on
centers.
The graph reduct is nowhere dense, and the class is jointly dependent by
Section~\ref{sec:A2} and the composition fact. Comparability recovers
the owner, proving item 1 as well. If instead we have jointly
dependent ordered base graphs and unbounded height, use their
concatenated blocks as one chain, available by heredity. The last
preceding center recovers the block and the same argument works.

To obtain simple graphs we use disjointly tagged roles during the
construction and forget the tags afterwards. We retain the base graph on
centers. At each center make two vertices \(a_i,b_i\) for each fiber
point, join the center to all of them, and put edges \(a_i b_j\) exactly
for \(i\le j\) in that fiber. No further edges are needed. This class and
the relational version transduce each other. In one direction use two
copies for the sides. In the other mark the three roles, use the
\(a_i\)'s as points, read their unique center neighbor and compare by
reverse inclusion of the sets of marked \(b\)-neighbors in the same
fiber. This comparison is strict for distinct indices. The presence of
additional arbitrary colorings in a transduction does not affect
coverage. Composition proves all assertions also for this simple-graph
class.

\subsection{The degree threshold for private orders}\label{sec:B5}

The codes have reduced a question about hosts of unrestricted size
to one about matrices on the base vertices alone. We will count
ordered matrices by a block argument in the spirit of Marcus and
Tardos~\cite{mt}. The decisive point is that even one ordering of
each subcubic isomorphism type would give too many matrices.
Bounded-degree graphs are nowhere dense because each branch set
of fixed radius has bounded size and can therefore contact only
boundedly many other sets.

Say a zero-one matrix has a \(t\)-grid when it has \(t\) disjoint
consecutive row intervals and \(t\) disjoint consecutive column
intervals, in their respective orders, such that every resulting cell
contains a one. Gaps are permitted. The adjacency matrices of a
monadically dependent class of ordered subcubic graphs exclude some fixed
\(t\)-grid. To prove it, suppose the grids are unbounded.

Mark the first positions of selected row intervals and separately those
of selected column intervals. Positions are assigned to the last
preceding or equal mark of the corresponding kind. This may extend
intervals across gaps, which is harmless. In a subcubic graph an
arbitrary directed subset of the adjacency entries can be marked by a
fixed palette. The graph joining distinct vertices at distance at most
two has maximum degree at most nine, so ten colors suffice greedily.
Since each vertex now has differently colored neighbors, ten unary bits
at that vertex specify the colors of its selected out-neighbors.
This realizes exactly the chosen directed entries, including when row and
column intervals overlap.

Given a desired finite graph, use one row interval per vertex and one
column interval per edge. In the two incidence cells of each edge select
a single directed entry in each, and no others. Output the row starts and
join two distinct ones precisely when some column start has a selected
entry from both their blocks. This is FO and yields the desired graph,
with isolated rows allowed. An edgeless graph uses no selected entries.
Arbitrarily large grids therefore imply transducibility of all graphs.

To count ordered matrices without a \(t\)-grid, where \(t\ge2\),
we first bound the number of ones. Write \(f(n)\) for the maximum such
number in a square matrix of order \(n\). For a fixed integer
\(s>(t-1)^2\), \(s\ge t\), we first take \(n\) to be a power of \(s\)
and divide the matrix into \(s\times s\) blocks. The matrix recording
nonempty blocks still avoids the grid, since consecutive coarse intervals
lift to consecutive intervals. In any one block column, at most
\((t-1)\binom st\) blocks have ones in at least \(t\) distinct internal
columns. Otherwise \(t\) blocks would share the same \(t\) nonempty
internal columns and give a grid, with the block rows and those singleton
columns. The transposed bound holds as well. Every remaining block has at
most \((t-1)^2\) ones. Hence
\[
  f(n)\le(t-1)^2 f(n/s)+2(n/s)(t-1)\binom st s^2.
\]
Dividing by \(n\) gives a geometric sum, so \(f(n)=O_t(n)\). Padding by
zeros extends this to other sizes.

At each level of the same coarsening, each nonempty coarse entry has at
most \(2^{s^2}\) choices for its children. The total number of nonempty
parents across all levels is \(O_t(n)\) by the linear bound and a
geometric sum. Encoding the root bit and listing the child masks in fixed
order thus gives at most \(2^{O_t(n)}\) ordered matrices. Padding to the
next power of \(s\) changes only the constant.

On the other hand, on two labeled sides of size \(m\), take unions of
three arbitrary perfect matchings. There are \((m!)^3\) ordered choices.
A given simple union accounts for at most \(3^{3m}\) choices since each
left vertex has at most three neighbors. Dividing further by \((2m)!\)
gives at least
\[
  \frac{(m!)^3}{3^{3m}(2m)!}\ \ge\ (m/(108e^3))^m
\]
isomorphism types, using \(\ln(m!)\ge\int_1^m\ln x\,dx\). Even a single
ordering of each type exceeds the matrix bound. This proves the
obstruction.

For degree at most two, concatenate paths and cycles in traversal order,
including singleton components, with unary marks for starts and cycles.
In this order the graph is definable by consecutive pairs in each
component and the pair of ends in each cycle. Colored linear orders are
monadically dependent by the gap argument of Section~\ref{sec:B4}. Thus
these ordered graphs are jointly dependent. This finishes
Theorem~\ref{thm:trees}.

\paragraph{Where the obstruction ends.}
The separation lemma allows quantifiers, arbitrary marks and
extra vertices in the transduction. What can fail is the next
step, the comparison of the codes. If the family contains every
\(D(w,h)\), no uniform bound on the number of chains covering the
long part need exist. The tests of Section~\ref{sec:B2} still
distinguish many points in each private chain, but the construction
of Section~\ref{sec:B3} no longer provides a linear order on their
parameters. The positive construction of Section~\ref{sec:B4}
uses precisely this freedom to leave chains incomparable.

The count separates degrees two and three without identifying
all base classes on which one can order the owners. We turn next
to the general criterion.

\clearpage
\section{Linear orders and bounded twin-width}\label{sec:C}

When can we choose a linear order on each base graph without losing
monadic dependence? For binary structures the known answer is bounded
twin-width~\cite{tww,reducts}. We shall also need to see how much
of a given contraction can be read from a matching. Run it backwards
and follow two elements as their parts split. At the first instant
when they are in different parts with a constant interaction, their
mutual color is settled. Recording just these events gives a
copying-free decoder and lets us measure the width of the matching
directly against the original contraction.

\begin{mainthm}[Linear orders and binary vocabularies]\label{thm:linear}
For a class in a fixed finite vocabulary of unary, binary and nullary
relations, the following are equivalent.

\begin{enumerate}
\item The class has bounded twin-width.
\item There is a choice of a linear order on each member making the
expansions jointly monadically dependent.
\item It is covered by an FO transduction of linearly ordered matchings
of bounded \emph{joint} twin-width.
\item It is covered by an FO transduction of jointly monadically
dependent linearly ordered structures, with no bound on host size and no
prescribed reduct or host vocabulary.
\end{enumerate}
\end{mainthm}

\paragraph{Quantitative form of \((1)\Rightarrow(3)\).}
Given a width-\(d\) contraction of the \emph{original} structure on
\(n>0\) elements, Section~\ref{sec:C4} constructs a matching on a
word of length at most \(2+(4d+6)(n-1)\). Its joint twin-width
with the word order is at most \(d+2\). A fixed copying-free FO
decoder recovers the structure from the marked word.

A matching is a graph of maximum degree one, allowing isolates. Here and
throughout, a host class has a fixed finite vocabulary, which need not be
binary in (4). The equivalence of (1) and (2) is known from the ordered
matrix theorem of Bonnet, Giocanti, Ossona de Mendez, Simon, Thomass\'e
and Toru\'nczyk~\cite{tww}, as recorded by Buffi\`ere, Lin and Ossona
de Mendez~\cite[Theorem~1.1]{reducts}. Condition (2) gives (4) by the
identity, and (4) gives (2) by ordering the output by tag and origin.
Buffi\`ere and Ossona de Mendez~\cite[Section~7]{bom} note the bounded
twin-width case of their conjecture, referring to Gajarsk\'y, Pilipczuk
and Toru\'nczyk~\cite{stabletww}.

\paragraph{From permutations to ordered matchings.}
The cover in (3) already follows from the permutation representation
of Bonnet, Ne\v{s}et\v{r}il, Ossona de Mendez, Siebertz and
Thomass\'e~\cite[Theorem~7.2]{permutations}. Under (1) a fixed
transduction suffices on a proper permutation class with witnesses of
linear size. Such permutations have bounded twin-width. Viewing a
permutation as a set with two linear orders, we concatenate two copies,
each in its own order, and match equal origins across the cut. On the
marked first side we inherit the first order and read the second by
comparing mates.

To control the width, we follow a width-\(d\) contraction of the
permutation in both copies, performing each left merger just before its
right counterpart. Each
side has at most \(d\) red neighbors per part internally. Across the
cut the order is constant, and matching edges reach only the opposite
part with the same origins, or at most two parts between paired mergers.
Thus the joint width is at most \(d+2\), including the final merger
of the sides. Composing the two recoveries gives (3). Unary marks
can carry the extra bits, with an isolated marker for empty inputs
if needed. Here \(d\) measures the width of a contraction of the
\emph{permutation}. The direct construction in Section~\ref{sec:C4}
avoids this intermediate change of parameter.

We first pass from a jointly dependent order to a contraction.
The argument combines a forbidden grid of rich rectangles with
a block estimate in the spirit of Marcus and Tardos~\cite{mt},
as in Section~\ref{sec:B5}. The cost we assign to a row must
remain bounded as columns merge. With that estimate in hand,
we construct the ordered matching from the contraction in
Section~\ref{sec:C4}. Finally we prove dependence by finding
a large homogeneous pair in every sufficiently large transduced
graph, and pass the host order to the output.

A contraction sequence begins with singleton parts and merges two parts
at a time until one remains. Two distinct parts are red neighbors when
some binary relation in some direction is nonconstant on their product.
Twin-width is the minimum over sequences of their maximum red degree over
all stages. The empty case has width zero. Nullary and unary predicates
cause no red pairs. For a joint ordered structure include its order among
the relations. Color the entry \((x,y)\) of a square matrix by the
complete vector of binary bits in both directions, so that transpose
applies a fixed permutation to colors. All claims below allow any fixed
finite color set.

\subsection{Rich rectangles in an ordered structure}\label{sec:C1}

A nonconstant rectangle can become a red pair when its two sides
are contracted. If it has few different rows and columns, however,
we can still split its sides according to their behavior. This
suggests counting rectangles in which even one of these lists of
behaviors is large.

For intervals \(I,J\) of the row and column orders, call \(I\times J\)
rich at threshold \(k\) if there are at least \(k\) distinct row words in
the submatrix or at least \(k\) distinct column words. Richness persists
under enlarging either side. A rich grid of order \(t\) consists of \(t\)
disjoint intervals on each side making every rectangle rich. Intervals on
different sides may overlap.

For a monadically dependent ordered binary class there exist fixed
\(k,t\ge2\) excluding such a grid. Otherwise we may prescribe an
arbitrarily large square and require arbitrarily many distinct rows in
each cell. Indeed in a matrix with \(s\) colors, at most \(p\) distinct
rows allow at most \(s^p\) distinct columns. We may take \(s\ge2\).

The aim is to read an arbitrary permutation by choosing one cell
in each row and column of the grid. We want a pair of rows from
a chosen cell to be distinguishable at its own marked column and
indistinguishable at all the other marked columns.

In each cell \(A\) independently choose a large list \(L_A\) of rows with
distinct words. For each two-element subset \(p\) of this list we fix a
column \(c_A(p)\) where the two rows have different colors, allowing
different pairs to use the same column. For each two different cells
\(A,B\), color
\[
  L_A\times \binom{L_B}{2}
  \quad\text{by}\quad (x,p)\longmapsto M(x,c_B(p)).
\]
We can thin the lists until this coloring is constant for every ordered
pair of different cells while retaining at least two rows per list. For
one product and
any target size \(m\), first keep \(s(m-1)+1\) rows of \(L_A\) and apply
ordinary finite Ramsey to pairs of \(L_B\) with their color vectors on
these rows. Retain \(m\) entries of \(L_B\) homogeneous for the vector.
Among the retained rows of \(L_A\) choose \(m\) with the same coordinate
color of this vector. Working backwards through the bounded number of
products determines finite starting sizes. The lists are separate lists
of choices even when some refer to the same physical rows.

For any permutation of the intervals choose the cells of its permutation
matrix. In each selected cell mark two remaining rows in order and their
separating column. No two selected cells use the same row interval or the
same column interval. There is one global mark for first rows, another
for second rows and another for columns. Pair each first row with its
next second row. At the column of its own cell the colors differ, and at
every other marked column they agree by the product thinning. This gives
a definable matching between the first rows and the marked columns in
their respective orders, realizing the prescribed permutation. We may lay
out the row intervals and column intervals in separate portions of the
underlying order by starting with twice as many intervals per axis.
Comparing the two middle cuts, either the early rows precede the late
columns or the early columns precede the late rows. In either case the
indicated halves suffice.

Such ordered matchings suffice for every graph. For a given graph group
one row occurrence per incidence into consecutive vertex blocks and send
these by the permutation to column occurrences grouped by edges. Include
a private dummy row and column per vertex, marking dummies separately, so
isolated vertices have blocks. With both kinds of block start marked, a
row start is incident with a column start if a nondummy row of the first
block matches a column of the second. Taking row starts as vertices and
common incidence as adjacency recovers the graph, with an empty domain
for the empty graph. This fixed transduction contradicts dependence and
proves the rich grid exclusion.

Before starting the contraction we must make one adjustment to the
threshold. Even a single row can display every color in different
columns. We need its cost to vanish against every interval of columns.

Now let \(s\) bound the number of complete entry colors, including
all binary bits used for richness in both directions, in particular
the order bits. Fix
\[
                 k'=\max\{k,s+1\}.
\]
Every \(k'\)-rich rectangle is \(k\)-rich, so the same grid order
\(t\) is excluded. Throughout Sections~\ref{sec:C2} and~\ref{sec:C3}
richness is measured at \(k'\). Against any union of column parts a
singleton row has just one row word and at most \(s\) column words.
Thus no such union is rich against a singleton.

\subsection{A bound that remains valid when columns coalesce}\label{sec:C2}

Counting rich cells in a row would give an unstable estimate. Two
column parts may each look simple against the row, yet their union
may be rich. We count disjoint witnesses that may already span
several column parts. After a merger there are fewer choices of
endpoints for such witnesses.

With \(k',t\) fixed, take any division into at most
\(n\) consecutive row intervals and at most \(n\) consecutive column
intervals. For a row interval \(I\) let \(w(I)\) be the largest size of a
family of pairwise disjoint intervals of \emph{whole column parts} each
making a \(k'\)-rich rectangle with \(I\). Each witness is a consecutive
union of column parts. Coalescing columns never increases \(w(I)\),
since each new union was already available before coalescence. We prove
that for a fixed constant \(C\)
\begin{equation}\label{eq:weight}
  \sum_I w(I)\le Cn.
\end{equation}

The number of rich individual cells of any such division is at most \(C_t
n\). Indeed the zero-one matrix recording them has no grid of ones in the
sense of Section~\ref{sec:B5}, by monotonicity of richness. Padding
with zero rows and columns lets us apply the linear extremal estimate
proved there.

Let \(f(n)\) denote the supremum of the sum in \eqref{eq:weight} over the
allowed matrices and divisions. Take \(n\) a power of a fixed integer
\(b>2(t-1)\). On each axis we group successive parts in batches of
\(b\), allowing a shorter last batch, and fix maximizing witness
families for the fine rows. The witnesses contained in one coarse column
force a rich coarse cell. Per such cell there are at most \(b^2\) of them
by disjointness in each fine row. Their total is \(O_{b,t}(n)\).

Every remaining witness meets at least two coarse columns, and we
enlarge it to the union of all those it meets. For a fixed fine row at
most two enlarged
witnesses contain any given coarse column, since a fine witness meeting
it must cross one of its two ends. Work in one coarse row \(I'\) and
label these enlarged witnesses by their fine rows, retaining
multiplicities. Each is rich against its own fine row and hence also
against \(I'\).

Scanning the coarse columns from left to right, we end each chunk as
soon as it wholly contains enlarged witnesses of \(t\) distinct labels.
We then restart at the next column, retaining any unfinished tail. There
are at most
\((t-1)\binom{b}{t}\) finished chunks. Otherwise \(t\) disjoint chunks
contain witnesses from the same \(t\) fine rows, a rich grid. At the
final column of each finished chunk discard all enlarged witnesses
meeting that column. This
costs at most \(2b\) per finished chunk. All remaining witnesses are
contained in the gaps between discarded columns, including the initial
and final gaps. In each gap they come from at most \(t-1\) labels by the
stopping rule. At most \(2(t-1)\) of them therefore contain any given
coarse column.

The remaining intervals can be colored with \(2(t-1)\) colors, disjoint
in each color. Indeed, in order of starting position, all earlier
intervals still meeting a new one contain its starting position. The
same colors work across all gaps. Each color count is at most the coarse
value
\(w(I')\). Consequently
\[
  f(n)\le 2(t-1)f(n/b)+O_{b,t}(n).
\]
Since \(f(1)\le1\), the geometric sum after division by \(n\) proves
\eqref{eq:weight} on powers of \(b\), and rounding up proves it in
general.

\subsection{Contraction of the ordered matrix}\label{sec:C3}

Use the same interval partition on both axes. The contraction begins from singletons.
Every initial row cost is zero by \(k'>s\),
even for witnesses spanning several column parts.
Whenever there are \(n\ge2\) parts, group the first two, the next two and
so on as candidate unions on the row axis alone, retaining a possible
last singleton. By \eqref{eq:weight} some two-part candidate has
\(w\le3C\) against the old columns, since \(\lfloor n/2\rfloor\ge n/3\).
Merge that pair on both axes. Coalescing the columns preserves the
bound \(3C\) for the new row and cannot increase any untouched row's
cost. Thus by induction \(w\le D=\lceil3C\rceil\) throughout.

For every interval part \(I\), partition its elements by equality of
their row words on \emph{all individual column parts whose cell with
\(I\) is not rich}. The number of classes in \(I\) is at most
\(K=(k')^{2D+1}\). In fact scan the column parts, stopping whenever the
current consecutive union first becomes rich, and restart after that
part. There are at most \(D\) stops. Each stretch before a stop, and the
final tail, has fewer than \(k'\) distinct row words if nonempty. Each
stopping part itself is either ignored or has fewer than \(k'\) row
words. Multiplying these at most \(2D+1\) bounds gives \(K\).

These refined partitions coarsen monotonically. Any new nonrich rectangle
was nonrich on every old subrectangle, so two previously equivalent rows
in one old interval still agree on every newly required column. Between
different intervals with a nonrich cell, entries are constant on each
pair of refined classes. This follows from equality of row words on one
side and transposition on the other. The order is uniform across
intervals. Inside
its interval and the at most \(D\) rich neighbor intervals a class has
only boundedly many possible red neighbors.

To turn these coarsenings into a contraction we use binary mergers
within the new classes. During the transition each new interval contains
at most \(2K\) current
parts. Nonrich cross-interval cells of the new partition are already
constant on these parts. The red degree is therefore at most \(2K(D+1)\),
including the order. Merge the at most \(K\) parts of the final interval
arbitrarily. This proves bounded joint twin-width and hence (2) implies
(1) on forgetting the order.

\subsection{A bounded-width ordered matching for a contraction sequence}\label{sec:C4}

Think of the elements of the input as leaves. To answer a binary
query on two different leaves we will look for a matched pair of
ports, one on each ancestral path, that records their color. The
point is to make exactly one such pair available, even if the
leaves stay in distinct red parts through many splits.

Run a width-\(d\) contraction of the input backwards. The color of
a pair records all directed binary bits, and the diagonal bits of
an element can be marks on its leaf. The only possible changes at
a split \(P\to A,B\) involve the following participants.
\[
  A,\ B,\quad\text{all old red neighbors of }P.
\]
The old neighbors persist unchanged as sets, so at most \(d+2\)
parts participate. We make a \emph{declaration} for \(A,B\) if
their interaction is constant and, for each old red neighbor \(Q\),
for each constant pair among \((A,Q),(B,Q)\). These are exactly the
declarations at this step, each recording the constant color.
A homogeneous pair remains homogeneous under every further split.
Hence two different final elements lie on opposite sides of exactly
one declaration, made when their parts first become both distinct
and constant in their interaction. This may be later than the split
separating them, but it happens by the singleton stage.

A part may participate several times without itself splitting. To
give each participation its own place, we build a rooted tree of
\emph{occurrences} of parts, initially with one active occurrence.
At a split the active occurrence of \(P\) acquires two children
\(A,B\). At the same time the active occurrence of each participating
\(Q\) acquires a single child representing that same set. These
children replace their parents as active occurrences. They alone
are endpoints of this step's declarations, and an old occurrence
is never used again as an endpoint. The final active occurrences
are leaves, one per element. Below any occurrence lie precisely
the leaves of its part.

We write the tree as a depth-first parenthesis word, choosing the
order of children arbitrarily. Each occurrence contributes a matched
opening and closing position. Just after the opening, before all
children, we put one port per incident declaration. Matching the two
ports of each declaration now gives, together with the parenthesis
pairs, a matching ordered by the word. Marks distinguish openings,
closings, ports and leaf openings. Each port carries the declaration
color in its own direction, and leaf openings carry the unary data
and diagonal bits. The first position can carry the nullary bits on
a nonempty input. A single isolated marked vertex suffices on the
empty input.

For \(n>0\) write \(r_i\) for the red degree of the part being
split at step \(i\). This creates \(2+r_i\) occurrences. If there
are \(c_i\) declarations, the number of red pairs changes by
\((1+2r_i-c_i)-r_i\). Indeed the split removes \(r_i\) red pairs,
and exactly the undeclared candidate pairs are new red pairs.
Both endpoint partitions have none. Thus
\(\sum_i c_i=n-1+\sum_i r_i\). Two parentheses per occurrence
and two ports per declaration give word length
\[
      2+6(n-1)+4\sum_i r_i \ \le\ 2+(4d+6)(n-1).
\]

The decoder can now read the two ancestral paths without traversing
the tree. A port belongs to the last preceding opening, since only
ports can intervene, and a leaf lies below an opening exactly when
it lies in that opening's matched interval, including its endpoints.
For two distinct leaves we ask for matched ports whose respective
openings contain them. The unique declaration supplies every binary
answer in the required direction. All these tests form a single
copying-free FO decoder.

\paragraph{Width of the matching with the word order.}
Although we could contract a matching alone by merging partners,
that would give no control over the order. We will contract only
intervals of the word and obtain joint width at most \(d+2\).
For this it is essential to count the ports of
an active occurrence \(X\) and the red neighbors of its underlying
part together. At every stage of the splitting process,
\[
             p(X)+r(X)\le d+1,
\]
where \(p\) counts ports and \(r\) is the current red degree.
The initial occurrence has neither. For \(A\) or \(B\), the only
possible contributions are its sibling and the at most \(d\) old
red neighbors of \(P\). Each contributes either one port or one
red neighbor. For the fresh occurrence of a neighbor \(Q\), there
are at most \(d-1\) other old red neighbors of \(Q\), and each of
\(A,B\) contributes once. An unchanged occurrence had a constant
interaction with \(P\), so its count does not change.

We contract the word in reverse step order, keeping all parts intervals.
At a step boundary, each active subtree is contracted to one part,
and positions above the active subtrees are singletons. The matching
edges leaving such a subtree come from its root's \(p(X)\) ports or
from declarations made later. Even an earlier port whose partner is
still a singleton counts only once. Later declarations reach at most
\(r(X)\) other active subtrees, since a constant pair never needs
another declaration. Thus the matching reaches at most \(d+1\)
other parts. Singletons have at most one partner.

We begin by collapsing each leaf word from left to right. A prefix has
at most \(p(X)\) port edges and one parenthesis edge leaving it.
When undoing a split, we first merge the adjacent subtrees of \(A,B\).
The order of the remaining mergers matters. We finish the parent \(P\)
before processing the parents of the only children at this step. For
each parent we merge its opening and ports from left to right, then
absorb the combined child interval and finally the closing position.

To check the intermediate bound, use \(p,r\) for the parent just
\emph{before} the forward split. The combined child interval
reaches at most \(r\) other parts. Indeed all its outgoing edges
come from declarations made at or after the split and go to old
red neighbors. Each such neighbor offers only one target part.
For \(P\) each participating neighbor still has its single child
contracted, and the older positions of that neighbor carry no such
declarations. For a parent with one child, \(P\) is already fully
contracted and the same reasoning applies to every unprocessed
neighbor. Unchanged or completed subtrees are single parts.
Hence even with the parent's ports and one unmatched parenthesis
the bound is \(p+r+1\le d+2\). Other parts cannot gain matching
neighbors when two parts merge. The order creates no red neighbors.
The previous boundary invariant is restored, and the process ends
at the root. This proves (1) implies (3).

\subsection{From bounded joint twin-width to monadic dependence}\label{sec:C5}

To exclude a transduction to all graphs, we find two large sets
of output vertices with constant interaction. The contraction tells
us when one part first holds enough output vertices, and local types
tell us why many of them look alike from far away. We use the
contraction definition above with any fixed number of binary symbols.

Fix a joint width bound \(d\) and a transduction. Translate its tests to
the original colored host for each pair of copy tags, with maximum
edge-test rank \(q\). Put \(R=2^q\). At any one stage fix a part \(P\).
For a point of \(P\), record its pointed rank-\(q\) type inside the union
of parts of red distance at most \(R\) from \(P\), naming each such part
by a unary predicate. The number of possible types is bounded by a
constant by the extension-type argument of Section~\ref{sec:B4}, since
there are at most \(B=1+d+\cdots+d^R\) parts to name. For points in \(P\)
of equal type and the same copy tag, output adjacency to every fixed
vertex based outside this ball is identical.

To verify this, compare the two pointed hosts with the far point held
fixed. Keep a local group of chosen points initially consisting of the
two corresponding choices in \(P\), and an outside group initially
consisting of the fixed far choice on both sides. With \(l\) further
choices allowed, maintain red distance greater than \(2^l\) between the
groups. A new choice within distance \(2^{l-1}\) of a local choice is
handled by the local type comparison, matching its named part. All such
choices remain inside the original ball since their total displacement is
at most \(2^{q-1}+\cdots+1<R\) for \(q\ge1\). Otherwise copy the new
choice identically into the outside group. Both rules preserve the
distance invariant by the triangle inequality. At the end every cross
pair belongs to distinct nonred parts, so all its atomic tests agree.
Tests inside groups agree by the local type comparison and by identity.
Induction on remaining quantifiers gives the assertion.

We give each part weight equal to the number of output vertices based
there, with multiplicities for tags. With \(n\) outputs and a fixed
number of tags, for large \(n\)
there is a first merger producing a part of weight at least \(n/(4B)\).
At this stage every part has weight at most \(n/(2B)\), so at least
\(n/2\) outputs lie outside its radius-\(R\) ball. A positive constant
fraction of \(n\) inside the part share a tag and pointed type. Their
adjacency rows to the outside agree. Taking a larger bit class outside
yields two disjoint sets of size at least \(\alpha n\) with all cross
entries equal, for a constant \(\alpha>0\) depending only on \(d\) and
the transduction. For large \(n\) some graph lacks such a pair, since
independent fair edge bits give probability at most \(3^n 2^{1-\alpha^2
n^2}<1\) of any such pair. Thus the ordered hosts are monadically
dependent, as asserted.

This proves (3) implies (4). A linear order can be passed through a fixed
copying transduction by comparing tags first and origins second. Keeping
this extra output relation and then restricting to one representing
output per input gives (2) from (4), by composition. This finishes
Theorem~\ref{thm:linear}.

In particular, for any binary output class even a \emph{tree} order with
bounded joint twin-width adds no power beyond condition (1). The host
structures themselves have bounded twin-width, so by (3) they can be
obtained from ordered matchings of bounded joint twin-width. Composition
now gives (4) for the output class and hence (1).
Theorem~\ref{thm:trees} can therefore
use bounded twin-width of its base class in place of the existence of a
jointly dependent linear order there.

\clearpage
\section{Changing the reduct under a tree order}\label{sec:D}

Suppose we have a jointly monadically dependent class of tree-ordered
hosts whose unordered reducts form a monadically stable class. Why
not forget the order, sparsify the reduct and put the order back
on the designated vertices? Recall the partition example. Its
Gaifman graph is complete, so an incidence construction that assumes
a sparse Gaifman graph need not apply. Theorem~\ref{thm:main} gives
us a sparse graph, but a new vertex may represent an equivalence
class of tuples. Marking the new vertices can therefore amount to
choosing a higher-arity relation on the old elements. We must show
that even with these marks the old order and the new graph remain
jointly monadically dependent. Once we can do this, the graph can
even be replaced by a matching. The question of finding the initial
ordered representation remains.

\begin{mainthm}[Changing the reduct]\label{thm:reduct}
For an arbitrary class of finite structures in a fixed finite relational
language the following cover conditions are equivalent. Each asks
for a host class and one fixed FO transduction whose image contains
the given class up to isomorphism. The host class must be monadically
dependent \emph{together with} its tree order.

\begin{enumerate}
\item The unordered reducts form a monadically stable class of finite
relational structures.
\item The unordered reducts form a nowhere dense class of simple graphs.
\item The unordered reducts are matchings.
\end{enumerate}
\end{mainthm}

We may require hereditary host classes. Section~\ref{sec:D5} also covers
arbitrary unordered relational reducts with weakly sparse Gaifman graphs.
None of these conditions puts any bound on host size. Each implies
monadic dependence of the outputs. The missing direction of the general
tree-order question is to deduce one of these conditions from monadic
dependence of the outputs alone.

\paragraph{What ordered incidence already gives.}
For tree-ordered structures with weakly sparse unordered Gaifman
graphs, Buffi\`ere, Lin, Ne\v{s}et\v{r}il, Ossona de Mendez and
Siebertz~\cite[Theorem~1.2]{incidence} prove that joint monadic
dependence is equivalent to joint dependence of the tree-ordered
Gaifman graphs and likewise of the tree-ordered incidence graphs.
After adjoining a temporary root if necessary, as in
Section~\ref{sec:B}, we may apply ordered incidence twice, since bounded
degree on the tuple side keeps each incidence graph weakly sparse. The
second graph recovers
the initial structure with its order by marking symbols and argument
roles on the tuple and incidence points~\cite[Definition~7.4 and
Lemma~7.5]{incidence}. A repeated argument can carry several role
marks on one incidence. After forgetting the order the second graph
is nowhere dense by the implication in Section~\ref{sec:B1}. This
already yields (2) from the weakly sparse hypothesis of
Section~\ref{sec:D5}.

The matching reduction from (2) also follows. For a simple graph the
first incidence step adds an edge point per edge, the second a point
for each incidence of an endpoint with that edge. In the second graph
retain the old vertices and these last points. Using the intermediate
edge points, match the two incidences of each edge. Keep the order
on the old vertices, omit the temporary root and place each incidence
as a new leaf immediately above its endpoint. These are FO tests with
marks for the stages, so joint dependence passes to the resulting
ordered matching.
The leaves recover the edges as in Section~\ref{sec:D4}.

\paragraph{Extension to stable reducts.}
For (1) to imply (2) we must also handle stable reducts with complete
Gaifman graphs (Proposition~\ref{prop:gaifman}), where the sparse
incidence hypothesis can fail. Lemma~\ref{lem:extension} lets us add
the allowed sorts of the stable encoding while preserving the order
on the original elements and joint dependence under arbitrary unary
marks on the new points. We prove the lemma directly and give independent
proofs of the sparse reductions in Sections~\ref{sec:D4} and~\ref{sec:D5}.
The use of finite satisfiability here is related to the
dichotomy of Braunfeld and Laskowski~\cite{bl,blcorr}. We include the
details, in particular for interpreted points and marks that exist only
on the finite inputs.

\subsection{Finding homogeneous ordered bipartite patterns}\label{sec:D1}

In the next two arguments a matrix records the values of a formula
on two lists. We want to vary a single matrix entry without losing
control of auxiliary tests on the lists. For this we thin to a
matrix in which the tests depend only on the small ordered pattern
they see. Such a pattern has two separately ordered sides and a bit
on each cross pair. A copy respects the sides, both orders, zeros
and ones.

First, given a finite nonempty alphabet and finitely many colors there is
a length such that every coloring of the words of that length has a
monochromatic line. A line fixes some coordinates and fills a common
nonempty set of other coordinates by a single variable letter. We give
the induction for this finite Hales--Jewett assertion~\cite{hj}. For two
specified letters and every \(m\), one can first find an \(m\)-variable
word with disjoint nonempty variable blocks whose color is insensitive to
interchanging those two letters in any one variable, whatever the other
letters. We argue by induction on \(m\), with the empty word as base
case. The prefix length is chosen for \(m-1\) variables, with colors
enlarged to vectors indexed by all letters. Take a last block long
enough that among the words changing
its entries from the first specified letter to the second, one position
at a time from the left, two have the same vector of colors over
\emph{all prefixes}. Pigeonholing suffices, as the prefix length is
already fixed. We use the intervening changed positions as the final
variable and freeze the others. Its two special values agree in color
for every prefix, so applying the prefix induction to the vector of
colors over all settings of this variable proves insensitivity. For a
one-letter alphabet the line assertion is immediate. Otherwise take \(m\)
large enough for the alphabet with one of the specified letters removed,
find the insensitive word and use the shorter-alphabet induction on its
variables. Insensitivity adds the missing letter to the resulting line.

\begin{lemma}[Ordered bipartite patterns]\label{lem:pattern}
For fixed finite patterns \(A,B\) and a finite number of colors, some
finite pattern \(C\) has the following property. Every coloring of the
copies of \(A\) in \(C\) has a copy of \(B\) in which all copies of \(A\)
have the same color. Empty sides are allowed, with one empty subtuple on
the missing side. A finite number of such coloring requirements can be
met by successive applications in reverse order.
\end{lemma}

\begin{proof}
We first prove a version in which the placement of a copy is fixed.
Give each vertex of \(A\) a separate interval slot on its side.
For any structure \(P\) on these slots let \(L\) list the transversal
copies of \(A\), choosing one point from each slot. We seek a larger
slotted structure in which every coloring of the transversal copies
admits a slot-preserving copy of \(P\) with a common transversal
color. For empty \(L\) this is vacuous. Otherwise we
replace each slot by the lexicographic power of its points of length
given by the line assertion with alphabet \(L\). Across two opposite
slots, put the prescribed bit of \(A\) if all coordinates have that bit,
and its opposite otherwise. A word of transversal copies gives a
transversal copy in this power. For a monochromatic line embed a point of
\(P\) by putting it in every variable coordinate, and in the constant
coordinates taking the prescribed vertices of the fixed transversals in
its slot. This preserves the orders and both cross bits, and the
transversal copies in the embedding are exactly the images from the line.

Now take many slots on each side, enough that every coloring of pairs of
subsets of slot indices of the two side sizes of \(A\) is constant on
some pair of slot subsets of the side sizes of \(B\). This product form
of ordinary finite Ramsey follows by first choosing the number of left
slots for the left requirement, then using color vectors over all left
choices in the right Ramsey application and finally thinning on the left.
We begin with a transversal copy of \(B\) on each appropriate pair
of slot subsets, using disjoint vertices and filling unused bits
arbitrarily. For each possible placement of \(A\)'s slots in turn,
we apply the preceding construction to the restriction to those
slots. To preserve the rest of the pattern, we extend every
slot-preserving induced embedding of that restriction in its
enlargement by attaching a fresh copy of the rest of the old
structure. These prescriptions are compatible because every new
cross pair involves a fresh vertex. In every other slot the added
groups are ordered consecutively. Choosing copies backwards through
the enlargements now makes the color constant for each placement.
After assigning arbitrary colors to empty placements, the choice
of slot numbers supplies the required copy of \(B\).
\end{proof}

\subsection{Tuple tests and a directional splitting property}\label{sec:D2}

We need a form of dependence that survives passage to elementary
extensions. For each test on two single elements, one missing
finite matrix is enough to express the restriction. We will first
transfer it to tuple tests and then use it to decide on which side
of a finitely satisfiable type a new element can be placed.

For a monadically dependent class we form a theory \(K'\) as in
Section~\ref{sec:logic}, but for every singleton test with an arbitrary
fixed finite palette forbid one finite binary matrix that it cannot
realize on the class. A realization means two lists with the prescribed
matrix of truth values, with no extra requirements. If a test realized
every matrix, include a column for each singleton in addition to columns
for the requested two-element edge traces, so the rows are distinct. Mark
the row vertices and only the edge columns. Joining two rows by a common
marked column would produce every graph. The axioms for the palette use
all finite lengths of lists to name the marked sets and quantify over
their entries, as in Section~\ref{sec:logic}. We may add any FO sentences
true on the class, for example the axioms of the allowed presentations.
In all model arguments we can omit empty inputs. Bounded finite
exceptions have no effect on dependence.

No test on two finite real tuple blocks, including finitely many finite
marks, can realize every binary matrix on models of \(K'\). For a
contradiction choose a counterexample minimizing the sum of the block
lengths. After transposing if necessary, write the longer block as
\((b_j,z_j)\) with \(z_j\) a single real point and
\(b_j\) nonempty. Take the row block \(a_i\) and denote the test by
\(P\). The realizing matrices are ordered bipartite patterns on the
indices. By Section~\ref{sec:D1} we can take arbitrarily rich finite
patterns on which for \(j\ne k\)
\[
  P(a_i,b_j,z_k)
\]
depends just on the order of \(j,k\) and the bits of the two indexed
cells \((i,j),(i,k)\). Indeed, we color copies of each one-row
two-column pattern by both evaluations in the original witnessing
matrix. Thinning to patterns containing every finite pattern up to
successively larger sizes lets us pass to a single table among the
finitely many possibilities.

Minimality forces the two bits to disappear from this table. The
reason is that a column held fixed supplies a parameter, leaving
a shorter block of variables on the other columns.

For each ordering, this answer cannot depend on the first bit. If it did,
fix column \(k\) at the appropriate extreme, holding its bit constant on
the chosen rows at a value showing the dependence. The other columns form
an arbitrary matrix. This gives a smaller test with parameter \(z_k\),
possibly complemented. The same argument fixing \(j\) rules out
dependence on the second bit. Fixed parameters can be named by singleton
marks. Finally add a reference row \(a_*\) having zero bits on the
requested columns and mark precisely their \(z_k\)'s. Then
\[
  \exists z\ \bigl(Z(z)\land
  [P(a_i,b_j,z)\ne P(a_*,b_j,z)]\bigr)
\]
recovers the requested matrix. Terms from other columns have equal
answers on the two rows. This is again smaller, a contradiction. Thus
tuple tests satisfy the assertion. It remains true on interpreted sorts
for unmarked tests on those sorts, also allowing finite real marks, by
translation to representatives. This step does not assume that
interpreted points can be marked.

We recall two elementary logical details. The diagram argument of
Section~\ref{sec:logic} works also in arbitrary cardinalities. For
compactness take all ground instances after adding witness functions.
Well order the atoms and decide them successively preserving finite
satisfiability of the instances with the decisions so far. At least one
choice works, by combining two putative finite contradictions. Take
unions at limits and use the ground term model. A countable language with
witness functions generates a countable elementary submodel from
countably many points. Empty interpreted sorts are handled by
relativization. Countable chains are not required for realizing types by
elementary diagrams here.

Work over an elementary submodel \(M\), with fixed interpreted sorts if
desired. Say \(b\) is \emph{finitely satisfiable over} \(a\) if every
finite part of \(\operatorname{tp}(b/Ma)\) has a realization in \(M\).
Write this as \(\operatorname{FS}_M(b/a)\). The order of the roles
matters. For a single real \(c\) we claim
\begin{equation}\label{eq:split}
  \operatorname{FS}_M(b/a)
  \quad\Longrightarrow\quad
  \operatorname{FS}_M(b/ac)
  \quad\text{or}\quad
  \operatorname{FS}_M(bc/a).
\end{equation}
In the first alternative the new point joins the parameters. In
the second it must be realized together with the tuple on the
finitely satisfiable side. A failure of both alternatives would
supply a witness for each cell of a matrix, distinguishable from
the witnesses for all other cells by two neighboring tests.

If both fail, conjoin the two witnessing formulas to a test \(P(a,b,c)\)
over \(M\), true at the given triple, with
\begin{equation}\label{eq:exclusions}
  P(a,b_0,c)=0,\qquad P(a,b_0,c_0)=0
  \quad(b_0,c_0\text{ in }M).
\end{equation}

Choose ultrafilters \(A,B\) on the corresponding tuple sets of \(M\) for
\(\operatorname{tp}(a/M)\) and for the finite satisfiability of \(b\)
over \(a\). Existence follows by the finite intersection argument of
Section~\ref{sec:products}, which uses no stability for this. The
iterated limit with \(B\) outer and \(A\) inner realizes the pair type
over \(M\). To insert a witness in one cell while keeping the other
entries fixed, we lift this \emph{particular ultrafilter on pairs} to an
ultrafilter \(T\) on triples realizing the
given triple type over \(M\). Indeed the projection of any finite
conjunction in that type is large for the pair ultrafilter, by
existential quantification and elementarity. Thus the conjunctions are
consistent on \(M\) with all inverse images of large pair sets. Extending
to an ultrafilter gives the stated projection even on subsets that are
not definable.

Take lists of rows and columns with joint type over \(M\) given by the
product in the following order, outermost first,
\[
  B_n\cdots B_1 A_m\cdots A_1.
\]
A sublist retains the indicated order. For a fixed cell \((i,j)\), on the
sublist consisting of rows through \(i\) and columns from \(j\) onward we
may insert a witness \(c_{ij}\) by replacing adjacent \(B_j A_i\) in this
sublist by \(T\). The projection just proved gives exactly the prescribed
marginal even after integrating out the earlier rows. The diagram
argument over that sublist lets us do so without losing the rest of the
array, and separately for every cell. We have
\[
  P(a_i,b_j,c_{ij})=1,\quad
  P(a_k,b_j,c_{ij})=0\ (k<i),\quad
  P(a_i,b_l,c_{ij})=0\ (l>j).
\]
For the second equality, integrate first over \(A_k\) on fixed
\(M\)-values of the triple and use the second exclusion of
\eqref{eq:exclusions} on the type of \(a\). For the third, \(B_l\) is
outer and the first exclusion of \eqref{eq:exclusions} applies to every
one of its fixed column values. Both computations therefore use exactly
the displayed order of the product.

By the product Ramsey thinning in Section~\ref{sec:D1}, on sufficiently
long lists the remaining bits \(P(a_k,b_l,c_{ij})\) can be assumed to
depend only on the two index comparisons \(k\) versus \(i\) and \(l\)
versus \(j\). The colors are vectors on at most two indices per side,
including the equality patterns. The two vanishing conditions suggest
opposite choices of guards. In disjoint consecutive pairs of row indices
we take the second as target \(i\) and the first as guard \(i^-\). In
the column pairs we take the first as target \(j\) and the second as
guard \(j^+\). For a real witness \(z\) we test
\[
  P(a_i,b_j,z)\land\neg P(a_{i^-},b_j,z)
  \land\neg P(a_i,b_{j^+},z).
\]
Among witnesses of target cells this holds exactly at \(c_{ij}\). A
different row target cannot separate the adjacent row pair, and a
different column target cannot separate the adjacent column pair. Marking
the witnesses of any chosen cells and existentially testing the mark now
realizes arbitrary matrices on tuple blocks. This contradicts the first
assertion of Section~\ref{sec:D2} and proves \eqref{eq:split}.

\subsection{Marking the interpreted points}\label{sec:D3}

Translation to representatives already deals with formulas in the
old language. It leaves a gap when the formula tests membership
in an arbitrary set of quotient points, since membership may pull
back to an arbitrary union of classes of tuples. We will apply
the splitting property before introducing these marks. Across the
resulting partition, the marks contribute only unary information
to the comparison of atomic types.

\begin{lemma}[Marking interpreted points]\label{lem:extension}
On a monadically dependent class, take a fixed finite list of allowed
sorts as in Section~\ref{sec:A5}, with the certification conditions true
throughout. The class consisting of the original elements and these
points with any fixed finite list of FO relations on them is monadically
dependent. The list rule uses \(k\ge2t-1\). All original and
interpreted points are available individually for new arbitrary marks.
\end{lemma}

\begin{proof}
We first extend \eqref{eq:split} from a real point to an allowed
point \(c\), by induction on its presentation. For a definable image
we apply the assertion to a preimage. For a list we insert the entries
successively by \eqref{eq:split} for the earlier sort, each time
adjoining the entry to the parameter side or to the finitely
satisfiable side while preserving finite satisfiability. One side
then holds at least \(t\) positions, so the presented point, a
definable function of those positions, can join that side.

For a pair we proceed in the same way with its two entries. Here
the biclique exclusion takes the place of the majority of positions.
If both entries lie outside \(M\), putting them on opposite sides
would give points \(u,v\) with \(v\) finitely satisfiable over \(u\)
whose pair type admits arbitrarily large complete rectangles. Indeed,
in the product of Section~\ref{sec:D2} put all copies of the
\(v\)-filter outside all copies of the \(u\)-filter. Every pair has
the prescribed type. Occurrences on either side are distinct because
a filter for a point outside \(M\) avoids finite sets. This contradicts
the certified exclusion for the pair domain. An entry in \(M\) is
available on either side. In all three constructions the definable
function step follows by substitution, including the domain test
when needed, after which we can drop the auxiliary entries.

For sets \(X,Y\) of elements in a model, write \(Y\) finitely satisfiable
over \(X\) if every finite tuple from \(Y\) is so over every finite tuple
from \(X\), with the same base \(M\). Any such split of outside points
extends to a partition of all points outside \(M\) by adding the
remaining points one at a time in a well-order. If neither side works,
two finite
obstructions can be combined on finite tuples, contradicting
\eqref{eq:split} as just extended. The property is preserved at limit
stages by finiteness. Put \(M\) on the \(Y\)-side, which does not change
the property.

We next bound the number of different rows across this partition
\emph{after arbitrary unary marking}, for a countable \(M\). Write
\(\mu_0=2^{\aleph_0}\) and \(\mu_{j+1}=2^{\mu_j}\). On finite tuples from
\(X\) record their complete unmarked types over \(M\) together with the
new unary bits on their entries. For each tuple length there are at most
\(\mu_0\) records. Two tuples with the same record give identical atomic
answers in combination with any fixed tuple of \(Y\). Indeed,
disagreement of an old test at a \(Y\)-tuple would, by finite
satisfiability over both \(X\)-tuples together, persist at a tuple of
\(M\), contradicting equal types. The new tests are unary. At level
\(j+1\) record the previous data and the set of all previous-level
records of extensions by one more member of \(X\). At most \(\mu_{j+1}\)
possibilities occur. Equal records at rank \(j\) give the same answers to
all rank-\(j\) tests with any fixed \(Y\)-tuple. For a quantified choice
in \(X\) use an extension record, and for one in \(Y\) keep the choice
identical. This proves the bound by induction, for the many-sorted
structure as well.

We now seek a split across which a putative failure of monadic
dependence would violate this bound. First observe that a transduction
to all graphs yields a fixed singleton test with arbitrary unary marks
realizing every finite matrix on a fixed pair of sorts. Indeed,
among the points of the incidence graphs of sets and all their
subsets, some tag and sort must contain arbitrarily many points.
If the translated tests for the possible subset tags and sorts all
had bounded shattering dimension, Section~\ref{sec:B4} would bound
the number of traces in their union by a polynomial. This contradicts
the presence of every subset. Unbounded shattering gives arbitrary
matrices, using extra points to distinguish duplicate columns when
needed. We may also reverse the roles.

Let \(P(b,a)\) be such a marked test of rank \(q\). We successively
add witness functions for all formulas in the countable expanded
language. To contradict the bound on neighborhoods we use a
bipartite index pattern. Its left side consists of an initial sequence
of type \(\omega\) followed by a set of size greater than \(\mu_q\).
The right side also has size greater than \(\mu_q\). We choose the
cross bits to give more than \(\mu_q\) distinct right neighborhoods
on the left tail, for instance by using a matching.
In additional ordered blocks we include copies of every finite
ordered bipartite pattern, assigning any unspecified cross bits
arbitrarily.

In a model with the given old theory \(K'\), sorts and arbitrary new
marks, we can realize this pattern by \(b_i,a_j\) with \(P\) giving its
bits, so that the expanded types of every finite selection depend only on
its ordered index pattern. Impose these demands one formula at a time as
a scheme of simultaneous sentences. Any finite portion follows by
Lemma~\ref{lem:pattern} in a sufficiently large finite realizing pattern
on the assumed class, coloring copies by the relevant truth values in an
expansion with witness functions. For purely one-sided colorings use the
same slot proof with the other side empty. Compactness gives the asserted
realization. Equality of two entries on a side is uniform on ordered
pairs by homogeneity and cannot hold identically since there are distinct
neighborhoods. Thus indices within a side give distinct points.

Let \(M\) be the hull of the initial countably many left entries under
the witness functions, then forget those functions and the new unary
predicates. The hull is countable and elementary in the old language.
Both the left tail and the right entries lie outside the hull. For left
entries this
follows by varying a later index beyond the finitely many indices of a
term. For right entries, if an equality to an earlier term were forced by
some finite pattern of cross bits to its arguments, a finite pattern with
two such right entries over the same arguments would force equality of
these entries. This is impossible.

We claim the left tail is finitely satisfiable over the entire right list
in the old structure. Fix one old formula on finitely many tail entries
and right entries, with parameters from \(M\) named by terms on earlier
left indices. Its answer depends on the index pattern, but \emph{cannot
depend on any cross bit between a tail argument and a right argument}.
Otherwise fix the rest of a finite pattern witnessing a change of that
one bit and replace the two indices concerned by two ordered blocks. Copy
all prescribed bits to the fixed context and put an arbitrary finite
matrix between those blocks. The index pattern contains a copy of this
configuration. The formula now gives that arbitrary matrix, or its
complement, with all other entries and the term values as parameters.
Even if the terms were chosen using new predicates, their values are only
a bounded number of old parameters, representable by bounded real tuples.
This contradicts Section~\ref{sec:D2} for the unmarked formula. Since
the observation applies to every finite conjunction, we may replace the
tail arguments by sufficiently late entries of the initial \(\omega\),
keeping their order and repetitions. The fixed earlier terms are
unaffected, and only
ignorable cross bits can change. This realizes the conjunction in \(M\)
on the left, as claimed.

Finite satisfiability applied to equality prevents the two lists
from overlapping outside \(M\). Extending this split with the right
side in \(X\) and the left tail in \(Y\), we obtain at most \(\mu_q\)
different right neighborhoods on the left tail for \(P\). This
contradicts the choice of the index pattern. Although the putative
counterexample uses arbitrary marks on interpreted sorts, the proof
of \eqref{eq:split} required only finite marks on real elements.
\end{proof}

\subsection{From stable reducts to graphs and from graphs to matchings}\label{sec:D4}

To obtain a graph from a stable reduct, as required for (1) to imply
(2), we apply the construction of
Section~\ref{sec:assembly} to the unordered reduct class, using fixed
certified descriptions. Every vertex apart from the isolated marker is in
an allowed sort, including role copies. Apply Lemma~\ref{lem:extension}
to the \emph{joint input class}, using exactly these presentations with
their definitions ignoring the tree order. They are still correct and
satisfy the exclusions. On the resulting graph put the original order on
real vertices and make all other vertices incomparable. This new joint
structure is monadically dependent by Lemma~\ref{lem:extension}. The one
isolated marked point, if needed, can be made a tagged copy of a single
marked real point on nonempty inputs, with the nullary bits on it. Adding
this point is a transduction. Empty inputs need only bounded structures.
The new graph reduct is nowhere dense by the stable construction, and its
decoder carries the old order on the real vertices along with the old
relations. This gives (2).

To pass from (2) to (3) we use the fixed biclique exclusion of the graph
reduct. The pair rule gives a new point \((u,v)\) for each ordered edge.
We place it as a fresh leaf immediately above \(u\), with the
predecessors of \(u\) together with \(u\) itself. This extends the old
tree order without changing any old comparison. We match
\((u,v)\) with \((v,u)\) and keep old points isolated in the new graph.
This whole structure is definable on allowed sorts, so is monadically
dependent by Lemma~\ref{lem:extension}. With a mark for the old points
read the original edges by matched new leaves having the given old points
as their immediate predecessors. The matching reduct has twin-width zero
and is nowhere dense. Finally (3) implies (1) by Section~\ref{sec:A2}.
Composing with the original transduction and taking hereditary closures
where needed proves Theorem~\ref{thm:reduct}.

Start with the antichain order on the hosts of Theorem~\ref{thm:main}.
Adding leaves as above gives a tree order of height at most two.
In particular \emph{height two} suffices with a matching reduct for every
monadically stable finite relational class. Height one with a matching
does not cover all such classes. For a fixed transduction on matchings
with antichain order, record the marks on all tagged copies of a point
and its partner and whether the partner exists. Points of each such type
are interchangeable as pointed components. Consequently the output has a
bounded number of vertex orbits, also after accounting for the output
tags. Paths have unboundedly many orbits (the distance to the nearer end
is invariant) and are nowhere dense. Together with Section~\ref{sec:B3}
this also proves that the boundary for dependent matching covers of
bounded height, with no fixed height specified, is exactly monadic
stability.

\subsection{Relational hosts with weakly sparse Gaifman graphs}\label{sec:D5}

The incidence construction has a particularly simple explanation
when the Gaifman graph is weakly sparse. We give both a reduction
through the unordered structure and a way to see the tuple points
directly among the allowed sorts.

Theorem~\ref{thm:reduct} also permits the following fourth condition. The
host has an arbitrary fixed finite relational language besides the tree
order, and after forgetting that order the Gaifman graphs exclude a fixed
biclique as a subgraph. The Gaifman graph joins any two different
elements occurring in a common relation tuple. Condition (3) certainly
implies this one.

For the converse the Gaifman graph is a definable reduct of the joint
host, so it is monadically dependent. By Section~\ref{sec:B1} it is
nowhere dense. In fact its relational reduct is monadically stable
without any claim about the tree order. To see this directly, we give
each true tuple of positive arity its own point, with separate port
vertices between it and its entries to distinguish the argument roles.
Unary flags record symbols, roles, real vertices and isolated nullary
data. There are no direct edges between real vertices. From a tuple
point one can read the
symbol and the ordered sequence of arguments, so the structure is
recovered by FO.

To verify nowhere density, consider a model of a depth-\(r\) clique
minor. From each branch containing a real vertex retain just the set of
its own real vertices. These sets are disjoint and each has internal
Gaifman radius at most \(2r\) for an original branch of radius \(r\).
Choose any one of its real vertices as center. A path inside the branch
between real vertices compresses by replacing each segment between
successive real vertices by a Gaifman edge or equality. The intermediate
nonreal vertices of such a segment lie in the star of one tuple. For two
touching branches that each contain a real vertex, follow paths in the
branches to the touching edge. Between the last real vertex on the first
side and the first on the second there is again a common tuple, hence a
Gaifman edge. Finally, after the real vertices are deleted, components
are isolated markers or stars of bounded size and bounded original
degree, controlled by the arities. A branch wholly there can touch only
boundedly many other branches. A large clique minor therefore gives a
large Gaifman clique minor of bounded depth. Apply Section~\ref{sec:A2}
and composition to the incidence graph. This proves stability of the
reduct and hence condition (1).

There is also a direct joint construction using Section~\ref{sec:D3}. If
the Gaifman graph excludes \(K_{s,s}\), every set of ordered prefixes of
true tuples is an allowed sort by successively adjoining one real
coordinate. At length \(j+1\), any biclique with at least \((2s)^j\)
different prefixes and \(2s\) final points would contain at least \(2s\)
different underlying prefix elements. Choose \(s\) final points and then
\(s\) underlying elements avoiding them. Every cross pair co-occurs, a
contradiction. The port sorts are copies and the tree order can stay on
the real points. This argument explains exactly where tuple incidence is
safe under a sparsity hypothesis.

\subsection{The scope of the tree-order reductions}\label{sec:D6}
In the unrestricted question even excluding every two-edge path
from the graph reduct does not force a global linear order. Apply
the transformation of Section~\ref{sec:D4} to the private chains
over subcubic graphs. The result is a jointly dependent tree-ordered
matching cover of the class excluded by every hereditary order
family omitting some \(D(w,h)\). Thus a universal family for the problem
would have to accommodate every such pattern.

For graph outputs, the stable graph reduct asked for in
\cite[Conjecture~4.3]{om21} is a special case of condition~(1).
Conversely (3) already gives a stable graph reduct. Taking hereditary
closures on both sides preserves monadic dependence, and on the host
side it preserves nowhere density of the reduct. Thus under the
induced-suborder convention the existence question in
\cite[Conjecture~4.3]{om21} and the hereditary graph question in
\cite[Conjecture~7.1]{bom} reduce to each other. For the direction
starting with an arbitrary output class one applies the hereditary
assertion to its induced-subgraph closure.

Section~3 of~\cite{om21} uses no copying. For monadic dependence
the conventions agree. A transduction onto all graphs using copies
gives a fixed test with unbounded shattering by the finite-tag
argument of Section~\ref{sec:D3}. The edge witnesses in
Section~\ref{sec:B4} then give all graphs without copies. For
monadic stability, keep a frequent pair of tags on the two sides
of a ladder and use the disjoint thinning in Section~\ref{sec:logic}.

Copies can also be removed from the covering transduction itself
when the tree-ordered matching host may change.
Given a \(k\)-copy decoder on the matching hosts in (3), replace
each point by a chain of \(k\) points. Order whole chains by the
old tree order and keep matching edges only on first points.
This is a fixed transduction of the joint host, so the new class
is jointly dependent. Mark the positions within the chains.
Each point has a unique greatest marked first point at or below
it. Equality of these representatives recovers equality of origin,
and their order and matching recover the old relations. Hence a
copying-free decoder can simulate the given decoder, with its
unary marks on the corresponding positions. One may take hereditary
closure after this construction, since coverage only needs the
intact witnesses.

For any finite output vocabulary, Theorem~\ref{thm:reduct} transports
an existing tree order through sparsification. The rank induction of
Section~\ref{sec:assembly} takes place entirely in the stable reduct,
before we restore the order. The initial segments at the start of
Part~II show why the distinction matters. Whether every monadically
dependent graph class admits such an ordered cover remains open.

\clearpage
\appendix
\addtocontents{toc}{\protect\addvspace{1em}}
\makeatletter
\renewcommand*{\toclevel@section}{0}
\renewcommand*{\toclevel@subsection}{1}
\renewcommand{\@seccntformat}[1]{%
  \ifstrequal{#1}{section}{\appendixname~\thesection.\quad}%
    {\csname the#1\endcsname\quad}}
\makeatother

\section{What simpler representations can lose}\label{sec:limits}

Return to the partition at the beginning of the paper. Its Gaifman
graph forgets information that no fixed palette can restore. Giving
each tuple its own vertex retains the arguments but can introduce
large shallow clique minors, even for a relation defined by
inequalities alone. Nor can we infer sparsity of the whole graph
by inspecting one edge predicate at a time. We prove these three
assertions and then turn to a different limitation, the information
a membership algorithm can supply about ladder bounds. The cost of
reading the input was treated in Section~\ref{sec:A8}.

\subsection{A complete Gaifman graph with many orbits}

The Gaifman graph joins distinct elements that occur together in
some true tuple of a structure.

\begin{proposition}\label{prop:gaifman}
There is a monadically stable class in a single ternary relation
whose Gaifman graphs are complete, yet no fixed copying FO
transduction of complete graphs contains the class, even allowing
arbitrary choices of a fixed finite palette of unary marks.
\end{proposition}

\begin{proof}
For \(s\ge2\) let \(E\) be an equivalence relation with exactly one
class of each size \(2,3,\ldots,s+1\). As in the introduction we retain
only the relation
\[
        R(x,y,z)\quad\Longleftrightarrow\quad
                   x\ne y\land E(x,y)\land\neg E(y,z).
\]
Two different points of one class occur with any third point outside
it. For points in different classes take another member of the
first class as the middle entry. Thus the Gaifman graph is complete,
whereas the original structure defines the partition by
\[
          E(x,y)\quad\Longleftrightarrow\quad
                  x=y\ \lor\ \exists z\,R(x,y,z).
\]
Automorphisms preserve class sizes, so there are at least \(s\)
orbits on elements.

To see why copying cannot supply these orbits, fix a transduction of
cliques and record on each original point its vector of all marks on all
copies. Permutations within a color
vector preserve the entire marked input with its copy links. On
the selected domain each nonempty part of a given copy index and
vector is transitive under these permutations. Hence the number of
orbits in the output is at most the number of copies times the
number of vectors, a fixed constant. This proves the obstruction
even up to isomorphism.

For monadic stability, represent each class by a star with its
elements as marked leaves. Two leaves are \(E\)-equivalent exactly
when they have the same center, so a fixed FO transduction recovers
\(R\). These forests exclude \(K_3\) as a minor at every depth.
Section~\ref{sec:A2} and composition give monadic stability.
\end{proof}

\subsection{Tuple incidence and unions of forests}

The preceding obstruction comes from too much symmetry in a clique.
Tuple vertices distinguish the incidences, but the resulting graph
can have large shallow minors even when the relation can be read
on an edgeless graph.

\begin{proposition}\label{prop:incidence}
The incidence graph with a vertex for every true tuple of a
monadically stable ternary relation can have a depth-one clique
minor of order \(n-1\) on inputs of size \(n\).
\end{proposition}

\begin{proof}
The relation of all triples of pairwise distinct elements is definable
on an edgeless graph by three inequalities. Such graphs are nowhere
dense, so Section~\ref{sec:A2} and composition again give monadic
stability, even with any fixed finite palette of unary marks.

With \(z\) fixed, for each unordered pair of remaining points \(x,y\) we
choose the vertex of \((x,y,z)\) in one orientation. These vertices
give paths of length two with distinct interiors between all pairs.
Assign each interior to one endpoint to get branch sets of radius
one. The same construction works for unordered triples.
\end{proof}

Even if we store only relations that are individually as sparse as
the star forest in the partition example, a path can alternate
between them. The following construction illustrates the need for
the common support in Lemma~\ref{lem:path}.

\begin{proposition}\label{prop:forests}
Two families of edges can each form a star forest while their union
has unbounded depth-two clique minors.
\end{proposition}

\begin{proof}
For \(1\le i,j\le s\) consider an array of cells \(c_{ij}\) with row
centers \(r_i\) and column centers \(d_j\). The edges \(r_i c_{ij}\)
give one
forest and the edges \(d_j c_{ij}\) another. Branch \(i\) consists of
\(r_i\), all cells of row \(i\) and \(d_i\). The center \(r_i\)
reaches \(d_i\) via \(c_{ii}\), and the edge \(c_{ij}d_j\) links
branches \(i\) and \(j\). This gives a depth-two \(K_s\). The
path argument of Theorem~\ref{thm:joint} is what permits the unions
in the encoding proof.
\end{proof}

\subsection{Class membership and numerical bounds}

The last limitation concerns the extra information used to compute
the constants in Theorem~\ref{thm:main}. A decision procedure for
membership might seem a natural way to supply it. Even the bound
for a single atomic test can be inaccessible in this way.

\begin{proposition}[Class membership and ladder bounds]\label{prop:halting}
No algorithm given a program deciding a promised monadically stable
graph class can always return a numerical ladder bound for adjacency
on that class.
\end{proposition}

\begin{proof}
We encode a possible halting time as the order of the only half-graph
in a class. For a machine \(e\) on a fixed input we include all
edgeless graphs and, for \(t\ge1\), include the half-graph of order
\(t\) up to isomorphism exactly when \(e\) first halts at step \(t\),
counting an immediate halt as step one. This gives a membership
program uniformly. On a graph with edges and \(2t\) vertices it
simulates \(t\) steps and checks the finite isomorphism condition,
rejecting odd-order graphs with edges.

Edgeless graphs are monadically stable by the colored-set argument.
There is at most one additional finite isomorphism type, which for
any fixed transduction has outputs of bounded size. Each class
therefore satisfies the promise. Since the two sides of a half-graph of order
\(t\) witness an adjacency ladder of length \(t\), a bound \(b\)
would decide halting by simulation through step \(b\), a contradiction.
\end{proof}

The obstruction concerns obtaining the numerical bounds themselves.
The local encoder of Theorem~\ref{thm:local} uses no class program,
and the argument does not exclude other ways to synthesize a decoder.

\section{A sharp obstruction to marked rectangle removal}\label{sec:obstruction}

For a binary relation one might try a simpler induction. Find
rectangles accounting for the longest ladders, toggle their union
and repeat at smaller height. The trouble is that a toggle may
create new ladders. Under the incidence restrictions below, even
at height two no fixed number of rounds always suffices. Our graphs
come from large-girth bipartite graphs by replacing each vertex
with a large class of twins. A fixed palette leaves many twins
interchangeable, severely limiting the incidences available to a
round. Yet identifying the twins, as in the first step of the
structural induction, immediately reveals the sparse base graph.

Here \(d\) indexes a graph family independently of the rank bounds
used earlier. We measure adjacency height between two tagged copies
of the vertex set.

\begin{definition}[Marked rectangle removal]\label{def:removal}
Start with the adjacency matrix on tagged copies of the vertex set.
A round uses finitely many unary marks and fixed FO formulas to select
labels from a bounded number of copies of the original vertices and to
define two incidences \(I(x,z)\) and \(J(y,z)\) with these labels.
Each incidence must exclude a fixed \(K_{b,b}\). The prediction is
\[
        P(x,y)=\exists z\,\bigl(I(x,z)\land J(y,z)\bigr).
\]
This is the Boolean union of the rectangles indexed by \(z\).
Replace the current relation \(R\) by \(R\XOR P\).
A fixed finite sequence of rounds may use previous relations and
further unary marks on copies. A successful reduction at height two
requires the final residual to have ladder height at most one.
\end{definition}

In Definition~\ref{def:removal}, overlapping rectangles count once
within a round. Across rounds the toggles combine by exclusive
disjunction. The height condition applies to all patterns of the
residual, including those created by toggling.

\begin{theorem}\label{thm:obstruction}
There is one monadically stable class \(\mathcal{C}_*\) of finite simple graphs
of adjacency ladder height exactly two on which no fixed number of
rounds of marked rectangle removal reduces the height to one on all
inputs. This holds for every fixed choice of formulas, colors, label
copies and incidence bounds, even with a choice from finitely many
templates. The class has a direct representation by a first-order
transduction of a nowhere dense class.
\end{theorem}

\subsection{A family with large twin classes}

We want the degrees to grow beyond any bound imposed by the number
of labels, while each fixed-radius neighborhood eventually looks
like a tree. The following finite construction provides both
properties before we introduce the twins.

For each \(d\ge 3\) we construct a finite \(d\)-regular bipartite graph
\(B_d=(U_d,V_d,E_d)\) of girth greater than \(g=d+6\). The construction
acts on the finite set of words of length at most \(g\) on \(d\) letters
with consecutive letters distinct, including the empty word.
For each letter \(i\), let \(\sigma_i\) remove a final \(i\), append
\(i\) if the word does not end in \(i\) and there is room, and
otherwise fix the word. Each permitted append is paired with its
removal, so \(\sigma_i\) is an involution.

The vertices are the elements of the subgroup generated by the
\((\sigma_i,1)\) in the product of the permutation group of the words
with the two-element additive group. Two elements are adjacent if one is
obtained from the other by multiplication by a generator. The generators
are distinct involutions, as seen on
the empty word, and the second coordinate gives the bipartition.
A nonempty product of at most \(g\) generators with consecutive
generators distinct cannot be the identity. Applying the permutation
letters in their order of action to the empty word produces a word of
the product length. A simple cycle of length at most \(g\) would
contradict this property.

To obtain \(G_d\) we replace each vertex of \(B_d\) by a fiber of \(d\)
independent twins and each edge by all edges between the corresponding
fibers. The class we shall use is
\[
                         \mathcal{C}_*=\{G_d:d\ge 3\}.
\]
A size-three ladder in the two tagged copies of adjacency would have
distinct base rows and distinct base columns, since the patterns
within each side are pairwise distinct. The first two rows and last
two columns would give a \(4\)-cycle in \(B_d\). A base path of three
edges gives a size-two ladder because its ends are nonadjacent. Hence
the height is exactly two.

A direct host is obtained from \(B_d\) by attaching \(d\) new leaves to
each vertex. The decoder selects the leaves and joins two whenever their
parents are adjacent.
One FO formula with unary tags suffices. For fixed \(r\), a depth-\(r\)
triangle minor would give a cycle of length at most \(6r+3\), using
the three connecting edges and a route of length at most \(2r\) in
each disjoint branch set. The leaves add no cycles. All sufficiently
late hosts therefore exclude this triangle, and the finitely many
earlier ones have bounded size. The hosts form a nowhere dense class.

\subsection{Monadic stability of the blow-ups}

\begin{lemma}\label{lem:example-stable}
The class \(\mathcal{C}_*\) is monadically stable.
\end{lemma}

\begin{proof}
The preceding leaf construction realizes \(\mathcal C_*\) by a
fixed FO transduction of a nowhere dense class. Apply
Section~\ref{sec:A2} and composition.
\end{proof}

\paragraph{An optional direct argument.}
The obstruction below uses only the lemma. There is also an elementary
way to see why even arbitrary colors on the twins cannot produce
long half-graphs. Two suitably chosen branches look alike to a
fixed formula, although the coloring may prevent any automorphism
from exchanging them.

Suppose a fixed transduction produces arbitrarily long half-graphs
with rows \(a_i\) and columns \(b_j\). Give each original vertex
the vector of its colors on all copies. For fixed copy indices the
edge tests become FO formulas of some bounded rank \(q\) on this
colored graph. Quantifiers range over the finitely many tags and
the original vertices, and copy links test equality of origins.
Thin the matched indices to common row and column tags and a common
row color vector. At most three remaining rows lie over any base
vertex. Among four such rows the column at the second index must
see two and miss two, yet all rows except possibly the one with
that column's origin are interchangeable while fixing the column.
Thus we can choose arbitrarily many rows with distinct bases.

\emph{Four comparable regions.}
Put \(R=2^{q+1}\) and \(D=2R+1\), measuring distance in \(B_d\).
For all sufficiently large \(d\), every ball of radius \(D+R\)
is a tree, since a non-tree edge would give a cycle of length at
most \(2(D+R)+1\). The finitely many earlier graphs have bounded
size. Ramsey thinning by distance at most \(D\) gives arbitrarily
many row bases in one of two configurations.
\begin{itemize}
\item At pairwise distances greater than \(D\), take the fibers
above each radius-\(R\) ball as one region, recording depths from
its center. The regions are disjoint and no edges join them.
\item Otherwise the bases lie within distance \(D\) of a common
center. Root its radius-\((D+R)\) tree there. If at most \(m\)
children of each vertex led to selected rows, there would be at
most \(1+m+\cdots+m^D\) selected bases. Thus we can force as many
occupied child branches at one vertex as we wish.
Use one row per such branch. Its region consists of all fibers above
the branch through depth \(D+R\), measured from the common center.
Again the regions are disjoint with no edges between them.
\end{itemize}

Mark depths by unary predicates and distinguish the chosen row in
each region. Four regions have the same rank-\(q\) type if we start
with enough rows. Indeed, at rank zero keep the atomic diagram of
the distinguished tuple. At rank \(k+1\) keep also the set of
rank-\(k\) types of its one-point extensions. For fixed tuple length
these data have finitely many possibilities and allow any selection
on either side to be matched with one fewer choice remaining.
Induction on formulas gives agreement through the stated rank.

Order the four rows by index and take the column at the second
index. Its origin lies in at most one region. Choose regions \(A,B\)
avoiding that origin whose rows require opposite bits.

\emph{Matching selections across the boundary.}
Compare the graph with itself, matching the row of \(A\) on the left
to that of \(B\) on the right and fixing the column. Use independent
local strategies between \(A\) on the left and \(B\) on the right,
and between \(B\) on the left and \(A\) on the right. Fix the
exterior of \(A\cup B\) pointwise. Initially set \(l=0\) for balls
and \(l=D\) for branches, so the rows have depth at most \(l\).
Set \(u=l+R+1\). For a selection at depth \(e\) in either region
on either side, use the local strategy if
\(e\le\lfloor(l+u)/2\rfloor\) and set \(l=\max(l,e)\).
Otherwise fix the point and set \(u=\min(u,e)\).

The strategies preserve depth. The gap stays at least the floor
of half its previous value, hence \(u-l\ge2\) after \(q\) selections.
Moved points have depth at most \(l\) and fixed points in the
regions have depth at least \(u\). They can neither coincide nor
be adjacent. Moved points stay off the outer boundary, so their
only possible exterior contact is with the common parent fiber in
the branch case. This contact depends only on depth because adjacent
fibers are completely joined. Thus the two local strategies together
with the fixed points preserve every atomic test. The rank-\(q\)
edge formula must give the same bit on the two rows, a contradiction.

\subsection{Sparse incidences on interchangeable rows}

A bounded number of unary marks cannot distinguish all the twins
in a large fiber. After choosing one vertex from a large set of
indistinguishable twins in each fiber, we will see that each
sampled vertex can meet only boundedly many labels. The predictions
on these vertices then reduce to intersections of small sets.

Consider \(r\) rounds, with at most \(k\) label copies per original
vertex per round and common incidence exclusion \(K_{b,b}\).
Enlarge these constants if necessary to account for side tags or
to take maxima. Record colors on copies by finitely many bits on
the originals. This works for every fixed finite composition of
templates, by recording the colors for all copy indices and pulling
the definitions back successively. Let \(c\) bound the number of
color vectors. The constants can also be taken uniformly over a
finite choice of templates.

For \(d\ge 2bc\), choose in each fiber a set \(S\) of at least \(2b\)
twins with the same vector. All permutations of that set preserve the
marked input. They thus act on the copied labels and preserve both
incidences at every round. Sample one vertex in each chosen set.
Consider a sampled row \(x\in S\) and the labels incident with it
in one round.

\begin{itemize}
\item A label based outside \(S\) is fixed by the permutations. If
incident with \(x\), it is incident with all of \(S\). There are at
most \(b-1\) such incident labels.
\item A label based at another member of \(S\) cannot be incident with
\(x\). Otherwise the same copy index would give every ordered pair
of distinct members by permutation. Two disjoint \(b\)-sets in \(S\),
one supplying rows and the other supplying labels, yield a forbidden
incidence biclique.
\item At most \(k\) labels are based at \(x\).
\end{itemize}

The same bound holds for a sampled column using the other incidence.
Thus in each round the prediction on sampled base vertices tests
nonempty intersection of sets of at most \(b-1+k\) labels per vertex.
This uses the same label at both ends and Boolean union within a
round.

What information can the residual still carry? At height at most
one, two intersecting nonempty rows must coincide, since a difference
column and a common column would otherwise give a two-ladder.
The ones thus form disjoint complete bipartite blocks, requiring
at most one further label per vertex. Restrict now to sampled
rows on \(U_d\) and sampled columns on \(V_d\). The original
base graph would have a representation by sets \(S_v\) of at most
\[
                           m=r(b-1+k)+1
\]
labels per vertex, in which the edge bit depends only on
\(S_u\cap S_v\). Indeed, tag labels by round, including a tag for
the residual blocks. Read the presence bit of each tag in the
intersection and take their exclusive OR. The same intersection data would suffice for
any fixed Boolean combination of the per-round tests.

\subsection{Why bounded label sets force bounded density}

The intersection rule may be an arbitrary function of the common
labels. We isolate groups in which the entire intersection is
constant, so the rule has to give the same answer on all cross
pairs. A random choice of groups will retain enough edges for
the argument.

\begin{lemma}\label{lem:density}
Let a finite \(C_4\)-free bipartite graph with vertex set \(V\) and
edge set \(E\) be represented by sets \(S_v\) of size at most \(m\),
so that adjacency across the bipartition depends only on the
intersection of the two sets. Then
\begin{equation}\label{eq:density}
                         |E|\le (2+\sqrt{2})^m|V|.
\end{equation}
\end{lemma}

\begin{proof}
We pad each set to size \(m\) with private labels, leaving all cross
intersections unchanged. Put \(p=\sqrt{2}-1\), so \(2p+p^2=1\).
Independently color each label left, right or shared with
probabilities \(p,p,p^2\), respectively. The choice of probabilities
will make the contribution of an edge independent of the size of
its intersection.

We retain left vertices with no right label and right vertices with
no left label, grouping the survivors by their exact sets of shared
labels. Within a group every opposite pair has precisely that shared
set as its intersection, so the graph there is complete bipartite or
empty. In the complete case \(4\)-cycle exclusion forces one side to
have size at most one. The number of edges inside groups is therefore
at most the number of retained vertices, whose expectation is
\((p+p^2)^m|V|\).

For an edge \(uv\) from left to right, consider the event that all
labels in the intersection are shared, those in \(S_u\setminus S_v\)
are left and those in \(S_v\setminus S_u\) are right. This puts the
edge inside one group and has probability \(p^{2m}\), since each
shared label contributes two powers of \(p\). Comparing expectations
gives \(p^{2m}|E|\le(p+p^2)^m|V|\), as required.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:obstruction}]
The constructed class has height two and the stated direct hosts,
and Lemma~\ref{lem:example-stable} proves its monadic stability.
Once the templates are fixed, we can choose \(d\ge 2bc\) also satisfying
\(d>2(2+\sqrt{2})^m\). The base graph is \(C_4\)-free and
\[
                         |E_d|=d|V(B_d)|/2.
\]
This contradicts the bound~\eqref{eq:density} of Lemma~\ref{lem:density}
for the representation forced by a successful reduction. The contradiction
is independent of quantifier rank and of the choice of marks.

To see sharpness, at height one the disjoint blocks themselves
give a removal round. We mark one row in each nonempty block and
use its copy as the label. The two incidences test equality of
row neighborhoods and membership of a column in the marked row,
respectively. A first-order guard checks that each nonempty row
neighborhood has exactly one marked representative and that no
empty row is marked. If the guard fails both incidences are empty.
Thus every vertex is incident with at most one label on its side.
At height two even hitting every old ladder would leave open the
possibility of creating new ones in the residual.
\end{proof}

\subsection{Quotients and profiles on these graphs}

For the same blow-ups the quotient step of
Theorem~\ref{thm:encoding} already exposes the base graph. Distinct
base vertices on one side cannot have identical neighborhoods,
since their degree is at least two and the base has no \(4\)-cycle.
The two sides have disjoint nonempty neighborhoods. Hence the twin
classes are exactly the fibers. The quotient relation excludes
\(K_{2,2}\), so it can be stored directly with the maps to the
quotient.

One can also see directly how simultaneous promotion recovers this
matrix before quotienting. The majority argument in
Lemma~\ref{lem:majority} does not require profile distinctness.
For fiber size at least the chosen list length, a list of twins
presents each original row and column profile. With the two roles
numbered \(1,2\), adjacency is given by
\[
 \exists p\in P_1\ \Bigl(F_{\{1\}}(p,y)\land
  \forall q\in P_2\,
  \bigl(F_{\{2\}}(x,q)\leftrightarrow F_{\{1,2\}}(p,q)\bigr)\Bigr).
\]
If \(x,y\) are adjacent, take the row profile of \(x\), which
agrees at all column profiles by the majority rule. Conversely,
test the agreement at the profile presented by twins of \(y\).
It identifies the original adjacency bit with \(F_{\{1\}}(p,y)\),
which the formula requires to be true.

The following elementary description places the example among
the matrices of height at most two.

\begin{proposition}[Twin reduction at height two]\label{prop:twins}
In a finite bipartite relation of height at most two, merge identical
rows and identical columns. In the resulting twin-free matrix every
connected component containing a \(4\)-cycle is complete bipartite
minus a matching.
\end{proposition}

\begin{proof}
Choosing representatives lifts any ladder in the reduced matrix to the
original one. We may thus work in the reduced matrix and extend a
\(4\)-cycle to an inclusion-maximal complete block \(A\times B\) with
both sides of size at least two. Let \(P\) be the outside rows
touching \(B\) and \(Q\) the outside columns touching \(A\).
Both are nonempty by twin-freeness, since otherwise the columns of
\(B\) or the rows of \(A\) would be twins. All these contacts are
partial by maximality.

We first show that every \(p\in P\) sees every \(q\in Q\). If an edge
were missing, we could choose two rows
of \(A\) seeing and missing \(q\), respectively, and two columns of
\(B\) missed and seen by \(p\), respectively. Those rows followed by
\(p\), against \(q\) followed by those columns, give a three-ladder.
A column outside \(B\cup Q\) touching \(p\) would also give a
three-ladder. Its rows would be \(p\), a row of \(A\) seeing a chosen
\(q\), and a row of \(A\) missing it, against the outside column, \(q\),
and a column of \(B\) seen by \(p\). The dual argument rules out further
rows. This exhausts the component.

If two distinct rows of \(A\) missed the same \(q\), they would differ
on some other \(q'\in Q\). Any \(p\in P\) followed by the two rows,
the one seeing \(q'\) before the other, would form a three-ladder
against \(q,q'\) and a column of \(B\) seen by \(p\). Thus each \(q\)
misses at most one row of \(A\). Two such columns missing the same row
would be twins. The dual statement handles the holes in \(P\times B\).
The two sets of holes lie on disjoint row and column sets and hence
form a matching together.
\end{proof}

The base graphs \(B_d\) survive twin reduction in the \(C_4\)-free
case of Proposition~\ref{prop:twins}. Their unbounded average degree is
precisely what contradicts the density bound for fixed templates.

\addtocontents{toc}{\protect\addvspace{1em}}
\section*{Further questions}
\addcontentsline{toc}{section}{Further questions}

For a dense table of arity \(a\ge2\), reading the input can cost
\(n^a\) bit probes, whereas our construction takes
\((n+2)^{a+1+o(1)}\) time. The two bounds differ by a factor of
\(n\) up to subpolynomial factors. Our algorithm builds a new
representation at every prefix. Could we share enough work between
successive prefixes to achieve \((n+2)^{a+o(1)}\) construction time?

For monadically dependent graph classes the question is already
one of existence. Does every such class admit a jointly monadically
dependent tree-ordered matching cover? A universal hereditary
family of host orders would have to contain every finite disjoint
union of chains. Yet the private chains over subcubic graphs that
force this restriction themselves admit such a matching cover.
Theorem~\ref{thm:reduct} lets us simplify a representation once
we have one. How can we find the order starting from monadic
dependence alone?

\section*{Scope of the finite checks}
\addcontentsline{toc}{section}{Scope of the finite checks}
In Example~\ref{ex:ternary}, \texttt{verify.py} computes the row
ranks for all eight choices of promoted roles and checks that the
majorities commute. For the cuts at the start of Part~II it checks
every median split through depth eight and computes the exact ranks
through depth four. On small inputs it compares interval updates
with direct weighted pair selection and representative searches
with exhaustive enumeration. It also tests queries under varying
unary marks on a shared graph and decoding from ordered matchings
built from sample contraction sequences. The program implements
neither the general encoder nor the compiler. The infinite-model
results and asymptotic bounds rest entirely on the proofs in the text.

\section*{Formalization}
\addcontentsline{toc}{section}{Formalization}

The accompanying Stage-1 Lean~4 development proves
Propositions~\ref{prop:query}--\ref{prop:all-lengths},
Lemma~\ref{lem:limits}, Lemma~\ref{lem:finite},
Corollary~\ref{cor:orbit}, Lemma~\ref{lem:majority},
Proposition~\ref{prop:descent},
Propositions~\ref{prop:incidence}--\ref{prop:forests},
Lemma~\ref{lem:density}, and Proposition~\ref{prop:twins}.
For Proposition~\ref{prop:list} it specializes the promise of
Proposition~\ref{prop:all-lengths} to the required length.
Two further results are partially formalized.
For Lemma~\ref{lem:rank} the proof starts from a forbidden ladder size.
For Proposition~\ref{prop:graph} it verifies the simple graph construction
and the translation of formulas from stored predicates. The derivation of
the ladder bound for full tests, the construction of the stored predicates,
and joint nowhere density remain outside these proofs.
Theorems~A--D have not been formalized. In the companion archive
\texttt{SparseFO-lean4-stage1-v303.tar.gz}, these results are indexed by
their preceding appendix numbering, and their mathematical statements agree.

\section*{Acknowledgments and AI Assistance Disclosure}

Qian Peng and Peiwei Wu conceived the research program, shaped the mathematical framework and proof strategy, reviewed and revised the manuscript and the Lean 4 formalization scope, and take responsibility for the content of the paper. AI assistants (Antigravity and Codex) contributed to proof exploration, verification scripting, Lean 4 formalization, and manuscript drafting.

\end{document}